\documentclass[11pt]{amsart}
\usepackage[margin=1.15in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem}
\usepackage{url}
\usepackage{xurl}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\hypersetup{pdftitle={Prescribed metrics on convex Cauchy surfaces in flat (2+1)-spacetimes with massive particles},pdfauthor={Tejasvi Singh Tomar}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem*{theoremA}{Theorem A}
\newtheorem*{theoremB}{Theorem B}
\newtheorem*{corollaryC}{Corollary C}
\newtheorem*{corollaryD}{Corollary D}
\makeatletter
\newcommand{\headlabel}[2]{\phantomsection\def\@currentlabel{#1}\label{#2}}
\makeatother
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\R}{\mathbb{R}}
\newcommand{\Hy}{\mathbb{H}}
\newcommand{\Z}{\mathbb{Z}}

\newcommand{\SO}{\mathrm{SO}}
\newcommand{\SL}{\mathrm{SL}}
\newcommand{\CAT}{\mathrm{CAT}}
\newcommand{\Teich}{\mathcal{T}}
\newcommand{\Met}{\mathcal{M}}
\newcommand{\Dcal}{\mathcal{D}}
\newcommand{\Pcal}{\mathcal{P}}
\newcommand{\Nor}{\mathcal{N}}
\newcommand{\Haus}{\mathcal{H}}
\newcommand{\Leb}{\mathcal{L}}

\newcommand{\Euc}{\mathrm{Euc}}
\newcommand{\eps}{\varepsilon}
\newcommand{\id}{\mathrm{id}}
\newcommand{\bad}{\mathrm{bad}}
\newcommand{\axis}{\mathrm{axis}}

\newcommand{\para}{\mathrm{par}}
\newcommand{\inn}{\mathrm{in}}
\newcommand{\out}{\mathrm{out}}
\newcommand{\hX}{\hat X}
\newcommand{\hq}{\hat q}
\newcommand{\hp}{\hat p}
\newcommand{\Sreg}{S^{\circ}}
\newcommand{\vp}{\varphi}
\newcommand{\Rth}{\R^{2,1}_{\theta}}
\newcommand{\pr}{\varpi}
\newcommand{\lin}{\ell}

\DeclareMathOperator{\Area}{Area}
\DeclareMathOperator{\diam}{diam}

\DeclareMathOperator{\Int}{int}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\Div}{div}
\DeclareMathOperator{\im}{Im}
\DeclareMathOperator{\Hess}{Hess}
\DeclareMathOperator{\Span}{span}
\DeclareMathOperator{\Stab}{Stab}
\DeclareMathOperator{\dev}{dev}

\DeclareMathOperator{\arcsinh}{arcsinh}
\DeclareMathOperator{\arccosh}{arccosh}

\title[Convex Cauchy surfaces in flat spacetimes with particles]{Prescribed metrics on convex Cauchy surfaces in flat $(2+1)$-spacetimes with massive particles}
\author{Tejasvi Singh Tomar}
\date{}

\numberwithin{equation}{section}
\begin{document}

\begin{abstract}
We study induced metrics on convex Cauchy surfaces in flat globally hyperbolic $(2+1)$-spacetimes with massive particles of cone angles $\theta_j\in(0,\pi)$. The linear holonomy is given by a hyperbolic cone-metric $h$ with these angles on a closed surface $S$. Let $d$ be a length metric of bounded integral curvature on $S$ that is locally $\CAT(0)$ off the marked points and has cone angles at least $\theta_j$ there. All metrics and spacetimes are marked. We prove that $d$ is induced on a future-convex Cauchy surface in exactly one of the future-complete spacetimes, parametrized by Bonsante and Seppi, with linear holonomy given by $h$, that the surface is unique, and that both depend continuously on $(h,d)$. For two such metrics, exactly one $h$ and one translation class realize them on a future-convex and a past-convex surface in the associated future-complete and past-complete spacetimes. The proofs use a divergence identity in $\mathrm{BV}$ and an exact second variation formula for total mean curvature.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

\subsection{Setting and main results}\label{sec:intro-main}
Let $S$ be a closed oriented surface of genus $g\ge 0$, let $P=\{p_1,\dots,p_n\}\subset S$ with $n\ge 1$, and fix angles $\theta=(\theta_1,\dots,\theta_n)\in(0,\pi)^n$ such that
\[
\chi(S,\theta):=2-2g-\sum_{j=1}^n\Bigl(1-\frac{\theta_j}{2\pi}\Bigr)<0 .
\]
Write $\Sreg:=S\setminus P$ and $\Gamma:=\pi_1(\Sreg)$. Let $\Teich=\Teich_{S,n,\theta}$ be the space of hyperbolic metrics on $S$ with a cone point of angle $\theta_j$ at each $p_j$, up to isometries isotopic to the identity relative to $P$. By Troyanov's theorem~\cite{Tro91} it is homeomorphic to the Teichm\"uller space of the punctured surface, a cell of dimension $6g-6+2n$.

We consider flat $(2+1)$-dimensional spacetimes $M$ homeomorphic to $S\times\R$ that are globally hyperbolic and maximal, and that have a cone singularity of angle $\theta_j$ along a timelike line $L_j=\{p_j\}\times\R$ for each $j$. In the physical literature the lines $L_j$ are called massive particles. The linear holonomy $\rho\colon\Gamma\to\SO_0(2,1)$ sends a loop around $p_j$ to an elliptic element. Bonsante and Seppi~\cite{BS16} studied the spacetimes of this kind that contain a Cauchy surface orthogonal to the particles whose shape operator is bounded and uniformly positive. We call these spacetimes \emph{convex GHM}. By~\cite{BS16} the future-complete ones are parametrized by the pairs $(h,[\tau])$, where $h\in\Teich$ determines the linear holonomy $\rho$, and $[\tau]\in H^1_{\para}(\Gamma,\R^{2,1}_\rho)$ is a class of translation cocycles that are trivial on the peripheral loops. We write $M(h,\tau)$ for the corresponding spacetime.

Let $\Met$ be the set of intrinsic metrics $d$ on $S$ that induce its topology, have bounded integral curvature, are locally $\CAT(0)$ on $\Sreg$, and have a cone angle $\alpha_j(d)\in[\theta_j,\infty)$ at $p_j$ for every $j$. This set contains the smooth metrics of non-positive curvature on $\Sreg$ with cone angles $\alpha_j\ge\theta_j$, and the flat metrics with cone angles $\alpha_j\ge\theta_j$ at $p_j$ and further cone points of angle at least $2\pi$. A future-convex Cauchy surface of $M(h,\tau)$ is defined in Section~\ref{sec:setting}. It is not assumed to be smooth or orthogonal to the particles. If $\alpha_j>\theta_j$, then it has a genuine vertex on $L_j$. All identifications of $(S,d)$ with a Cauchy surface are isometries in the isotopy class, relative to $P$, of the marking of the spacetime.

\begin{theoremA}\headlabel{A}{thm:A}
Let $h\in\Teich$ and $d\in\Met$.
\begin{enumerate}[label=(\arabic*)]
\item There are exactly one class $[\tau]=:[\tau_d(h)]\in H^1_{\para}(\Gamma,\R^{2,1}_\rho)$ and exactly one future-convex Cauchy surface $\Sigma\subset M(h,\tau)$ that is marked isometric to $(S,d)$. The marked isometry $(S,d)\to\Sigma$ is unique.
\item If $h_m\to h$ in $\Teich$ and $d_m\to d$ uniformly on $S\times S$, with $d_m\in\Met$, then $[\tau_{d_m}(h_m)]\to[\tau_d(h)]$. For suitable representatives, the equivariant maps that realize $d_m$ converge locally uniformly, together with their support functions, to those for $(h,d)$.
\end{enumerate}
\end{theoremA}

The precise form of the convergence in part~(2) is Theorem~\ref{thm:cont}. The second result involves the past as well. Since $-\id$ exchanges the future and the past in $\R^{2,1}$, every pair $(h,[\tau])$ also determines a past-complete spacetime $M^-(h,\tau)$, the image of $M(h,-\tau)$ under $-\id$. It has the same holonomy $(\rho,\tau)$ as $M^+(h,\tau):=M(h,\tau)$.

\begin{theoremB}\headlabel{B}{thm:B}
Let $d_+,d_-\in\Met$. There is exactly one pair $(h,[\tau])$, where $h\in\Teich$ and $[\tau]\in H^1_{\para}(\Gamma,\R^{2,1}_\rho)$, such that $d_+$ is realized by a future-convex Cauchy surface of $M^+(h,\tau)$ and $d_-$ is realized by a past-convex Cauchy surface of $M^-(h,\tau)$. Both surfaces are unique.
\end{theoremB}

Thus Theorem~\ref{thm:B} concerns a pair of spacetimes with common holonomy: $d_+$ is realized in the future-complete spacetime $M^+(h,\tau)$ and $d_-$ in the past-complete spacetime $M^-(h,\tau)$. The same formulation is used for closed surfaces in~\cite{FP25,TomG}. The space of pairs $(h,[\tau])$ is the total space of a vector bundle that is identified in~\cite{BS16} with the tangent bundle of the Teichm\"uller space of $(S,P)$.

For flat metrics with finitely many cone points, the proof of Theorem~\ref{thm:A} gives more. A \emph{strict polyhedral metric} is a flat metric in $\Met$ with $\alpha_j>\theta_j$ for all $j$ and with cone angles larger than $2\pi$ at the points of a finite set $V\subset\Sreg$, which may be empty.

\begin{corollaryC}\headlabel{C}{cor:C}
Fix $h\in\Teich$ and a finite set $V\subset\Sreg$. The space of marked convex polyhedral Cauchy surfaces in the spacetimes $M(h,\tau)$, with vertex set marked by $P\cup V$, with a genuine vertex on every particle, and up to translations, is a manifold of dimension $6g-6+3n+3|V|$. The map that sends such a surface to its induced metric is a homeomorphism onto the space of marked strict polyhedral metrics with cone points $P\cup V$. In particular, the surface that realizes a strict polyhedral metric is polyhedral.
\end{corollaryC}

\begin{corollaryD}\headlabel{D}{cor:D}
Let $h\in\Teich$ and let $d\in\Met$ be smooth with curvature $K<0$ on $\Sreg$. Then the Cauchy surface $\Sigma$ of Theorem~\ref{thm:A} is smooth and strictly convex away from the particles. Suppose in addition that $\alpha_j(d)=\theta_j$ and that, near $p_j$, $K$ lies between two negative constants and $|dK|\le C/r$, where $r$ is the distance to $p_j$. Then the shape operator of $\Sigma$ is bounded and uniformly positive near $p_j$.
\end{corollaryD}

Corollary~\ref{cor:C} is proved in Section~\ref{sec:exist-poly} and Corollary~\ref{cor:D} in Section~\ref{sec:smooth}.

\subsection{Scope of the results}\label{sec:intro-limits}
We assume throughout that the spacetimes are convex GHM. This is harmless for the existence of $\Sigma$, since a convex GHM spacetime exists for every pair $(h,[\tau])$. We do not address whether every globally hyperbolic maximal flat spacetime with particles of angles less than $\pi$ belongs to this class. Bonsante and Seppi leave this question open, and they give examples outside the class in which some angle lies in $[\pi,2\pi)$~\cite[Example~6.1]{BS16}.

Part~(2) of Theorem~\ref{thm:A} is a statement about continuity only. The difference $\alpha_j(d)-\theta_j$ is the area of the set of support normals of $\Sigma$ at $p_j$ (Lemma~\ref{lem:cone}), so one cannot expect a Lipschitz or $C^1$ dependence on $d$ up to the boundary case $\alpha_j(d)=\theta_j$.

If $d$ has constant curvature $K<0$ and $\alpha_j(d)=\theta_j$ for all $j$, then Theorem~\ref{thm:A}(1) follows from theorems of Toulisse~\cite{Tou16}, Chen and Schlenker~\cite{CS20}, and Bonsante and Seppi~\cite{BS16}, as explained in Section~\ref{sec:smooth-const}.

Our methods leave some questions about the surface near the particles when $d$ is smooth with $K<0$ on $\Sreg$. If $\alpha_j(d)>\theta_j$, we describe $\Sigma$ near $p_j$ only through its tangent cone. Is this cone always smooth away from its apex? If $\alpha_j(d)=\theta_j$ and the curvature is not pinched near $p_j$ between negative constants, is the shape operator still bounded there? We have also found no earlier work on constant $K$ in the case that $\alpha_j(d)>\theta_j$ for some $j$.

\subsection{Relation to earlier work}\label{sec:intro-prior}
For closed surfaces without particles, the analogues of Theorems~\ref{thm:A} and~\ref{thm:B} are known. Smith~\cite{Smi22} treated smooth metrics of negative curvature, Fillastre and Prosanov~\cite{FP25} treated flat metrics with cone angles larger than $2\pi$, and general $\CAT(0)$ metrics are treated in~\cite{TomG}, where further references to the Fuchsian case can be found. Fillastre and Smith~\cite{FS18} treated pairs of metrics of constant curvature by means of a functional introduced by Bonsante, Mondello and Schlenker~\cite{BMS11}. The latter authors also raise the question of extending their results to surfaces with cone singularities.

With particles, the flat convex GHM spacetimes were parametrized in~\cite{BS16}. Chen and Tamburelli~\cite{CT19} proved that these spacetimes are foliated by surfaces of constant mean curvature and by surfaces of constant Gauss curvature, orthogonal to the particles. Brunswic~\cite{Bru20} proved a theorem of Alexandrov type for radiant spacetimes, that is, for $\tau=0$: a closed flat surface with cone angles $\theta_i$ determines a unique radiant spacetime with prescribed particle angles smaller than the $\theta_i$, together with a unique convex polyhedron in it. There the hyperbolic metric $h$ is part of the conclusion, whereas in Theorem~\ref{thm:A} it is prescribed. Flat spacetimes with spinning particles are studied by Barbot and Meusburger~\cite{BM11}. The companion paper~\cite{TomP} treats convex surfaces in anti-de Sitter spacetimes with particles; the case without particles is treated in~\cite{TomA}. We are not aware of earlier results on prescribed metrics of variable curvature, or on prescribed polyhedral metrics with fixed $h$, in flat spacetimes with particles.

\subsection{Outline of the proofs}\label{sec:intro-outline}
The presence of particles changes the problem in three ways. The holonomy $\rho$ is in general not discrete, so there is no global picture of the universal cover as a domain of $\R^{2,1}$. The developing map of $h$ branches at the cone points. The faces of a convex surface may contain particles, either as vertices or in the interior.

Section~\ref{sec:setting} contains the definitions and some local lemmas. An elementary convexity argument, valid because $\theta_j<\pi$, shows that the vertical direction is a support normal of every convex surface at each particle. We also prove that maximal globally hyperbolic extensions are unique in the presence of particles.

Section~\ref{sec:dict} relates convex surfaces to support functions. For a future-convex Cauchy surface $\Sigma$, let $\Nor$ be the surface formed by the pairs $(x,n)$, where $n$ is a support normal at $x$. The geodesics that start in the normal directions converge to the flow lines of a fixed reference surface, and this gives a map $\pr\colon\Nor\to(S,h)$ that is a uniform limit of homeomorphisms. The map $\pr$ replaces the Gauss map; it makes sense for arbitrary holonomy and determines on which sheet over $\Hy^2$ a normal lies. The support function $s$ of $\Sigma$ is then a function on the completed universal cover of $(\Sreg,h)$ with $\Hess s-sh\ge 0$.

Section~\ref{sec:unique} proves uniqueness. As in~\cite{TomG}, two realizations $\vp_1,\vp_2$ of the same metric with the same linear holonomy give two invariant $1$-forms whose divergences add up to a non-negative measure. Its total mass is zero, since the forms are bounded near the particles. The equality case shows that both surfaces have the same support normals at corresponding points. We then show that the maps $\pr$ agree and that the measures $\Hess s_i-s_ih$ coincide.

Existence is proved in Section~\ref{sec:exist}. The compactness theorem (Theorem~\ref{thm:compact}) uses a bound on the image under $\vp$ of a $d$-geodesic between two particles in terms of its length and of the distance of the corresponding cone points of $h$, together with the finiteness of the homotopy classes of such geodesics of bounded length. The polyhedral case follows by invariance of domain, and the general case by approximation. The same estimates give the joint continuity in $(h,d)$.

Theorem~\ref{thm:B} is proved in Sections~\ref{sec:var}--\ref{sec:second}. For $d\in\Met$ let $L_d(h)$ be the total mean curvature of the surface that realizes $d$ with holonomy $h$. Its derivative is a non-degenerate pairing with $[\tau_d(h)]$, so the critical points of $L_{d_+}+L_{d_-}$ are the solutions of the paired problem. A collar estimate and the results of Dryden and Parlier~\cite{DP07} show that this function is proper. For uniqueness we prove an exact formula for the second variation of $L_d$ for polyhedral $d$ (Proposition~\ref{prop:second}). It implies a positive lower bound that does not depend on the number of vertices, so that every critical point is a strict local minimum for general $d_\pm$ as well. A mountain pass argument completes the proof. The argument avoids geodesics of the Weil--Petersson metric, whose geometry for fixed cone angles is studied in~\cite{ST11}.
\space
\section{Setting and local lemmas}\label{sec:setting}

\subsection{Cone-metrics, cocycles and equivariant functions}\label{sec:set-hol}
Minkowski space $\R^{2,1}$ is $\R^3$ with $\langle x,y\rangle=-x_0y_0+x_1y_1+x_2y_2$. We write $\Hy^2=\{\langle x,x\rangle=-1,\ x_0>0\}$ and $|v|=\sqrt{\langle v,v\rangle}$ for spacelike $v$. A point $n\in\Hy^2$ is written as $n=(1,p)/\sqrt{1-|p|^2}$ with $p\in\R^2$ and $|p|<1$, and we call $p$ the slope of $n$. Orthogonal complements, written $n^\perp$, are taken with respect to $\langle\cdot,\cdot\rangle$.

For $h\in\Teich$ let $X$ be the universal cover of $\Sreg$ with the lifted metric, and let $\hX$ be its metric completion. The points of $\hX\setminus X$ are the lifts $\hq$ of the cone points. When $p_j$ is regarded as a point of $(S,h)$ we write $q_j$ for it. The space $\hX$ is not locally compact at $\hq$. The developing map $\dev\colon\hX\to\Hy^2$ is a local isometry on $X$ and is equivariant under the holonomy $\rho\colon\Gamma\to\SO_0(2,1)$. For each $j$ we fix a lift $\hq_j$ and a generator $\gamma_j$ of its stabilizer $\Stab(\hq_j)\cong\Z$. Then $\rho(\gamma_j)$ is the rotation of angle $\theta_j$ about $\dev\hq_j$. Since $\chi(\Sreg)=2-2g-n\le\chi(S,\theta)<0$, the group $\Gamma$ is free and non-abelian. The lines $\R\dev\hq$, where $\hq$ runs over all cone points of $\hX$, are not all equal, and $\dev(X)$ is open, so it spans $\R^{2,1}$.

A cocycle is a map $\tau\colon\Gamma\to\R^{2,1}$ with $\tau(\gamma\mu)=\rho(\gamma)\tau(\mu)+\tau(\gamma)$. It is \emph{parabolic} if $\tau(\gamma)\in\im(I-\rho(\gamma))$ for every peripheral $\gamma$. We write $Z^1_{\para}(\rho)$ for the space of parabolic cocycles and $H^1_{\para}$ for its quotient by the coboundaries $\gamma\mapsto(I-\rho(\gamma))v$. We have $\dim H^1_{\para}=6g-6+2n$, and the coboundaries form a space of dimension $3$. Put $\rho_\tau(\gamma)x=\rho(\gamma)x+\tau(\gamma)$. A function $s$ on $X$ or $\hX$ is called \emph{equivariant with data $(h,\tau)$} if
\begin{equation}\label{eq:equiv}
s(\gamma y)=s(y)+\langle\rho(\gamma)^{-1}\tau(\gamma),\dev y\rangle\qquad(\gamma\in\Gamma).
\end{equation}
Functions of the form $y\mapsto\langle a,\dev y\rangle$ with $a\in\R^{2,1}$ are called \emph{linear}. For a function $s$ put $A_s:=\Hess s-sh$. Let $F(\lambda\dev y)=\lambda s(y)$ be the local $1$-homogeneous extension of $s$ to the cone over an open subset of $X$. If $s$ is $C^2$, the restriction of the Hessian of $F$ to $T_{\dev y}\Hy^2$ is $A_s$ at $y$, and the radial direction is in its kernel. Hence $A_s=0$ if and only if $s$ is locally linear. For continuous $s$ we write $A_s\ge0$ if $F$ is locally convex. In this case $A_s$ is a measure with values in the non-negative symmetric tensors.

The following normalization is used whenever $h$ varies.

\begin{lemma}\label{lem:gauge}
Every $h_0\in\Teich$ has a neighbourhood with smooth coordinates $y\in U\subset\R^{6g-6+2n}$ and representatives $h_y$ that depend smoothly on $y$ and coincide with one fixed cone-metric on fixed closed discs $D_j$ around $p_j$. The developing maps can be chosen smooth in $y$ and such that $\dev_y=g_j(y)\dev_0$ on the lift of $D_j$ around $\hq_j$, where $g_j(y)\in\SO_0(2,1)$ is smooth and $g_j(0)=\id$. Moreover, there are equivariant functions $s^a_{y,\tau}$ with data $(h_y,\tau)$ for $\tau\in Z^1_{\para}(\rho_y)$ that are smooth on $X$, smooth in $y$, linear in $\tau$, and linear on every lift of every $D_j$.
\end{lemma}

\begin{proof}
By~\cite[Proposition~5.2]{BS16} the differential of the holonomy map sends the class of the traceless part of a bounded Codazzi tensor $b$ to $-\Lambda\delta(Jb_{\mathsf q})$, where $b_{\mathsf q}$ is the harmonic part of $b$, $J$ is the complex structure, $\delta$ assigns to a Codazzi tensor its class of cocycles, and $\Lambda$ is an isomorphism of coefficients. By the pairing formula in~\cite[Proposition~5.5]{BS16}, applied to $b_{\mathsf q}$ and $Jb_{\mathsf q}$, $\delta$ is injective on the harmonic tensors, and therefore the differential at $h_0$ is injective. Its image lies in $H^1_{\para}$, since the rotation angles are fixed. As both spaces have dimension $6g-6+2n$, the differential is an isomorphism, and conjugacy classes of representations with peripheral elements of rotation angles $\theta_j$ give smooth coordinates near $h_0$. Choose representations $\rho_y$ smooth in $y$, and elements $g_j(y)$ smooth in $y$ with $\rho_y(\gamma_j)=g_j(y)\rho_0(\gamma_j)g_j(y)^{-1}$ and $g_j(0)=\id$. Prescribe $\dev_y:=\rho_y(\gamma)g_j(y)\rho_0(\gamma)^{-1}\dev_0$ on the lift $\gamma\hat D_j$ of a disc slightly larger than $D_j$. This is well defined, since $g_j(y)$ intertwines the actions of $\Stab(\hq_j)$. Extend it to a $\rho_y$-equivariant smooth map $\dev_y\colon\hX\to\Hy^2$, smooth in $y$, for instance by weighted centres of mass with an equivariant partition of unity. For $y$ close to $0$ it is an immersion off the lifts of $D_j$, by compactness. Then $h_y:=\dev_y^*h_{\Hy^2}$ has the required properties.

For $s^a$ let $a_j(y,\tau)$ be the vector orthogonal to the axis of $\rho_y(\gamma_j)$ with $(I-\rho_y(\gamma_j))a_j=\tau(\gamma_j)$. Cover $S$ by discs $D'_j\supset D_j$ and by evenly covered discs $U_i$ that do not meet $\bigcup D_j$. Fix lifts $\hat D'_j,\hat U_i$ and a smooth partition of unity $(\chi_j,\chi'_i)$ subordinate to this cover. On $\gamma\hat D'_j$ use the linear function $\lin(x)=\langle\rho_y(\gamma)a_j+\tau(\gamma),\dev_yx\rangle$, which does not change if $\gamma$ is replaced by $\gamma\gamma_j$. On $\gamma\hat U_i$ use $\lin(x)=\langle\tau(\gamma),\dev_yx\rangle$. By the cocycle relation, each of these families satisfies~\eqref{eq:equiv}, and so does $s^a_{y,\tau}:=\sum\chi\,\lin$, summed over all lifts.
\end{proof}

\subsection{Spacetimes with particles}\label{sec:set-spacetimes}
For $\theta\in(0,\pi)$ let $C_\theta$ be the flat cone of angle $\theta$ with apex $0$, and let $\Rth=C_\theta\times\R$ with the metric $-dt^2+g_{C_\theta}$. A flat spacetime with particles is locally isometric to $\R^{2,1}$ or, at the points of the lines $L_j$, to a neighbourhood of a point of $\{0\}\times\R$ in $\R^{2,1}_{\theta_j}$. Causal curves may run along the particles. A Cauchy surface is a closed set that every inextendible causal curve meets exactly once, and a spacetime is globally hyperbolic (GH) if it has a Cauchy surface; ours are always compact. We use the standard facts of causality theory, whose proofs carry over to spacetimes with particles: $J^\pm(x)$ is closed, $\Int J^\pm(x)=I^\pm(x)$, the sets $J^-(x)\cap J^+(\Sigma_0)$ are compact for a Cauchy surface $\Sigma_0$, small causal diamonds lie in small balls, there are smooth time functions and timelike vector fields tangent to the particles, inextendible causal curves leave every compact set, points are determined by their pasts, and every GH spacetime has a maximal GH extension. Uniqueness of the latter is proved in Lemma~\ref{lem:maxext}.

The parametrization of~\cite{BS16} is as follows. Let $h\in\Teich$, and let $s$ be a smooth equivariant function with data $(h,\tau)$ such that $A_s$ is bounded and uniformly positive on $X$. Then
\begin{equation}\label{eq:phi-s}
\vp(y)=\nabla s(y)-s(y)\dev y,\qquad d\vp=A_s,
\end{equation}
is a $\rho_\tau$-equivariant convex immersion with future unit normal $\dev y$ and third fundamental form $h$. Here we identify $T_yX$ with $(\dev y)^\perp$ and $A_s$ with a self-adjoint operator. By~\cite[Theorem~D]{BS16} the pairs $(h,A)$, where $A$ is a bounded, uniformly positive, self-adjoint Codazzi operator, correspond bijectively to the embedding data of Cauchy surfaces that are orthogonal to the particles, with bounded and uniformly positive shape operator $A^{-1}$, in maximal GH flat spacetimes with particles. For fixed $(h,\tau)$ such functions $s$ exist: take $s=s^a_{\tau}-T$ with $T$ large, where $s^a_\tau$ is from Lemma~\ref{lem:gauge}. Indeed, $A_{s-T}=A_s+Th$, and $A_{s^a_\tau}$ has compact support in $\Sreg$. By~\cite[Proposition~4.23]{BS16} the spacetime depends only on $(h,[\tau])$, and we call it $M(h,\tau)$. By~\cite[Proposition~4.20 and Corollary~G]{BS16} it determines $h$ up to isotopy and the class $[\tau]$. A spacetime is called \emph{convex GHM} if it is one of the $M(h,\tau)$. By the results just quoted this agrees with the definition in Section~\ref{sec:intro-main}. It is future-complete by Lemma~\ref{lem:flow} below. The holonomy of $M(h,\tau)$ is $\rho_\tau$. We identify $M(h,\tau)$ with $S\times\R$, with $L_j=\{p_j\}\times\R$, which gives a marking, relative to $P$, of every Cauchy surface.

\subsection{Admissible metrics}\label{sec:set-metrics}
Let $\Met$ be as in Section~\ref{sec:intro-main}. The cone angle is $\alpha_j(d)=2\pi-\omega_d(\{p_j\})$, where $\omega_d$ is the curvature measure. As $r\to0$, the spaces $(S,r^{-1}d,p_j)$ converge to the Euclidean cone of angle $\alpha_j(d)$~\cite{AZ67}. Let $X_d$ be the completion of the universal cover of $(\Sreg,d)$. As a set we identify $X_d$ with $\hX$, but we write $\hp$ for the completion points when they are regarded as points of $X_d$.

We use the following facts about surfaces of bounded curvature~\cite{AZ67}, with curvature measure $\omega$. The angles of sectors at a point $v$ are additive, and the total angle is $2\pi-\omega(\{v\})$. If a disc $Y$ is, near a point of its boundary, a sector of angle $\beta$ between two shortest paths, then the angle of these paths in the intrinsic metric $d_Y$ is $\min(\beta,\pi)$. At an interior point of a shortest path both sectors have angle at least $\pi$. The left and the right turn of an open shortest path are non-positive measures whose sum is the restriction of $\omega$. A closed disc $Y$ with corners of angles $\beta_i$ and with sides of turn $\tau_Y$ satisfies the Gauss--Bonnet formula
\begin{equation}\label{eq:GB}
\omega(\Int Y)+\tau_Y(\text{open sides})+\sum_i(\pi-\beta_i)=2\pi .
\end{equation}

\begin{lemma}\label{lem:corner}
Let $Y$ be a closed disc with an intrinsic metric $d_Y$, let $p\in\partial Y$, and let $Y\setminus\{p\}$ be locally $\CAT(0)$. Suppose that $\partial Y$ consists, near $p$, of two $d_Y$-shortest paths from $p$ that bound a sector of angle less than $\pi$. Then $Y$ is $\CAT(0)$, and $p$ is not an interior point of a $d_Y$-shortest path.
\end{lemma}

\begin{proof}
The last statement holds because the two branches at $p$ of a path through $p$ form an angle less than $\pi$, so that the path can be shortened. For small $\delta>0$ take a $d_Y$-shortest path between the points at distance $\delta$ from $p$ on the two sides, and let $\sigma_\delta$ be its subarc from the last point on the first side to the next point on the second side. It avoids $p$ and cuts $Y$ into two discs. Let $Y_\delta$ be the one that does not contain $p$. Excursions of a path outside $Y_\delta$ can be replaced by subarcs of $\sigma_\delta$ without increasing the length, which shows that $d_{Y_\delta}=d_Y$ on $Y_\delta$. Since short shortest paths in $Y\setminus\{p\}$ are unique, $Y_\delta$ is locally convex, hence locally $\CAT(0)$. Being compact and simply connected, it is $\CAT(0)$ by the Cartan--Hadamard theorem~\cite[Theorem~II.4.1]{BH99}. Every geodesic triangle in $Y\setminus\{p\}$ lies in $Y_\delta$ for small $\delta$, and this implies that $Y$, the completion of $Y\setminus\{p\}$, is $\CAT(0)$~\cite[Corollary~II.3.11]{BH99}.
\end{proof}

\begin{lemma}\label{lem:radial}
Let $D$ be an open disc in a surface of bounded curvature, or a closed disc that is convex in such a surface, with its intrinsic metric. Let $o\in\Int D$, let $D\setminus\{o\}$ be locally $\CAT(0)$, let $A>0$ be the total angle at $o$, and let $r>0$ be such that the closed ball of radius $4r$ about $o$ in $D$ is compact.
\begin{enumerate}[label=(\arabic*)]
\item If $|ox|\le r$, there is exactly one shortest path $[o,x]$ in $D$.
\item Let $\zeta$ be a Jordan curve in $\{0<|ox|\le r\}$ that surrounds $o$, and let $\tilde\zeta$ be its lift to the universal cover of $D\setminus\{o\}$. Fix $w_0\in\tilde\zeta$, and for $w\in\tilde\zeta$ let $\varphi(w)\in\R$ be the angle, taken with sign, of the sector from the lift of $[o,\cdot]$ that ends at $w_0$ to the one that ends at $w$. Then $\varphi$ is continuous and increases by $A$ along one period of $\tilde\zeta$. In particular, it takes all values between $0$ and $A$ on the period that starts at $w_0$.
\end{enumerate}
\end{lemma}

\begin{proof}
Note that $\omega\le0$ on $D\setminus\{o\}$, and $\omega(\{o\})=2\pi-A<2\pi$.

(1) If two shortest paths from $o$ to $x$ are different, then we may assume that they contain arcs that have only their endpoints $a,b$ in common and bound a disc $Y\subset D$, where $a$ is closer to $o$, and that the two paths agree from $o$ to $a$, because one initial part can be replaced by the other. By~\eqref{eq:GB} the angles of $Y$ at $a$ and $b$ have sum at most $\omega(\Int Y)$. Suppose first that $o\in\Int Y$. The common part from $o$ to $a$ lies in $\Int Y$ except for $a$, and it divides the angle of $Y$ at $a$ into two sectors of angle at least $\pi$. This angle is then at least $2\pi$, but $\omega(\Int Y)<2\pi$, a contradiction. If $o\notin\Int Y$, then $\omega(\Int Y)\le0$, so both angles vanish. Then $Y$ is locally convex at its corners other than $o$, and it is $\CAT(0)$, by Lemma~\ref{lem:corner} if $a=o$ and by the Cartan--Hadamard theorem otherwise. The two arcs, which are shortest in $Y$, must therefore coincide, a contradiction.

(2) By~(1) the lifted paths do not cross, so the signed angles are defined and additive, and the generator of the group of deck transformations that corresponds to the positive direction of $\zeta$ increases $\varphi$ by $A$. Let $w,w'\in\zeta$ be close to each other, let $\beta$ be the angle of the sector between $[o,w]$ and $[o,w']$ on the side of the short arc $ww'$ of $\zeta$, and suppose $\beta>0$. A shortest path from $w$ to $w'$ is short, so it stays away from $o$, and together with the arc $ww'$ it forms a loop of small diameter, which is contractible in $D\setminus\{o\}$. If the shortest path leaves the sector across one of the paths $[o,w]$, $[o,w']$, it must then return across the same path, and by~(1) the excursion can be replaced by a subarc of that path. We may therefore choose the shortest path from $w$ to $w'$ in the sector. After removal of common segments it bounds together with $[o,w]$ and $[o,w']$ a disc $Y$ with three corners and with angle $\beta$ at $o$. By~\eqref{eq:GB} the sum of its three angles is at most $\pi$. If $0<\beta<\pi$, then the two other angles are less than $\pi$, so $Y\setminus\{o\}$ is locally convex, and $Y$ is $\CAT(0)$ by Lemma~\ref{lem:corner}. This bounds $\beta$ by the comparison angle, which tends to zero with $|ww'|$, because $\zeta$ has positive distance from $o$. If $\beta=\pi$, then the other two angles vanish, $\omega(\Int Y)=0$, and the turns of the sides vanish. So $Y$ is flat with straight sides, its developing map sends $\partial Y$ to a degenerate triangle, and the area of $Y$, which can be computed as a boundary integral, is zero, a contradiction. The case $\beta>\pi$ is excluded by the bound for the sum of the angles. This proves the continuity of $\varphi$.
\end{proof}

\begin{lemma}\label{lem:Xd}
Let $d\in\Met$.
\begin{enumerate}[label=(\arabic*)]
\item The space $X_d$ is complete, $\CAT(0)$ and uniquely geodesic. The space of directions at $\hp$ over $p_j$ is a line on which $\gamma_j$, or a conjugate of it, acts by a translation of length $\alpha_j(d)$. If the directions of two geodesics that start at $\hp$ are at distance at least $\pi$, then their union is a geodesic.
\item If $\alpha_j(d)\ge2\pi$, then $(S,d)$ is locally $\CAT(0)$ at $p_j$.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $o=p_j$ and apply Lemma~\ref{lem:radial} to a small open disc $D$ about $o$ and a Jordan curve $\zeta$ around $o$ in it. For every even $m$ with $\alpha_j(d)/m<\pi$ there are, by Lemma~\ref{lem:radial}(2), points $w_1,\dots,w_m\in\zeta$ such that the sectors between consecutive paths $[o,w_i]$ have angle $\alpha_j(d)/m$. Replace $w_i$ by the first point of $[o,w_i]$ on $\zeta$; this does not change the directions at $o$. Then the paths $[o,w_i]$ meet $\zeta$ only at $w_i$ and each other only at $o$, and they divide the closed disc bounded by $\zeta$ into $m$ closed sectors. Let $\varrho_0$ be the distance from $o$ to $\zeta$, and let $y_i$ be the point of $[o,w_i]$ at distance $\varrho_0/3$ from $o$. Let $c_i$ be a shortest path from $y_i$ to $y_{i+1}$ in the closed sector $D_i$ bounded by $[o,w_i]$, $[o,w_{i+1}]$ and an arc of $\zeta$. It does not meet $\zeta$, and it does not pass through $o$, because the angle at $o$ is less than $\pi$. It thus cuts off a disc $Y_i\subset D_i$ whose boundary consists, near $o$, of the two radial paths. By~\eqref{eq:GB} the sum of the angles of $Y_i$ is at most $\pi$. The angle at $o$ is positive, so the other two are less than $\pi$, and $Y_i\setminus\{o\}$ is locally convex, hence locally $\CAT(0)$. By Lemma~\ref{lem:corner}, $Y_i$ is $\CAT(0)$. Let $\varrho_1>0$ be smaller than the lengths of all radial sides of the discs $Y_1,\dots,Y_m$ and than the distances of $o$ to the $c_i$.

(1) By assumption $X_d$ is locally $\CAT(0)$ away from the points $\hp$. A punctured neighbourhood of $\hp$ is composed of lifts of the sectors, in a linear order. Take copies $Y_i$, $i\in\Z$, of the discs just constructed, where $Y_{i+m}$ is a copy of $Y_i$, and glue $Y_i$ to $Y_{i+1}$ along the initial segments of length $\varrho_1$ of the radial sides on $[o,w_{i+1}]$. These segments are complete and convex in $Y_i$ and $Y_{i+1}$. By Reshetnyak's gluing theorem~\cite[Theorem~II.11.1]{BH99} the result of gluing finitely many consecutive discs is $\CAT(0)$, and it is a convex subset of the result of gluing more of them. In the union over all $i\in\Z$, which is a geodesic space, every geodesic triangle is then contained in a $\CAT(0)$ subspace, and the union is $\CAT(0)$. The ball of radius $\varrho_1/2$ about $o$ in it is isometric to the ball of this radius about $\hp$ in $X_d$, because a curve of length less than $\varrho_1$ that joins two points of this ball stays at distance less than $\varrho_1$ from $o$, so it does not leave the discs, and it passes from one disc to the next through the common segments. Thus $X_d$ is locally $\CAT(0)$; being complete and simply connected, it is $\CAT(0)$ by the Cartan--Hadamard theorem. The description of the directions follows, because the angle of two geodesics from $\hp$ is the minimum of $\pi$ and of the sum of the angles of the sectors between them. If this sum is at least $\pi$, then the union of the two geodesics is a local geodesic, hence a geodesic.

(2) Let $\alpha_j(d)\ge2\pi$. Glue $Y_1,\dots,Y_{m/2}$ successively as in~(1), and in the same way $Y_{m/2+1},\dots,Y_m$, to obtain two $\CAT(0)$ spaces. In each of them the two radial segments of length $\varrho_1$ on the outer sides form the angle $\min(\alpha_j(d)/2,\pi)=\pi$ at $o$, so their union is a local geodesic, hence a geodesic and a convex subset. Glue the two spaces along these subsets. The result is $\CAT(0)$ by the gluing theorem, and a ball about $o$ in it is isometric to a ball about $p_j$ in $(S,d)$.
\end{proof}

\subsection{Convex functions on a cone of angle less than \texorpdfstring{$\pi$}{pi}}\label{sec:set-cone}
Let $\theta\in(0,\pi)$ and let $B_R\subset C_\theta$ be the open disc of radius $R$ about $0$. We say that a continuous function $u$ on $B_R$ is \emph{convex off $0$} if it is locally convex on $B_R\setminus\{0\}$. If $\sigma$ is an open sector of angle less than $\pi$ in the universal cover of $C_\theta\setminus\{0\}$, then $\sigma\cap B_R$ is a convex planar set, and the lift of $u$ is convex on it. By continuity this remains true for the closure, which contains $0$.

\begin{lemma}\label{lem:conv-cone}
Let $u$ be convex off $0$ on $B_R\subset C_\theta$, where $\theta<\pi$.
\begin{enumerate}[label=(\arabic*)]
\item We have $u\ge u(0)$.
\item If $|z|=r$ and $u(z)\le c$ for some $c\ge u(0)$, then $u\le c$ on the disc of radius $r\cos(\theta/2)$.
\item Let $z\ne0$ and let $p$ be a subgradient of $u$ at $z$. Then $p\cdot z\ge u(z)-u(0)\ge0$. The path $\lambda\mapsto z+\lambda p$, $\lambda\ge0$, satisfies $|z+\lambda p|\ge|z|$ and stays in a sector of angle at most $\pi/2$ about the ray through $z$. If $|u|\le m$ on $B_R$, then $|p|\le 2m/(R-|z|)$.
\item If $u(z)=|z|g(\alpha)$ in polar coordinates, then either $g=0$ or $g>0$ everywhere.
\end{enumerate}
\end{lemma}

\begin{proof}
The point $z$ has two consecutive lifts $z',z''$ at angular distance $\theta<\pi$. The function $u$ is convex on the closed triangle with vertices $0,z',z''$, and this triangle covers the disc of radius $r\cos(\theta/2)$, which gives~(2). On the side $[z',z'']$ we even have $u\le u(z)$. For~(1), let $u(0)=0$ and suppose that $m(r):=\min_{|z|=r}u<0$ for some $r$. If $z$ is a minimum point on the circle of radius $r$, then the midpoint of $[z',z'']$ has distance $r\cos(\theta/2)$ from $0$, so $m(r\cos(\theta/2))\le m(r)$. By iteration, $m(r\cos^k(\theta/2))\le m(r)<0$ for all $k$, which contradicts the continuity of $u$ at $0$.

For~(3), convexity on $[0,z]$ gives $u(0)\ge u(z)-p\cdot z$, and $u(z)\ge u(0)$ by~(1). Since $p\cdot z\ge0$, we have $|z+\lambda p|^2\ge|z|^2+\lambda^2|p|^2$, and the angle at $0$ between $z$ and $z+\lambda p$ is at most $\pi/2$. Along this path $u$ is convex, and its slope with respect to arc length is at least $|p|$. The path has length at least $R-|z|$ in $B_R$, so $|p|(R-|z|)\le2m$. For~(4), we have $g\ge0$ by~(1). If $g(\alpha_0)=0$, then~(2) with $c=0$ gives $u=0$ near $0$, hence $g=0$.
\end{proof}

\subsection{Convex surfaces}\label{sec:set-surfaces}
\begin{definition}\label{def:surface}
A \emph{future-convex Cauchy surface} in $M=M(h,\tau)$ is a closed Cauchy surface $\Sigma$ such that
\begin{enumerate}[label=(\roman*)]
\item near a point outside the particles, $\Sigma$ is, in a flat chart, a graph $t=f(z)$, where $f$ is a convex function all of whose subgradients have norm less than $1$;
\item near its intersection with $L_j$, $\Sigma$ is a graph $t=f(z)$ over a disc of $C_{\theta_j}$ in a chart of $\R^{2,1}_{\theta_j}$, where $f$ is continuous and convex off $0$, and all its subgradients at points $z\ne0$ have norm at most $1-\eps$ for some $\eps>0$.
\end{enumerate}
We write $p_j$ also for the point $\Sigma\cap L_j$. The induced intrinsic metric is denoted by $d_\Sigma$. We say that $\Sigma$ \emph{realizes} $d\in\Met$ if there is an isometry $(S,d)\to(\Sigma,d_\Sigma)$ in the isotopy class of the marking relative to $P$. Its lift composed with the developing map of $M$ is a $\rho_\tau$-equivariant map $\vp\colon X_d\to\R^{2,1}$, which we also call a realization of $d$ with holonomy $(h,\tau)$. Past-convex surfaces in the past-complete spacetimes are defined by time reversal.
\end{definition}

A \emph{support normal} at a point outside the particles is a vector $n\in\Hy^2$ whose slope is a subgradient of $f$. At $p_j$ the support normals are the elements $n$ of the hyperbolic cone $\Hy^2_{\theta_j}$ of angle $\theta_j$, with slope $p\in C_{\theta_j}$, for which
\begin{equation}\label{eq:supp-part}
f(z)-f(0)\ge l_p(z):=|p|\,|z|\cos\angle(p,z)\qquad\text{for all }z\text{ near }0 .
\end{equation}
Here $\angle(p,z)\in[0,\theta_j/2]$ is the angle in $C_{\theta_j}$. The number $l_p(z)$ is the maximum of $p\cdot z$ over the lifts of $z$ that are at angle less than $\pi$ from $p$. Let $D_j\subset\Hy^2_{\theta_j}$ be the set of support normals at $p_j$, and denote the apex of $\Hy^2_{\theta_j}$ again by $q_j$. By Lemma~\ref{lem:conv-cone}(1),
\begin{equation}\label{eq:vertical}
f(z)\ge f(0)\ \text{near }p_j,\qquad\text{that is, } q_j\in D_j .
\end{equation}

\begin{lemma}\label{lem:cone}
The functions $r^{-1}(f(rz)-f(0))$ decrease, as $r\to0$, to a function $|z|g(\alpha)$ that is convex off $0$. The set $D_j$ is compact and star-shaped about $q_j$. Either $g=0$ and $D_j=\{q_j\}$, or $g>0$ and $q_j$ is an interior point of $D_j$. If $\Sigma$ realizes $d$, then
\begin{equation}\label{eq:angle-area}
\alpha_j(d)=\theta_j+\Area(D_j).
\end{equation}
In particular, $D_j=\{q_j\}$ if and only if $\alpha_j(d)=\theta_j$.
\end{lemma}

\begin{proof}
The monotonicity follows from convexity on rays, and the limit is finite and Lipschitz with constant at most $1-\eps$. By~\eqref{eq:supp-part}, $p$ is the slope of an element of $D_j$ if and only if $g(\alpha)\ge|p|\cos(\alpha-\alpha_p)$ whenever $|\alpha-\alpha_p|\le\theta_j/2$, where $\alpha_p$ is the angular coordinate of $p$. Taking $\alpha=\alpha_p$ gives $|p|\le1-\eps$, so $D_j$ is compact. Since $g\ge0$ and the cosine is positive, $D_j$ is star-shaped. The alternative $g=0$ or $g>0$ is Lemma~\ref{lem:conv-cone}(4). If $g=0$, then $p=0$, while for $g>0$ all sufficiently small $p$ are admissible.

The blow-ups of $(\Sigma,d_\Sigma)$ at $p_j$ converge to the cone $K=\{t=|z|g(\alpha)\}$ with its intrinsic metric, by Lemma~\ref{lem:length} below. By Section~\ref{sec:set-metrics} the angle of this cone is $\alpha_j(d)$. We compute it, first for smooth $g$. Let $W(\alpha)=(g,\cos\alpha,\sin\alpha)/\sqrt{1-g^2}$ be the unit vector on the ray of $K$ with angle $\alpha$, and let $n(\alpha)\in\Hy^2$ be the normal of $K$ along this ray. The cone $K$ has angle $\int_0^{\theta_j}|W'|\,d\alpha$. We have $\langle W,n\rangle=0$ and $\langle W',n\rangle=0$, hence $\langle W,n'\rangle=0$. This means that $W(\alpha)$ is the unit vector normal to the curve $n$ in $\Hy^2$ that points out of $D_j$, and $W'(\alpha)$ is tangent to this curve. Therefore $\int|W'|\,d\alpha$ is the total geodesic curvature of $\partial D_j$ in $\Hy^2_{\theta_j}$, where the corners of $\partial D_j$ count with their exterior angles. If $g>0$, then $D_j$ is a disc that contains the apex, and the Gauss--Bonnet formula for $D_j$ gives $\int|W'|\,d\alpha=\theta_j+\Area(D_j)$. For general $g>0$, approximate $g$ by smooth functions $g_k>0$ with $g_k''+g_k\ge0$, uniformly and with $g_k'\to g'$ almost everywhere. The angle $\int_0^{\theta_j}(1-g^2-g'^2)^{1/2}(1-g^2)^{-1}d\alpha$ of $K$ and the area of $D_j$ depend continuously on $g$ in this sense. If $g=0$, both sides of~\eqref{eq:angle-area} equal $\theta_j$.
\end{proof}

By~\eqref{eq:angle-area} no convex Cauchy surface with particles of angles $\theta_j$ realizes a metric with $\alpha_j<\theta_j$, so the condition $\alpha_j(d)\ge\theta_j$ in the definition of $\Met$ is necessary.

\begin{lemma}\label{lem:mono}
Let $x,x'$ be points of a convex surface that lie in a common convex chart, or in a common chart about $L_j$ with lifts at angle less than $\pi$. Let $n,n'$ be support normals at $x,x'$. Then, in this chart,
\[
\langle x'-x,n\rangle\le0\le\langle x'-x,n'\rangle .
\]
In particular, $\langle x'-x,n'-n\rangle\ge0$.
\end{lemma}

\begin{proof}
These are the inequalities $f(z')\ge f(z)+p\cdot(z'-z)$ and $f(z)\ge f(z')+p'\cdot(z-z')$. In a chart about $L_j$, the sector between the lifts is a convex planar set on which $f$ is convex. If $x=p_j$, use~\eqref{eq:supp-part}.
\end{proof}

\subsection{Convergence of lengths and heights along geodesics}\label{sec:set-length}
\begin{lemma}\label{lem:length}
Let $D$ be an open disc in $\R^2$ or a disc about $0$ in $C_\theta$, $\theta<\pi$. Let $f_k,f$ be convex functions on $D$, convex off $0$ in the second case, with subgradients of norm at most $1-\eps$ for a fixed $\eps>0$, and let $f_k\to f$ uniformly.
\begin{enumerate}[label=(\arabic*)]
\item The length of the lift of a Lipschitz curve $c$ in $D$ to the graph of $f_k$ converges to the length of its lift to the graph of $f$.
\item If curves $c_k\colon[0,1]\to D$ with uniformly bounded Lipschitz constants converge uniformly to $c$, then the length of the lift of $c$ to the graph of $f$ is at most the lower limit of the lengths of the lifts of $c_k$ to the graphs of $f_k$.
\item The induced intrinsic metrics $d_{f_k}$ converge to $d_f$, uniformly on pairs of points of a smaller concentric disc $D'$ whose radius depends only on $\eps$ and on the radius of $D$. For $k$ large, shortest paths of $d_{f_k}$ between points of $D'$ stay in a fixed compact subset of $D$.
\end{enumerate}
The same holds for the graphs of rescaled functions $f_k(z)=r_k^{-1}f(r_kz)$ with $r_k\to0$.
\end{lemma}

\begin{proof}
Let $\Gamma_k(t)=(f_k(c_k(t)),c_k(t))$. Since the slopes are at most $1-\eps$, the lengths of graph curves and of their projections are comparable with constants that depend only on $\eps$. Points $t$ with $c(t)=0$ do not contribute in the case of $C_\theta$, since $c'=0$ at almost every such $t$, and we may work near points of $D\setminus\{0\}$.

(1) For almost every $t$ the derivatives $c'(t)$ and $(f\circ c)'(t)$, $(f_k\circ c)'(t)$ exist, and these are the derivatives at $0$ of the convex functions $\sigma\mapsto f(c(t)+\sigma c'(t))$ and $\sigma\mapsto f_k(c(t)+\sigma c'(t))$. Difference quotients of convex functions are monotone, so $(f_k\circ c)'(t)\to(f\circ c)'(t)$. The claim follows by dominated convergence.

(2) Pass to a subsequence that realizes the lower limit and for which the measures $|\Gamma_k'|dt$ converge weakly to a measure $\nu$ on $[0,1]$. Let $\Gamma(t)=(f(c(t)),c(t))$, and let $t_0\in(0,1)$ be a point at which $\Gamma$ is differentiable with $w=\Gamma'(t_0)\ne0$ and $c(t_0)\ne0$. By the support inequality, applied for $t>t_0$ and for $t<t_0$, $w$ is orthogonal to every support normal at $\Gamma(t_0)$. Hence $w$ is spacelike; put $u=w/|w|$. Let $\eta>0$. By upper semicontinuity of subdifferentials under uniform convergence~\cite[Theorem~24.5]{Roc70}, for $t$ close to $t_0$ and $k$ large all support normals $N$ of the graph of $f_k$ at $\Gamma_k(t)$ are so close to those of the graph of $f$ at $\Gamma(t_0)$ that $|\langle u,N\rangle|\le\eta$. For almost every such $t$ we have $\langle\Gamma_k'(t),N\rangle=0$. The projection $u^T=u+\langle u,N\rangle N$ of $u$ to the spacelike plane $N^\perp$ has $|u^T|^2=1+\langle u,N\rangle^2$, so
\[
\langle\Gamma_k'(t),u\rangle=\langle\Gamma_k'(t),u^T\rangle\le|\Gamma_k'(t)|\sqrt{1+\eta^2}.
\]
Integrating over $[t_0-\delta,t_0+\delta]$ and letting $k\to\infty$, we obtain $\nu([t_0-\delta,t_0+\delta])\sqrt{1+\eta^2}\ge\langle\Gamma(t_0+\delta)-\Gamma(t_0-\delta),u\rangle$. Divide by $2\delta$, let $\delta\to0$ and then $\eta\to0$. The density of $\nu$ at almost every $t_0$ is therefore at least $|\Gamma'(t_0)|$, and integration gives the claim.

(3) By the comparison of lengths, almost shortest curves between points of $D'$ stay in a compact subset of $D$. The estimate $\limsup d_{f_k}\le d_f$ follows from~(1), and $\liminf d_{f_k}\ge d_f$ follows from~(2) and the Arzel\`a--Ascoli theorem. Uniformity follows, since the metrics are equicontinuous. The proof for rescaled functions is the same.
\end{proof}

\begin{lemma}\label{lem:height}
Let $\vp\colon X_d\to\R^{2,1}$ be a realization, and let $\sigma\colon[0,T]\to X_d$ be a geodesic parametrized by arc length that meets no particle in $(0,T)$.
\begin{enumerate}[label=(\arabic*)]
\item For every $q\in\Hy^2$ the function $t\mapsto-\langle\vp(\sigma(t)),q\rangle$ is convex on $[0,T]$. The one-sided derivatives of $\vp\circ\sigma$ exist on $(0,T)$ and at the ends, and they are unit spacelike vectors.
\item If $\sigma(0)$ is not a particle and $n$ is a support normal at $\sigma(0)$, or if $\sigma(0)=\hp$ is a particle and $n=\dev\hq$, then $\langle\vp(\sigma(t))-\vp(\sigma(0)),n\rangle\le0$ for all $t\in[0,T]$. In the second case the height $-\langle\vp(\sigma(t)),\dev\hq\rangle$ is non-decreasing.
\end{enumerate}
\end{lemma}

\begin{proof}
Convexity is a local property, so consider $\sigma$ near an interior time, in a chart where the surface is the graph of $f$. Let $f_\eps$ be mollifications of $f$. A geodesic of the smooth graph of $f_\eps$ has acceleration $\mathrm{II}(\sigma',\sigma')N$, where $N$ is the future unit normal and $\mathrm{II}\ge0$. As $-\langle N,q\rangle\ge1$, the function $-\langle\sigma,q\rangle$ is convex. By Lemma~\ref{lem:length}(3) the metrics $d_{f_\eps}$ converge to $d_f$, and short geodesics converge, since those of the limit are unique. The limit function is therefore convex, and by continuity it is convex on $[0,T]$. Every linear function on $\R^{2,1}$ is a difference of two functions of the form $-\langle\cdot,\lambda q\rangle$ with $\lambda>0$ and $q\in\Hy^2$, so one-sided derivatives exist, with limits at the ends that are finite because the slopes of the surface are bounded away from $1$. They have norm $1$ at almost every time, hence at every time by one-sided continuity.

For~(2), the function $-\langle\vp(\sigma(t))-\vp(\sigma(0)),n\rangle$ is convex, vanishes at $t=0$, and is non-negative for small $t$ by the support inequality or by~\eqref{eq:vertical}. It is then non-negative and non-decreasing on $[0,T]$.
\end{proof}

\subsection{Uniqueness of maximal extensions}\label{sec:set-max}
In~\cite[Section~4.3]{BS16} it is stated that the existence and uniqueness of maximal GH extensions can be proved in the presence of particles as in the anti-de Sitter case. We include a proof of uniqueness.

\begin{lemma}\label{lem:maxext}
Let $M_1$ and $M_2$ be flat GH spacetimes with particles that have no proper GH extension with the same Cauchy surface. Suppose that both contain the same neighbourhood of a compact Cauchy surface $\Sigma_0$. Then the identity near $\Sigma_0$ extends to an isometry $M_1\to M_2$.
\end{lemma}

\begin{proof}
A \emph{common piece} is an open set $U\subset M_1$, GH with Cauchy surface $\Sigma_0$, together with an isometric embedding $\psi\colon U\to M_2$ that is the identity near $\Sigma_0$ and whose image is GH with Cauchy surface $\Sigma_0$. If $x\in U\cap J^+(\Sigma_0)$, then
\begin{equation}\label{eq:past-in}
J^-(x)\cap J^+(\Sigma_0)\subset U .
\end{equation}
Otherwise a past causal curve from $x$ leaves $U$ before it meets $\Sigma_0$, and its part in $U$ can be extended to an inextendible causal curve of $U$ that does not meet $\Sigma_0$ in the past of $x$, which is impossible. The same holds for $\psi(U)$ in $M_2$ and for the past of $\Sigma_0$. Two such embeddings $\psi,\psi'$ agree at common points: follow a causal curve down to $\Sigma_0$, where they agree, and use that they are local isometries. In the same way, if $\psi(x)=\psi'(x')$, then a past causal curve from this point lies in both images by~\eqref{eq:past-in}, and its two preimages agree near $\Sigma_0$, hence $x=x'$. It follows that the union of all common pieces is a common piece. Let $(U,\psi)$ be this largest one.

If the space $M_1\cup_UM_2$ obtained by gluing along $\psi$ is Hausdorff, then it is a GH extension of both spacetimes, so $M_1=U$ and $\psi(U)=M_2$, and we are done. Otherwise there are $u_k\in U$ with $u_k\to m_1\in M_1\setminus U$ and $\psi(u_k)\to m_2\in M_2\setminus\psi(U)$. We call $(m_1,m_2)$ a \emph{non-separated pair}. By symmetry we may assume that it lies in the future of $\Sigma_0$.

\emph{Step 1 (Pasts correspond).} If $x\in I^-(m_1)\cap I^+(\Sigma_0)$, then $x\in I^-(u_k)$ for $k$ large, so $x\in U$ by~\eqref{eq:past-in} and $\psi(x)\in J^-(m_2)$. As $I^-(m_1)$ is open and $\psi$ is open, $\psi$ maps $I^-(m_1)\cap I^+(\Sigma_0)$ into $I^-(m_2)$. By symmetry it maps this set onto $I^-(m_2)\cap I^+(\Sigma_0)$. Since a point is determined by its past, $m_1$ determines $m_2$, and conversely.

\emph{Step 2 (A minimal pair).} Let $Z=\partial U\cap J^-(m_1)\cap J^+(\Sigma_0)$, a compact set. Let $m'\in Z$ and choose $x_k\in I^-(m_1)\cap I^+(\Sigma_0)$ with $x_k\to m'$. The points $\psi(x_k)$ lie in the compact set $J^-(m_2)\cap J^+(\Sigma_0)$, so a subsequence converges to a point $w$. If $w=\psi(u)$ with $u\in U$, then $x_k\to u$ and $m'=u\in U$, which is impossible. Consequently $(m',w)$ is a non-separated pair. Replace $m_1$ by a point of $Z$ at which a time function of $M_1$ is minimal, and $m_2$ by the corresponding point. Then
\begin{equation}\label{eq:min-pair}
J^-(m_1)\cap J^+(\Sigma_0)\setminus\{m_1\}\subset U .
\end{equation}
The analogue of~\eqref{eq:min-pair} holds for $m_2$. To see this, let $m'\ne m_2$ be a point of $J^-(m_2)\cap J^+(\Sigma_0)$ that is not in $\psi(U)$. Choose $w_k\in I^-(m_2)$ with $w_k\to m'$, and let $x\in J^-(m_1)$ be a limit point of $\psi^{-1}(w_k)$. If $x\in U$, then $\psi(x)=m'$, which is impossible. This leaves $x=m_1$ by~\eqref{eq:min-pair}, and $m'=m_2$ by Step~1, a contradiction.

\emph{Step 3 (Matching near the pair).} Let $c$ be a timelike geodesic in $I^-(m_1)$ that ends at $m_1$. If $m_1$ lies on a particle, let $c$ be the particle. Every limit point $e$ of $\psi(c(t))$ as $c(t)\to m_1$ lies outside $\psi(U)$, as in Step~2, so $(m_1,e)$ is a non-separated pair and $e=m_2$. Thus $\psi\circ c$ is a geodesic that ends at $m_2$. In flat charts along $c$ and $\psi\circ c$, which reach $m_1$ and $m_2$, the map $\psi$ is near $c$ given by one isometry of $\R^{2,1}$, or of $\R^{2,1}_{\theta}$ if $c$ is a particle, because it carries parallel frames to parallel frames. Near $c$ it therefore agrees with an isometry $\Psi$ from a neighbourhood of $m_1$ onto a neighbourhood of $m_2$ with $\Psi(m_1)=m_2$. If only $m_2$ were on a particle, we would obtain a contradiction by exchanging the roles of $M_1$ and $M_2$, since particles are closed sets.

\emph{Step 4 (Enlargement).} Let $b\in c$ be close to $m_1$, let $a$ lie slightly beyond $m_1$ on the continuation of $c$, and put $B=I^+(b)\cap I^-(a)$ and $B'=\Psi(B)=I^+(\psi(b))\cap I^-(\Psi(a))$. These are small causal diamonds. The set $U\cap B$ is connected: from $x\in U\cap B$ follow a timelike curve in $B$ down towards $b$; by~\eqref{eq:past-in} it stays in $U$, and near $b$ the diamond $B$ is connected and contained in $I^-(m_1)$, hence in $U$. Since $\Psi=\psi$ near $c$, it follows that $\Psi=\psi$ on $U\cap B$. In the same way $\Psi^{-1}=\psi^{-1}$ on $\psi(U)\cap B'$. When $a\to m_1$ for fixed $b$, the compact sets $(J^-(a)\cap J^+(\Sigma_0))\setminus U$ shrink to $\{m_1\}$ by~\eqref{eq:min-pair}, so they are contained in $B$ if $a$ is close to $m_1$. The same holds in $M_2$. Hence $U'=U\cup(I^-(a)\cap I^+(\Sigma_0))\subset U\cup B$, and $\psi$ and $\Psi|_B$ define an isometric map $\psi'$ on $U'$. It is injective: if $\psi(x)=\Psi(y)$ with $x\in U$ and $y\in B\cap U'$, then this point lies in $\psi(U)\cap B'$, so $x=y$. Both $U'$ and $\psi'(U')$ contain the past, down to $\Sigma_0$, of each of their points in the future of $\Sigma_0$, so they are GH with Cauchy surface $\Sigma_0$. Since $m_1\in U'\setminus U$, this contradicts the choice of $U$.
\end{proof}
\space
\section{Convex surfaces and support functions}\label{sec:dict}

Throughout this section $\Sigma$ is a future-convex Cauchy surface of $M=M(h,\tau)$. Fix a smooth surface $\Sigma_0\subset M$ given by~\eqref{eq:phi-s} with an equivariant function $s_0$ such that $0<b_-\le A_{s_0}\le B$ for constants $b_-,B$. We may take $s_0=s^a_\tau-T_0$, so that $A_{s_0}$ is a multiple of $h$ near the cone points.

\subsection{The normal flow}\label{sec:dict-flow}
We begin with the flow of $\Sigma_0$ and with single geodesics.

\begin{lemma}\label{lem:flow}
\begin{enumerate}[label=(\arabic*)]
\item The normal flow $E_0\colon S\times(0,\infty)\to M$ of $\Sigma_0$, given in the developed picture by $(y,t)\mapsto\vp_0(y)+t\dev y$, is a homeomorphism onto $I^+(\Sigma_0)$ that maps $\{p_j\}\times(0,\infty)$ into $L_j$.
\item Let $c$ be a future-directed timelike geodesic with unit velocity $n\in\Hy^2$ in the developed picture. Then $c$ can be continued to infinite length unless it hits a particle. As long as it is in $I^+(\Sigma_0)$, write $c(\lambda)=E_0(y(\lambda),t(\lambda))$, let $\eta(\lambda)$ be the distance of $n$ and $\dev y(\lambda)$ in $\Hy^2$, and let $n^T$ be the component of $n$ orthogonal to $\dev y(\lambda)$. Then
\begin{equation}\label{eq:flow}
\begin{gathered}
t'=\cosh\eta,\qquad y'=(A_{s_0}+t)^{-1}n^T,\qquad |n^T|=\sinh\eta,\\
(\cosh\eta)'=-\langle n^T,(A_{s_0}+t)^{-1}n^T\rangle\le0 .
\end{gathered}
\end{equation}
\end{enumerate}
In particular, $M$ is future-complete except for geodesics that hit a particle.
\end{lemma}

\begin{proof}
(1) The metric $-dt^2+h((A_{s_0}+t)\cdot,(A_{s_0}+t)\cdot)$ on $S\times(0,\infty)$, together with a neighbourhood of $\Sigma_0$, is a GH extension of this neighbourhood. By Lemma~\ref{lem:maxext} and the existence of maximal extensions it embeds into $M$, and the image is an open subset of $I^+(\Sigma_0)$. Suppose that a future causal curve from $\Sigma_0$ leaves the image, and let $z$ be the first point outside. A point $E_0(y,t)$ has timelike distance at least $t$ from $\Sigma_0$. The set $J^-(z)\cap J^+(\Sigma_0)$ is compact, so $t$ is bounded on the part of the curve before $z$. This part lies in the compact set $E_0(S\times[0,T])$ for some $T$, which then contains $z$, a contradiction.

(2) A causal geodesic that has not hit a particle either ends on a particle or leaves the compact set $J^+(c(0))\cap J^-(\Sigma_0)$ and enters $I^+(\Sigma_0)$. There, differentiation of $c(\lambda)=\vp_0(y)+t\dev y$ gives $n=(A_{s_0}+t)y'+t'\dev y$, which is the first three equations of~\eqref{eq:flow}. Moreover $(\cosh\eta)'=-\langle n,d\dev(y')\rangle=-\langle n^T,y'\rangle$. This shows that $\eta$ does not increase, $t'$ is bounded, and $|y'|\le\sinh\eta/(t+b_-)$ is bounded. On a finite interval of $\lambda$ the curve $(y,t)$ converges in $S\times(0,\infty)$, so $c$ can be continued unless the limit lies on a particle.
\end{proof}

Let
\[
\Nor:=\{(x,n):x\in\Sigma\setminus\{p_1,\dots,p_n\},\ n\text{ a support normal at }x\}\ \cup\ \bigcup_{j=1}^n\{p_j\}\times D_j,
\]
with the topology of the unit tangent bundle in charts, and put $p_j^*:=(p_j,q_j)\in\Nor$. For $(x,n)\in\Nor$ and $\lambda\ge0$ let $E(x,n,\lambda)$ be the point at distance $\lambda$ from $x$ on the geodesic that starts at $x$ in the direction $n$.

\begin{lemma}\label{lem:N-surface}
$\Nor$ is a closed surface. The fibres of the projection $\Nor\to\Sigma$ are points, segments, compact convex discs in $\Hy^2$, and the discs or points $\{p_j\}\times D_j$.
\end{lemma}

\begin{proof}
Compactness is clear, since the slopes are bounded away from $1$. In a convex chart $\Nor$ is the graph of the subdifferential of a convex function, a maximal monotone relation, and $(z,p)\mapsto z+p$ is a homeomorphism onto an open set by Minty's theorem. In a chart about $L_j$ consider the map $(z,p)\mapsto z+p\in C_{\theta_j}$, where for $z=0$ the image is $p$. By Lemma~\ref{lem:conv-cone}(3) the path from $z$ to $z+p$ stays in a sector of angle at most $\pi/2$ about $z$. If two pairs $(z,p),(z',p')$ have the same image, choose lifts of $z,z'$ at angle less than $\pi$ for which the lifts of the images agree. Then $z'-z=p-p'$, while $(z'-z)\cdot(p'-p)\ge0$ by monotonicity, so the pairs agree. A point $w$ of a neighbourhood of the slopes of $D_j$ is an image: let $z$ minimize $f(z)+\frac12d_{C_{\theta_j}}(z,w)^2$ over a small closed disc; for $w$ close to the compact set of slopes of $D_j$ the minimum is attained in the interior. Distances in $C_{\theta_j}$ are realized by segments that do not pass through $0$, as $\theta_j<\pi$. If $z\ne0$, then $w-z$, taken along any such shortest segment from $z$ to $w$, is a subgradient of $f$ at $z$. If $z=0$, then $f(z')-f(0)\ge l_w(z')-\frac12|z'|^2$ for small $z'$, and $w$ is the slope of an element of $D_j$ by homogeneity. By invariance of domain, the map is a homeomorphism from a neighbourhood of $\{p_j\}\times D_j$ onto an open subset of $C_{\theta_j}$.
\end{proof}

\begin{proposition}\label{prop:E}
$E$ is defined on $\Nor\times(0,\infty)$ and is a homeomorphism onto $I^+(\Sigma)$. It maps exactly the points $(p_j^*,\lambda)$ into $L_j$. For $\lambda>0$ the set $\Sigma_\lambda:=E(\Nor\times\{\lambda\})$ is a future-convex Cauchy surface of class $C^{1,1}$ that is orthogonal to the particles. Its only support normal at $E(x,n,\lambda)$ is $n$, and the map $E(x,n,\lambda)\mapsto n$ is locally $1/\lambda$-Lipschitz from $\Sigma_\lambda$ to $\Hy^2$.
\end{proposition}

\begin{proof}
\emph{Step 1 (Local injectivity).} Let $x,x'$ lie in a common chart, in the case of a chart about $L_j$ with lifts at angle less than $\pi$, and suppose that $x+\lambda n=x'+\lambda'n'$. Let $\eta$ be the distance of $n$ and $n'$. Pairing $x'-x=\lambda n-\lambda'n'$ with $n$ and with $n'$, Lemma~\ref{lem:mono} gives $\lambda\ge\lambda'\cosh\eta$ and $\lambda'\ge\lambda\cosh\eta$, whence $\lambda=\lambda'$, $n=n'$ and $x=x'$. In a chart about $L_j$, a geodesic in the direction of a support normal at $z$ with slope $p$ projects to the path $z+\mu p$ of Lemma~\ref{lem:conv-cone}(3) and turns about $0$ by at most $\pi/2$, so two such geodesics that meet have starting points with lifts at angle less than $\pi$. More generally, for $\lambda=\lambda'$,
\begin{equation}\label{eq:parallel}
|x'+\lambda n'-x-\lambda n|^2=|x'-x|^2+2\lambda\langle x'-x,n'-n\rangle+\lambda^2|n'-n|^2\ge\lambda^2|n'-n|^2 ,
\end{equation}
and $\langle x'+\lambda n'-x-\lambda n,n\rangle=\langle x'-x,n\rangle+\lambda(\langle n',n\rangle+1)\le0$. So $E(\cdot,\lambda)$ is, locally and as long as no particle is hit, a homeomorphism onto a spacelike surface that is locally convex with support normal $n$ at $E(x,n,\lambda)$.

\emph{Step 2 (Velocities are bounded).} Let $\Lambda<\infty$. By Lemma~\ref{lem:flow}(2) and compactness of $\Nor$, the geodesics $E(x,n,\cdot)$ on $[0,\Lambda]$, stopped when they hit a particle at which they did not start, lie in a compact subset of $M$. In this set fix a Riemannian metric that is $dt^2+g_{C_{\theta_j}}$ near $L_j$. A time function increases along a causal curve at a rate at least proportional to its Riemannian length, so these geodesics have bounded Riemannian length and cross a bounded number of flat charts of a finite cover. As the velocity is constant in each chart, all velocities of these geodesics lie in a compact set of unit timelike vectors.

\emph{Step 3 (No normal hits a particle).} Suppose that some geodesic $E(\xi,\cdot)$ with $\xi\ne p^*_1,\dots,p^*_n$ meets a particle at a positive time, and let $\lambda^*$ be the infimum of these times. Then $\lambda^*>0$: away from the points $p_j$ this is clear by compactness, and in a chart about $L_j$ it follows from Lemma~\ref{lem:conv-cone}(3) for $z\ne0$, and for $z=0$, $p\ne0$ it is clear. Let $0<\lambda<\lambda^*$. By Step~1 the composition of $E(\cdot,\lambda)\colon\Nor\to M$ with the projection $M\to S$ along the lines of a timelike vector field tangent to the particles is a local homeomorphism. It is a covering, since $\Nor$ is compact, and $p_j$ has the only preimage $p_j^*$. It is therefore a homeomorphism, and $\Sigma_\lambda$ is a Cauchy surface that meets $L_j$ in the point $E(p_j^*,\lambda)$. In a tube about the segment $E(p^*_j\times[\lambda^*/2,\lambda^*])$ the surface $\Sigma_\lambda$ is, by achronality, the graph over a disc of $C_{\theta_j}$ of a function $f_\lambda$ with Lipschitz constant at most $1$, and the radius $r_1$ of this disc does not depend on $\lambda$. By Step~1 $f_\lambda$ is convex off $0$. Now let $E(\xi_k,\lambda_k)\in L_j$ with $\lambda_k\to\lambda^*$, and let $\lambda<\lambda^*$ be close to $\lambda^*$. By Step~2 the distance of $E(\xi_k,\lambda)$ to $L_j$ is at most $C(\lambda_k-\lambda)$. For $\lambda$ close to $\lambda^*$ and $k$ large this is less than $r_1$, so $E(\xi_k,\lambda)$ is a point of the graph of $f_\lambda$ over some $z\neq0$. By Lemma~\ref{lem:conv-cone}(3), the geodesic that starts there in the direction of the support normal does not come closer to $L_j$ as long as it is in the tube. By Step~2 it stays in the tube until time $\lambda_k$ if $\lambda_k-\lambda$ is small. So it does not hit $L_j$ at time $\lambda_k$, a contradiction.

\emph{Step 4 (Global statements).} By Step~3 and Lemma~\ref{lem:flow}(2), $E$ is defined for all $\lambda>0$, and by the argument in Step~3 every $\Sigma_\lambda$ is an embedded Cauchy surface. For $\lambda'>\lambda$, every point of $\Sigma_{\lambda'}$ lies in $I^+(\Sigma_\lambda)$, so the surfaces are disjoint, and $E$ is injective. Let $z\in I^+(\Sigma)$ and let $\lambda_0$ be the supremum of the $\lambda$ with $z\in J^+(\Sigma_\lambda)$. It is positive, since $\Sigma_\lambda\to\Sigma$ as $\lambda\to0$, and finite, since a point of $J^+(\Sigma_\lambda)$ has timelike distance at least $\lambda$ from $\Sigma$. The surfaces $\Sigma_\lambda$ depend continuously on $\lambda$, so $z\in\Sigma_{\lambda_0}$. This proves that $E$ is a bijection onto $I^+(\Sigma)$, and it is a homeomorphism by invariance of domain. By Step~1, $n$ is a support normal of $\Sigma_\lambda$ at $E(x,n,\lambda)$. It is the only one: at points of $\Sigma_\lambda$ where the tangent plane exists the support normal is unique, and as such points $E(\xi_k,\lambda)$ converge to $E(\xi,\lambda)$, we have $\xi_k\to\xi$, so the normals converge to that of $\xi$; and the subdifferential of a convex function at a point is the closed convex hull of the limits of gradients at nearby points~\cite[Theorem~25.6]{Roc70}. For $\xi=p_j^*$ the same argument, applied to the tangent cone, shows that its function $g$ vanishes. Altogether, $\Sigma_\lambda$ is of class $C^1$ and orthogonal to the particles. Since $|n'-n|$ is at least the distance of $n,n'$ in $\Hy^2$, inequality~\eqref{eq:parallel}, applied to the points of a fine partition of a curve in $\Sigma_\lambda$, shows that the normal is $1/\lambda$-Lipschitz for the intrinsic metric.
\end{proof}

By Proposition~\ref{prop:E}, $\Nor$ is homeomorphic to each $\Sigma_\lambda$ by a homeomorphism that sends $p_j^*$ to $\Sigma_\lambda\cap L_j$. The markings of the surfaces $\Sigma_\lambda$ in $M$ give one marking of $\Nor$, relative to $P^*=\{p_1^*,\dots,p_n^*\}$. As $\lambda\to0$, the composition of $E(\cdot,\lambda)$ with the projection of $\Sigma_\lambda$ to $\Sigma$ along a timelike vector field tangent to the particles converges uniformly to the projection $\Nor\to\Sigma$, which is thus a uniform limit of homeomorphisms $(\Nor,P^*)\to(\Sigma,P)$ in the class of the markings.

Let $\Nor^\circ=\Nor\setminus P^*$, let $\widetilde\Nor$ be its universal cover, and denote by
\[
\vp\colon\widetilde\Nor\to\R^{2,1},\qquad\nu\colon\widetilde\Nor\to\Hy^2
\]
the developed maps $(x,n)\mapsto x$ and $(x,n)\mapsto n$. They extend continuously to the completion points over $P^*$, and they are equivariant under $\rho_\tau$ and $\rho$.

\subsection{The map to \texorpdfstring{$(S,h)$}{(S,h)}}\label{sec:dict-pi}
\begin{proposition}\label{prop:pi}
For $\xi\in\Nor$ let $f_\lambda(\xi)\in S$ be the point $y$ with $E(\xi,\lambda)=E_0(y,t)$, for $\lambda$ large. The maps $f_\lambda\colon\Nor\to S$ are homeomorphisms in the class of the markings, $f_\lambda(p_j^*)=q_j$, and they converge uniformly, as $\lambda\to\infty$, to a map $\pr\colon\Nor\to(S,h)$. The lift $\tilde\pr\colon\widetilde\Nor\to\hX$ satisfies
\begin{equation}\label{eq:devpi}
\dev\circ\tilde\pr=\nu .
\end{equation}
\end{proposition}

\begin{proof}
Let $\Lambda$ be larger than the timelike distance from $\Sigma$ to any point of $\Sigma_0\cap I^+(\Sigma)$. For $\lambda\ge\Lambda$ no point of $\Sigma_\lambda$ lies in $J^-(\Sigma_0)$, so $\Sigma_\lambda\subset I^+(\Sigma_0)$. Every flow line of $\Sigma_0$ meets the Cauchy surface $\Sigma_\lambda$ exactly once, so $f_\lambda$ is a homeomorphism; it is in the class of the markings, and $f_\lambda(p_j^*)=q_j$.

By compactness $\eta\le H$ at $\lambda=\Lambda$ for all $\xi$, with the notation of~\eqref{eq:flow}. Then $t\le t(\Lambda)+(\lambda-\Lambda)\cosh H$, and~\eqref{eq:flow} gives
\[
\eta'\le-\frac{\sinh\eta}{t+B}\le-\frac{\eta}{t+B},\qquad|y'|\le\frac{\sinh\eta}{t+b_-}\le\frac{B}{b_-}|\eta'| .
\]
It follows that $\eta\to0$ uniformly. Since the part of the path $y$ after time $\lambda$ has length at most $(B/b_-)\eta(\lambda)$, the points $f_\lambda(\xi)=y(\lambda)$ converge uniformly. The lifted paths converge in $\hX$, and the image of the limit under $\dev$ is $n$ because $\eta\to0$.
\end{proof}

\subsection{Contact sets}\label{sec:dict-contact}
The results of this and the next subsection are local, and we need them also for surfaces that are not yet known to lie in $M(h,\tau)$. For this reason, let $d\in\Met$, and let $\vp\colon X_d\to\R^{2,1}$ be a $\rho_\tau$-equivariant map that satisfies (i) and (ii) of Definition~\ref{def:surface} locally: it is locally an isometry onto a convex graph as in~(i), and near each $\hp$ it is the developed form of a graph as in~(ii). Such a $\vp$ has a surface $\Nor$ of support normals with maps $\vp$, $\nu$ on $\widetilde\Nor$ as above, and we assume that
\begin{equation}\label{eq:hyp-pi}
\parbox{0.86\textwidth}{there is a map $\pr\colon\Nor\to(S,h)$ with $\pr(p_j^*)=q_j$ and $\dev\circ\tilde\pr=\nu$ that is a uniform limit of homeomorphisms $(\Nor,P^*)\to(S,P)$ in the class of the marking.}
\end{equation}
By Proposition~\ref{prop:pi} this holds for the realizations given by Cauchy surfaces of $M(h,\tau)$. For $T>0$ put $\vp_T:=\vp+T\nu$. By Step~1 of the proof of Proposition~\ref{prop:E}, $\vp_T$ is locally an embedding of $\Nor$ as a convex surface of class $C^{1,1}$, with $\nu$ as its unique support normal, and $\Nor$ with the metric induced by $\vp_T$ is orthogonal to the particle at $p_j^*$. We denote $\Nor$ with this metric by $\Nor^{(T)}$. By~\eqref{eq:parallel},
\begin{equation}\label{eq:pi-lip}
\pr\colon\Nor^{(1)}\to(S,h)\ \text{ is $1$-Lipschitz.}
\end{equation}

For $y\in S$ let $K_y=\pr^{-1}(y)$ be the \emph{contact set} of $y$. For $y\in X$ the set $K_y\subset\widetilde\Nor$ is defined in the same way, with $\tilde\pr$.

\begin{lemma}\label{lem:fibres}
\begin{enumerate}[label=(\arabic*)]
\item Every $K_y$ is compact and connected, and it is the intersection of a decreasing sequence of closed discs. If $y\ne q_j$ for all $j$, then a neighbourhood of $K_y$ is a disc in $\Nor^\circ$, and it lifts homeomorphically to $\widetilde\Nor$.
\item $\tilde\pr$ is constant on every connected subset of $\widetilde\Nor$ on which $\nu$ is constant. For $y\in X$, $\tilde\pr^{-1}(y)$ is connected and compact, and it is a connected component of $\nu^{-1}(\dev y)$. The components of $\nu^{-1}(\dev\hq)$ that $\tilde\pr$ maps to $\hq$ are lifts of components of $K_{q_j}\setminus\{p_j^*\}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Let $f_k\to\pr$ uniformly, with homeomorphisms $f_k$ in the class of the marking. For a small closed disc $B$ about $y$ and $k$ large, $f_k^{-1}(B)$ is a closed disc that contains $K_y$ in its interior and is contained in $\pr^{-1}(B')$ for a slightly larger disc $B'$. Taking smaller and smaller $B$, we obtain a decreasing sequence of closed discs with intersection $K_y$; in particular $K_y$ is connected. If $y\ne q_j$, these discs do not contain the points $p_i^*$.

(2) If $\nu$ is constant on a connected set $C$, then $\tilde\pr(C)$ is a connected subset of $\dev^{-1}(\text{point})$. This set is countable, hence totally disconnected, so $\tilde\pr(C)$ is a point. For $y\in X$, $\tilde\pr^{-1}(y)$ is a homeomorphic lift of a contact set by~(1), and $\nu$ is constant on it by~\eqref{eq:devpi}. The last statement is clear.
\end{proof}

\begin{lemma}\label{lem:contact}
Let $y\in X$. The map $\vp$ sends $K_y\subset\widetilde\Nor$ homeomorphically onto a compact convex subset of a plane orthogonal to $\dev y$. The $d$-length of curves in $K_y$ equals the length of their images. The distance of two points of $K_y$, measured by the $d$-length of curves in $K_y$, is the distance of their images.
\end{lemma}

\begin{proof}
On $K_y$ the maps $\vp$ and $\vp_T$ differ by the translation by $T\dev y$. Fix $T>0$. The points $p_j^*$ are not in $K_y$, and the convex surface $\Nor^{(T)}$ has a unique support normal at each point. Let $\xi\in K_y$. In a convex chart about $\xi$, the points $\xi'$ with $\langle\vp_T(\xi')-\vp_T(\xi),\dev y\rangle=0$ form a planar convex set, the contact set of the support plane at $\xi$. They have the normal $\dev y$, so they lie in $K_y$ by Lemma~\ref{lem:fibres}(2). Conversely, points of $K_y$ in this chart have normal $\dev y$ and lie in the support plane by Lemma~\ref{lem:mono}. The set $K_y$, which is compact and connected, is therefore locally isometric to planar convex sets, and $\vp_T$ immerses it in a plane. A shortest path in $K_y$ is locally straight, and its image is a segment of the same length; this makes $\vp_T$ an isometric embedding of $K_y$ with convex image. Since $\vp$ is $1$-Lipschitz for lengths and the curves in question are images of curves under a translate of $\vp_T$, the lengths agree.
\end{proof}

\begin{lemma}\label{lem:faces}
\begin{enumerate}[label=(\arabic*)]
\item Either $K_{q_j}=\{p_j^*\}$, or $K_{q_j}$ is isometric to a closed set $\{(r,\alpha):r\le R(\alpha)\}\subset C_{\theta_j}$ in polar coordinates about $p_j^*$, where $R$ is a positive continuous function. In the second case $\vp$ maps the lifts of its radial segments to straight segments of the same length orthogonal to $\dev\hq_j$.
\item Suppose that $y\in X$ and that the image of $K_y$ in $\Sigma$ or $X_d$ contains a point over $p_j$. Then this point is an extreme point of the convex set $\vp(K_y)$, and if $\vp(K_y)$ has interior, its angle there is at most $\theta_j$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) We work on $\Nor^{(T)}$ with $T>0$. Near $p_j^*$ it is a graph over $C_{\theta_j}$ of a function $f_T\geq f_T(0)$ with $K_{q_j}=\{f_T=f_T(0)\}$. If $K_{q_j}\ne\{p_j^*\}$, then $p_j^*$ is not isolated in the connected set $K_{q_j}$, and Lemma~\ref{lem:conv-cone}(2) shows that $K_{q_j}$ contains a disc about $p_j^*$. Off $p_j^*$ the set $K_{q_j}$ is locally isometric to planar convex sets, as in the proof of Lemma~\ref{lem:contact}. A shortest path inside $K_{q_j}$ from $p_j^*$ to a point $\xi$ is locally straight, so it is a radial segment, and it does not return to $p_j^*$. Two different such paths to the same point would bound a disc, by Lemma~\ref{lem:fibres}(1) contained in $K_{q_j}$, that is flat with geodesic sides and at most two corners; by the Gauss--Bonnet formula both angles would vanish, which is impossible. This proves that $K_{q_j}$ is star-shaped as stated. The function $R$ is bounded below, upper semicontinuous since $K_{q_j}$ is closed, and lower semicontinuous since $K_{q_j}$ is locally convex and contains a disc about the centre. The second statement holds since $\nu=\dev\hq_j$ on $K_{q_j}$.

(2) Near the point in question, $\vp(K_y)$ is given in the tangent cone $\{t=|z|g(\alpha)\}$ by the rays on which $g(\alpha)=|p|\cos(\alpha-\alpha_p)$, where $p\ne0$ is the slope of $\dev y$. This set of angles $\alpha$ is an interval, by convexity. If its length were larger than $\theta_j$, then $\cos(\alpha-\alpha_p)=\cos(\alpha+\theta_j-\alpha_p)$ would hold on an open set of $\alpha$, which is false. The length of the interval is thus at most $\theta_j<\pi$.
\end{proof}

\subsection{The support function}\label{sec:dict-support}
Let $\vp$ be as in Section~\ref{sec:dict-contact}. If $\xi,\xi'$ are nearby points of $\widetilde\Nor$ with the same normal $n$, then $\langle\vp(\xi)-\vp(\xi'),n\rangle=0$ by Lemma~\ref{lem:mono}. Consequently $\langle\vp,\nu\rangle$ is constant on the sets $K_y$, including those over the cone points, and there is a unique function $s$ on $\hX$, the \emph{support function} of $\vp$, such that
\begin{equation}\label{eq:support}
s(\tilde\pr(\xi))=\langle\vp(\xi),\nu(\xi)\rangle .
\end{equation}
It is equivariant with data $(h,\tau)$. It is also continuous: the difference of $s$ and a continuous equivariant function with the same data is a function on $S$, and this difference is continuous since $\pr$ is a closed map. If $\Sigma$ is given by~\eqref{eq:phi-s}, this definition gives back the function $s$ in~\eqref{eq:phi-s}, since then $\Nor=\Sigma$ and $\pr$, composed with the parametrization~\eqref{eq:phi-s}, is a local isometry of $(S,h)$ that is a uniform limit of homeomorphisms isotopic to the identity, hence the identity, as in the proof of Lemma~\ref{lem:sheets} below. The support function of $\vp_T$ is $s-T$. As before let $F(\lambda\dev y)=\lambda s(y)$, and let
\[
\partial F(y)=\{v:F(w)\ge F(\dev y)+\langle v,w-\dev y\rangle\text{ for }w\text{ near }\dev y\}.
\]

\begin{proposition}\label{prop:support}
On $X$ we have $A_s\ge0$ and $\partial F(y)=\vp(K_y)$. For every lift $\hq$ and the corresponding point $\hp$,
\begin{equation}\label{eq:s-vertex}
s(y)\ge\langle\vp(\hp),\dev y\rangle\ \text{ for }y\text{ near }\hq,\qquad\text{with equality at }\hq .
\end{equation}
The function $s$ is locally Lipschitz on $\hX$.
\end{proposition}

\begin{proof}
Put $F_T(x)=F(x)-T\sqrt{-\langle x,x\rangle}$, the homogeneous extension of $s-T$. Then $A_{s-T}=A_s+Th$ and $\partial F_T(y)=\partial F(y)+T\dev y$, so it suffices to prove the first statements for $\vp_T$ with $T>0$ and to let $T\to0$. Let $y\in X$ and let $\Pi$ be the plane orthogonal to $\dev y$. The projection of $\Nor^{(T)}$ to $\Pi$ along $\dev y$ is a local homeomorphism near $K_y$, and it is injective on the compact set $K_y$. It therefore maps a neighbourhood $V$ of $K_y$ homeomorphically onto a convex neighbourhood $O$ of a compact convex set. Over $O$ the surface is the graph of a locally convex, hence convex, function. If $y'$ is close to $y$, then $K_{y'}\subset V$. The support inequality at a point of $K_{y'}$ holds over all of $O$, so $s(y')-T\ge\langle\vp_T(\xi),\dev y'\rangle$ for all $\xi\in V$, with equality at $y'=y$ if $\xi\in K_y$. In other words, $F_T$ has the affine support $\langle\vp_T(\xi),\cdot\rangle$ at $\dev y$ for every $\xi\in K_y$, which shows that it is locally convex and that $\vp_T(K_y)$ is contained in its subdifferential. At a point of differentiability both consist of one point. In general the subdifferential at $y$ is the convex hull of the limits of gradients at points $y_k\to y$~\cite[Theorem~25.6]{Roc70}, these limits lie in $\vp_T(K_y)$ by compactness, and $\vp_T(K_y)$ is convex by Lemma~\ref{lem:contact}.

Near $\hq$ write
\begin{equation}\label{eq:klein}
s(y)=\langle\vp(\hp),\dev y\rangle+\cosh r\;\bar s(z),
\end{equation}
where $r$ is the distance to $\hq$ and $z$ has polar coordinates $(\tanh r,\alpha)$. Since $\vp(\hp)$ is fixed by the affine rotation $\rho_\tau$ of the stabilizer, $\bar s$ is a function on a disc of $C_{\theta_j}$, continuous with $\bar s(0)=0$. Up to a positive factor, $A_s$ is the Hessian of $\bar s$ in the coordinate $z$, because $F(x_0(1,z))-\langle\vp(\hp),x_0(1,z)\rangle=x_0\bar s(z)$. Hence $\bar s$ is convex off $0$, and~\eqref{eq:s-vertex} is Lemma~\ref{lem:conv-cone}(1). By Lemma~\ref{lem:conv-cone}(3) $\bar s$ is Lipschitz near $0$, and on $X$ the function $s$ is locally Lipschitz since $F$ is convex.
\end{proof}

\subsection{Surfaces with a given support function}\label{sec:dict-converse}
An equivariant function $s$ with $A_s\ge0$ need not be the support function of a surface in $M(h,\tau)$: for $\tau=0$ and $s=0$, all contact points coincide. We show that $s-T$ is a support function for every $T>0$.

\begin{lemma}\label{lem:smoothing}
Let $s$ be continuous on $\hX$ and equivariant with data $(h,\tau)$, and let $A_s\ge0$ on $X$. Then $\tau$ is parabolic. There are equivariant functions $s_k$ with the same data, smooth on $X$ and linear near every $\hq$, such that $s_k-s\to0$ uniformly on $S$ and $A_{s_k}\ge-\frac1kh$.
\end{lemma}

\begin{proof}
At $y=\hq_j$ equation~\eqref{eq:equiv} for $\gamma=\gamma_j$ gives $\langle\tau(\gamma_j),\dev\hq_j\rangle=0$, so $\tau(\gamma_j)\in\im(I-\rho(\gamma_j))$. Choose $a_j$ with $(I-\rho(\gamma_j))a_j=\tau(\gamma_j)$ and $\langle a_j,\dev\hq_j\rangle=s(\hq_j)$. Near $\hq_j$ write $s=\langle a_j,\dev y\rangle+\cosh r\,\bar s(z)$ as in~\eqref{eq:klein}. Then $\bar s$ is convex off $0$ on a disc of $C_{\theta_j}$, and $\bar s\ge\bar s(0)=0$. Let $\chi$ be a cutoff function with $\chi=1$ near $0$ and support in this disc. For small $\kappa>0$ replace $\bar s$ by $\bar s+\kappa\chi|z|^2$. This changes $A_s$ by a non-negative term where $\chi=1$ and by a term bounded by $C\kappa h$ elsewhere. Since $\bar s+\kappa|z|^2>0$ for $z\ne0$, for $\delta>0$ small the maximum of $\bar s+\kappa|z|^2$ and $\delta$, taken in a small disc, is convex off $0$, coincides with $\bar s+\kappa|z|^2$ near the boundary of that disc, and is equal to $\delta$ near $0$. We obtain an equivariant function $s'$ that is close to $s$, satisfies $A_{s'}\ge-C\kappa h$, and near $\hq_j$ is equal to $\langle a_j,\dev y\rangle+\delta\cosh r$, which is a linear function since $\cosh r=-\langle\dev\hq_j,\dev y\rangle$.

It remains to smooth $s'$ away from the cone points. Let $m_\eps$ be the average over hyperbolic balls of radius $\eps$ with a smooth radial kernel, divided by the constant by which this average multiplies the functions $\langle a,\cdot\rangle$, which are eigenfunctions of the Laplacian. With this normalization $m_\eps$ commutes with isometries and fixes linear functions. Outside small discs around the cone points let $s'_\eps=m_\eps s'$. In a neighbourhood of the boundary of these discs $s'$ is linear, so $s'_\eps=s'$ there for small $\eps$, and we put $s'_\eps=s'$ in the discs. The function $s'_\eps$ is equivariant and smooth on $X$, and $s'_\eps-s'\to0$ uniformly on $S$.

To estimate $A_{s'_\eps}$, put $s''=s'-C\kappa$, so that $A_{s''}\ge0$, and let $c$ be a unit speed geodesic. Move the ball around $c(\sigma)$ by transvections along $c$. A point of the ball moves on a curve $Y(\sigma)=\cosh\varrho\,c(\sigma)+\sinh\varrho\,e$, where $\varrho\in[-\eps,\eps]$ and $e$ is the constant unit normal to the plane of $c$. Then $Y''=Y-\sinh\varrho\,e$. Let $F''$ be the homogeneous extension of $s''$. By convexity and homogeneity, $(F''\circ Y)''\ge dF''(Y'')=F''(Y)-\sinh\varrho\,dF''(e)\ge F''(Y)-C'\eps$ in the sense of distributions, where $C'$ is a local Lipschitz constant. Averaging over the ball, we obtain $(m_\eps s''\circ c)''-m_\eps s''\circ c\ge-2C'\eps$, that is, $A_{m_\eps s''}\ge-2C'\eps h$. By equivariance the constant $C'$ is needed only on a compact set. As $m_\eps$ maps the constant $C\kappa$ to a constant at most $2C\kappa$, we get $A_{s'_\eps}\ge-(2C'\eps+2C\kappa)h$. Choose first $\kappa$, then $\delta$, and then $\eps$ small.
\end{proof}

\begin{proposition}\label{prop:converse}
\begin{enumerate}[label=(\arabic*)]
\item Let $s$ be as in Lemma~\ref{lem:smoothing} and let $T>0$. Then there is a future-convex Cauchy surface in $M(h,\tau)$ with support function $s-T$.
\item Let $\vp\colon X_d\to\R^{2,1}$ be a $\rho_\tau$-equivariant map that satisfies the assumptions of Section~\ref{sec:dict-contact}, including~\eqref{eq:hyp-pi}. Then $\vp$ is the realization of $d$ given by a future-convex Cauchy surface of $M(h,\tau)$.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) Let $\eta_k=2^{-k}T/4$ for $k\ge1$. By Lemma~\ref{lem:smoothing} there are $s_k$ with $|s_k-s|\le\eta_k/8$ and $A_{s_k}\ge-\eta_kh$. Put $s^{(k)}=s_k+\eta_k-T$. Then
\[
s^{(k+1)}-s^{(k)}\le\frac{\eta_k}{16}+\frac{\eta_k}{8}-\frac{\eta_k}{2}<0,\qquad A_{s^{(k)}}\ge(T-2\eta_k)h\ge\frac T2h,
\]
and $A_{s^{(k)}}$ is bounded, since $s_k$ is linear near the cone points. By these bounds $s^{(k)}$ defines a smooth Cauchy surface $\Sigma^k$ of $M(h,\tau)$ by~\eqref{eq:phi-s}. The functions $(1-r)s^{(k)}+rs^{(k+1)}$, $0\le r\le1$, define a path of such surfaces, and by~\eqref{eq:phi-s} the normal component of the velocity of a point is $-(s^{(k+1)}-s^{(k)})\dev y$. As this vector is future-directed, $\Sigma^{k+1}$ lies in the future of $\Sigma^k$. In the same way all $\Sigma^k$ lie in the past of the surface with support function $s_0-T'$ if $T'$ is so large that $s_0-T'<s-T$ on $S$. Let $F_k$ be the homogeneous extension of $s^{(k)}$. The convex functions $F_k$ are locally uniformly bounded, and near the cone points Lemma~\ref{lem:conv-cone}(3) applies to the functions $\bar s^{(k)}$; the gradients $\vp_k(y)=\nabla F_k(y)$ are therefore bounded on the closure of a fundamental polygon in $\hX$ with vertices at cone points. All $\Sigma^k$ lie between $\Sigma^1$ and the upper barrier, hence in a compact part of $M(h,\tau)$. The same holds for the surfaces with support functions $s^{(k)}+\frac T4$, which exist since $A_{s^{(k)}+T/4}\ge\frac T4h$, and $\Sigma^k$ is the parallel surface of the latter at distance $\frac T4$. Every normal of $\Sigma^k$ is thus the final velocity of a geodesic of length $\frac T4$ that stays in a compact set that does not depend on $k$. As in Step~2 of the proof of Proposition~\ref{prop:E}, such a geodesic has bounded Riemannian length and crosses a bounded number of flat charts of a finite cover, in each of which its velocity is constant, so that its velocities at different times are comparable with uniform constants. If the final velocities were unbounded for a sequence of such geodesics, then so would be the Riemannian lengths, since the geodesics are parametrized on intervals of the fixed length $\frac T4$, a contradiction. The normals of the $\Sigma^k$ consequently stay in a compact set of unit timelike vectors. The surfaces $\Sigma^k$ are locally graphs over discs of uniform size, in charts of $\R^{2,1}$ and of $\R^{2,1}_{\theta_j}$, of convex functions with slopes at most $1-\eps$. Since they are monotone in $k$, they converge to a future-convex Cauchy surface $\Sigma'$. The surfaces of support normals $\Nor(\Sigma^k)$ converge to $\Nor(\Sigma')$, by graph convergence of subdifferentials. The constants in the proof of Proposition~\ref{prop:pi} can be chosen independent of $k$, so the maps $\pr_k$ converge to $\pr'$ along this convergence. Passing to the limit in~\eqref{eq:support}, we see that $s-T$ is the support function of $\Sigma'$.

(2) By Section~\ref{sec:dict-support} the map $\vp$ has a support function $s$, with $A_s\ge0$ on $X$ and $\partial F(y)=\vp(K_y)$. Fix $T>0$ and let $\Sigma'$ be the surface from~(1) with support function $s-T$. The surface with support function $s-T/2$ also exists, and $\Sigma'$ is its parallel surface at distance $T/2$. By Proposition~\ref{prop:E}, $\Sigma'$ is then of class $C^{1,1}$, and we can identify it with its surface of normals $\Nor'$. Let $\vp',\nu',\pr',K'_y$ belong to $\Sigma'$. For $y\in X$,
\[
\vp_T(K_y)=\partial F(y)+T\dev y=\vp'(K'_y),
\]
and both $\vp_T$ and $\vp'$ are injective on the contact sets of $y$. This gives a unique bijection $\Theta\colon\tilde\pr^{-1}(X)\to\tilde\pr'^{-1}(X)$ with $\tilde\pr'\circ\Theta=\tilde\pr$ and $\vp'\circ\Theta=\vp_T$, and $\Theta$ is equivariant. It is also a homeomorphism: if $\xi_k\to\xi$, then every limit point of $\Theta(\xi_k)$ lies in $K'_{\tilde\pr(\xi)}$ and has the image $\vp_T(\xi)$ under $\vp'$, so it is $\Theta(\xi)$; the same argument applies to $\Theta^{-1}$.

We extend $\Theta$ over the contact sets of the cone points. Near $K_{q_j}$ use polar coordinates about the particle: for $\xi$ near $K_{q_j}$ the position of $\vp_T(\xi)$ relative to the axis of the affine rotation $\rho_\tau(\gamma_j)$, which is the same line for both surfaces, is given by a radius, a height, and an angle in $\R/2\pi\Z$, which lifts continuously to $\R$ on the universal cover of a punctured neighbourhood. The map $\Theta$ preserves the radius, the height and the angle modulo $2\pi$. By continuity and connectedness it shifts the lifted angle by a constant $2\pi k$, which is compatible with the action of $\gamma_j$. The boundary points of $K_{q_j}$ are limits of points of $K_{y}$ with $y\in X$, $y\to q_j$, and the same holds for $K'_{q_j}$. It follows that the two sets have the same radial functions $R$ in Lemma~\ref{lem:faces}(1) up to this shift, or both consist of one point. We can therefore extend $\Theta$ to $K_{q_j}\to K'_{q_j}$ by the same formula in polar coordinates, with $p_j^*\mapsto p_j'^*$. The result is a homeomorphism $\Theta\colon\Nor\to\Nor'$ that preserves the developing maps and satisfies $\pr'\circ\Theta=\pr$. Since $\pr$ and $\pr'$ are uniform limits of homeomorphisms in the class of the markings, $\Theta$ respects the markings.

Let $W$ be the spacetime obtained from $\Nor\times(0,\infty)$, with the flat structure defined by the maps $\vp+\lambda\nu$, by adding a thin flat collar about the surface defined by $\vp$. The latter exists because $\vp$ is locally a uniformly spacelike graph, also in the charts about the particles, and for small $\lambda$ the maps $\vp+\lambda\nu$ identify $\Nor\times(0,\lambda)$ with the future part of the collar, as in the proof of Proposition~\ref{prop:E}. $W$ is GH with particles, and both the surface given by $\vp$ and its parallel surface $\Nor^{(T)}$ are Cauchy surfaces. By means of $\Theta$ a neighbourhood of $\Nor^{(T)}$ in $W$ is isometric to a neighbourhood of $\Sigma'$ in $M(h,\tau)$, compatibly with the markings. By Lemma~\ref{lem:maxext}, applied to $M(h,\tau)$ and a maximal extension of $W$, $W$ embeds into $M(h,\tau)$. The image of the surface given by $\vp$ is the required Cauchy surface.
\end{proof}
\space
\section{Uniqueness}\label{sec:unique}

In this section $d\in\Met$, and $\vp_1,\vp_2\colon X_d\to\R^{2,1}$ are realizations of $d$ by future-convex Cauchy surfaces of $M(h,\tau_1)$ and $M(h,\tau_2)$, with the same $h\in\Teich$. Let $\Nor_i,\nu_i,\pr_i,s_i$ be the objects of Section~\ref{sec:dict} for $\vp_i$. For $x\in X$ let $G_i(x)\subset\Hy^2$ be the compact convex set of support normals of $\vp_i$ at $x$. We have $G_i(\gamma x)=\rho(\gamma)G_i(x)$. We prove the following theorem.

\begin{theorem}\label{thm:unique}
There is a vector $v_0\in\R^{2,1}$ with $\vp_1=\vp_2+v_0$ on $X_d$. In particular $\tau_1(\gamma)-\tau_2(\gamma)=(I-\rho(\gamma))v_0$, so $[\tau_1]=[\tau_2]$. If $\tau_1=\tau_2$, then $v_0=0$.
\end{theorem}

\subsection{The divergence identity}\label{sec:uni-div}
Let $x\in X$. Choose graph charts of $\vp_1$ and $\vp_2$ about $x$, over discs $D$ and $E$, with convex functions $f_1,f_2$ whose subgradients have norm at most $1-\eps_0$. Both markings $S\to\Sigma_i$ carry the orientation of $S$ to the orientation of $\Sigma_i$ given by the future normal: by Proposition~\ref{prop:pi} $\pr_i$ is a uniform limit of homeomorphisms in the class of the marking, and $\dev\circ\tilde\pr_i=\nu_i$ is the Gauss map of a convex surface. The transition map $\psi\colon D\to E$ is therefore an orientation-preserving isometry of the induced metrics, and it is bi-Lipschitz. The maps $\nabla f_i$ have bounded variation, so the bounded $1$-forms
\begin{equation}\label{eq:forms}
\omega_{12}(v)=-\langle d\vp_1(v),G_2\rangle,\qquad\omega_{21}(v)=-\langle d\vp_2(v),G_1\rangle,
\end{equation}
which are defined almost everywhere, have distributional divergences $\mu_{12}$, $\mu_{21}$ with respect to $d$ that are Radon measures. Since $d\vp_i$ and $G_i$ transform by $\rho$ alone, the forms and measures descend to $\Sreg$. Let $\mu=\mu_{12}+\mu_{21}$. Let $J_i$ be the set of approximate jump points of $\nabla f_i$, regarded as a subset of $X$, and $J=J_1\cup J_2$; this is a countably $1$-rectifiable set. We use the following result from~\cite{TomG}.

\begin{proposition}[{\cite[Lemmas~4.1(1) and~4.2]{TomG}}]\label{prop:mu}
The measure $\mu$ on $\Sreg$ is non-negative. Let $\Omega_\bad\subset X$ be the set of points with $G_1(x)\cap G_2(x)=\emptyset$, and for points of $\Omega_\bad$ with single normals at distance $\delta$ put $e_\axis=(G_1\times G_2)/\sinh\delta$, where $\times$ is the Lorentzian cross product. If $\mu=0$, then the following hold.
\begin{enumerate}[label=(\arabic*)]
\item At almost every point of $\Omega_\bad$ the images of $dG_1$ and $dG_2$ are contained in $\Span(G_1,G_2)$, and if one of them is not zero, then $d\vp_1^{-1}(e_\axis)=d\vp_2^{-1}(e_\axis)$.
\item At $\Haus^1$-almost every point of $J$ the unit tangent vector of $J$ has the same image under $d\vp_1$ and $d\vp_2$.
\item At almost every point of $\Omega_\bad$ with respect to the Cantor part $|D^cG_i|$, the density of $D^cG_i$ takes values in $\Span(G_1,G_2)$, and every blow-up isometry of $\psi$ along a sequence of doubling radii maps $d\vp_1^{-1}(e_\axis)$ to $d\vp_2^{-1}(e_\axis)$.
\end{enumerate}
\end{proposition}

In~\cite{TomG} these statements are formulated for closed surfaces, but the proof takes place in one pair of charts as above. It uses only that $f_1$ and $f_2$ are convex with slopes bounded away from $1$ and that $\psi$ is an orientation-preserving isometry. We indicate where the sign comes from. At almost every point $\mu$ has, with respect to the area of $d$, the density
\[
\sum_{i\ne j}\bigl(H_i\cosh\delta-\tr_d\langle d\vp_j,dG_i\rangle\bigr),
\]
where $H_i\ge0$ is the mean curvature, that is, the trace of the shape operator, of $\vp_i$ and $\delta$ is the distance of $G_1$ and $G_2$. In a frame of principal directions of $\vp_i$ this is a sum of terms $\kappa(\cosh\delta-\langle u,v\rangle)$ with $\kappa\ge0$ and unit vectors $u\in G_1^\perp$, $v\in G_2^\perp$, and $\langle u,v\rangle\le\cosh\delta$. On $J$ the density with respect to length is $2\sinh(\frac{\vartheta_1+\vartheta_2}2)(\cosh\bar\delta-\langle\bar u,\bar v\rangle)$, where $\vartheta_i\ge0$ is the exterior dihedral angle of $\vp_i$, $\bar\delta$ is the distance of the mean normals and $\bar u,\bar v$ are unit vectors orthogonal to these. The Cantor part is reduced to the first case by a blow-up.

\begin{lemma}\label{lem:mass}
We have $\mu=0$ on $\Sreg$.
\end{lemma}

\begin{proof}
Near $p_j$ the surfaces are graphs over discs of $C_{\theta_j}$ with slopes at most $1-\eps_0$, where the time direction is $\dev\hq$ for the same lift $\hq$ for both surfaces. It follows that $G_1$ and $G_2$ stay in a bounded set in this frame, and $\omega_{12},\omega_{21}$ are bounded on $\Sreg$ with respect to $d$. The ball $B_\eps(p_j)$ of $d$ lies over a disc of radius $C\eps$ of $C_{\theta_j}$, so its area is at most $C'\eps^2$. Let $\chi_\eps=\min(1,\max(0,\eps^{-1}d(\cdot,P)-1))$. This Lipschitz function has compact support in $\Sreg$ and increases to $1$ on $\Sreg$ as $\eps\downarrow0$. With a locally finite partition of unity,
\[
0\le\int\chi_\eps\,d\mu=-\int\langle d\chi_\eps,\omega_{12}+\omega_{21}\rangle\,dA_d\le\frac C\eps\,\Area_d\Bigl(\bigcup_jB_{2\eps}(p_j)\Bigr)=O(\eps).
\]
By monotone convergence $\mu(\Sreg)=0$.
\end{proof}

\subsection{The Gauss images meet everywhere}\label{sec:uni-bad}
By Lemma~\ref{lem:mass} the conclusions (1)--(3) of Proposition~\ref{prop:mu} hold. The set $\Omega_\bad$ is open by upper semicontinuity of $G_1,G_2$.

\begin{proposition}[{\cite[Lemma~5.1]{TomG}}]\label{prop:cyl}
Let $U$ be a component of $\Omega_\bad$. There is a unit spacelike vector $u_0$ with $e_\axis=u_0$ almost everywhere on $U$. Both surfaces are ruled over $U$ by segments parallel to $u_0$. More precisely, every point of $U$ has a neighbourhood with coordinates $(t,\sigma)$ in which $d$ is the metric $dt^2+d\sigma^2$, $\vp_1(t,\sigma)=\beta(t)+\sigma u_0$ for a convex curve $\beta$ parametrized by arc length in the plane $u_0^\perp$, and $G_1$ and $G_2$ are independent of $\sigma$ and contained in $u_0^\perp$.
\end{proposition}

The proof in~\cite{TomG} uses the conclusions of Proposition~\ref{prop:mu} and is again local. The only global fact it uses is that the unit vector fields $d\vp_1^{-1}(u_0)$ and $d\vp_2^{-1}(u_0)$ are parallel on the connected flat surface $U$. Since $U\subset X$, no multivaluedness arises.

\begin{lemma}\label{lem:bad}
$\Omega_\bad=\emptyset$, that is, $G_1(x)\cap G_2(x)\neq\emptyset$ for all $x\in X$.
\end{lemma}

\begin{proof}
Suppose that $\Omega_\bad$ has a component $U$, with $u_0$ as in Proposition~\ref{prop:cyl}. Choose coordinates of $\R^{2,1}$ with $u_0=(0,0,1)$, and a rectangle $(t_1,t_2)\times(-\eps,\eps)\subset U$ in the coordinates of that proposition. For $t\in(t_1,t_2)$ let $c_t\colon(\sigma_-(t),0]\to U$ be the maximal continuation of the ruling $\sigma\mapsto(t,\sigma)$ in $U$ in the negative direction, so that $\vp_1(c_t(\sigma))=\beta(t)+\sigma u_0$. By Proposition~\ref{prop:cyl}, $G_1$ and $G_2$ are constant along $c_t$.

\emph{Step 1 (Rulings are finite).} Let $n\in G_1(c_t(0))$. The curve $\sigma\mapsto(c_t(\sigma),n)$ in $\widetilde\Nor_1$ is connected and $\nu_1$ is constant on it. By Lemma~\ref{lem:fibres}(2) it is contained in $\tilde\pr_1^{-1}(y)$ for some $y\in\hX$. If $y\in X$, then $\vp_1$ maps this compact set to a bounded set by Lemma~\ref{lem:contact}. If $y=\hq$ is a cone point, then the curve lies in a lift of $K_{q_j}\setminus\{p_j^*\}$, on which $|\vp_1-\vp_1(\hp)|$ is bounded by Lemma~\ref{lem:faces}(1). Since $\vp_1\circ c_t$ is a straight line, $\sigma_-(t)>-\infty$ in both cases.

\emph{Step 2 (Endpoints).} The curve $c_t$ is parametrized by arc length and $X_d$ is complete, so $e(t):=\lim_{\sigma\downarrow\sigma_-(t)}c_t(\sigma)$ exists in $X_d$. If $e(t)$ is not a particle, then $e(t)\notin\Omega_\bad$: otherwise its component would meet $U$, hence be equal to $U$, and the ruling could be continued. The set $\{t:\sigma_-(t)<a\}$ is open, since $c_t([a,0])$ is compact in the open set $U$. This makes $\sigma_-$ a Borel function, and $e$ is a Borel map, as a pointwise limit of the maps $t\mapsto c_t(\sigma_-(t)+1/k)$, defined for $k$ large. The first spatial coordinate $x_1(t)$ of $\vp_1(e(t))$ is equal to that of $\beta(t)$; this coordinate is strictly monotone and locally bi-Lipschitz in $t$, since $\beta$ is spacelike with slopes bounded away from $1$. In particular $e$ is injective, and $e(t)$ is a particle for at most countably many $t$, which we discard.

\emph{Step 3 (Exit points are singular).} Let $N_i\subset X$ be the set of points where $\vp_i$ has more than one support normal. For $n_i\in G_i(c_t(0))$ we have $n_1\ne n_2$, since $c_t(0)\in\Omega_\bad$, and $n_i\in G_i(e(t))$ since $G_i$ is constant along $c_t$ and has a closed graph. As $e(t)\notin\Omega_\bad$, there is a common element of $G_1(e(t))$ and $G_2(e(t))$. It differs from $n_1$ or from $n_2$, so $e(t)\in N_1\cup N_2$. By the theorem of Federer and Vol'pert, $\Haus^1((N_1\cup N_2)\setminus J)=0$, and at $\Haus^1$-almost every point of $J$ every element of $G_i$ is orthogonal to the image $\mathsf v_i$ of the unit tangent vector of $J$ under $d\vp_i$, for $i=1,2$; see Steps~3 and~4 in the proof of~\cite[Lemma~5.2]{TomG}, which concern a single convex function near a point.

\emph{Step 4 (Contradiction).} Since $X$ is a countable union of compact balls, there are such a ball $B$ and an $m<\infty$ such that $I=\{t:e(t)\in B,\ \sigma_-(t)>-m\}$ has positive measure. The function $\xi=(\vp_1)_1$ is Lipschitz on $B$. The set $e(I)$ is Borel by the Lusin--Suslin theorem, and $\Leb^1(\xi(e(I)))=\Leb^1(x_1(I))>0$. As $\Haus^1(e(I)\setminus J)=0$, the area formula for $\xi$ on the rectifiable set $e(I)\cap J$ gives a subset of positive $\Haus^1$-measure on which the derivative of $\xi$ along $J$ is not zero. Let $x=e(t)$ be a point of this subset at which Proposition~\ref{prop:mu}(2) and the property in Step~3 hold. We then have $\mathsf v_1=\mathsf v_2$, and the projection $w$ of this vector to $u_0^\perp$ is not zero, because its first spatial coordinate is not zero. For $n_1\in G_1(c_t(0))$ and $n_2\in G_2(c_t(0))$ as in Step~3 we have $n_i\in G_i(x)\cap u_0^\perp$, so $\langle w,n_i\rangle=\langle\mathsf v_i,n_i\rangle=0$ for $i=1,2$. In the Lorentzian plane $u_0^\perp$ the orthogonal complement of $w\ne0$ contains at most one future unit timelike vector, so $n_1=n_2$, a contradiction.
\end{proof}

\begin{lemma}\label{lem:gauss}
$G_1(x)=G_2(x)$ for all $x\in X$.
\end{lemma}

\begin{proof}
At points where both sets consist of one element, that is, almost everywhere, this follows from Lemma~\ref{lem:bad}. The subdifferential of a convex function at a point $x$ is the closed convex hull of the limits of gradients at points $x_k\to x$ taken from any set of full measure~\cite[Theorem~25.6]{Roc70}. Since the projective model maps segments to geodesics, this describes $G_i(x)$ in terms of $\Hy^2$, and it follows that $G_1(x)=G_2(x)$.
\end{proof}

\subsection{Normals at the particles and contact sets}\label{sec:uni-sheets}
\begin{lemma}\label{lem:kappa}
For every $j$ the sets of support normals of $\vp_1$ and $\vp_2$ at $p_j$ coincide, up to a rotation of $\Hy^2_{\theta_j}$ by a multiple of $2\pi$. This rotation is trivial by Lemma~\ref{lem:sheets}. The identity over $\Sreg$ extends to a homeomorphism $\Nor_1\to\Nor_2$ over the identity of $S$ that maps $p_j^*$ to $p_j^*$, respects the markings and lifts to a homeomorphism $\widetilde\Nor_1\to\widetilde\Nor_2$ that commutes with $\nu_1,\nu_2$ and with $\Gamma$.
\end{lemma}

\begin{proof}
Consider a lift $\hp$ of $p_j$. By Lemma~\ref{lem:Xd} the directions at $\hp$ form a line with a parameter $a\in\R$ that depends only on $d$. Let $T_i$ be the tangent cone of $\vp_i$ at $\hp$, over the universal cover of $C_{\theta_j}\setminus\{0\}$, with the axis $\R\dev\hq$. By Lemma~\ref{lem:length} the rays of $T_i$ correspond to the parameters $a$. Let $L_i(a)$ be the set of limits of elements $n_k\in G_i(x_k)$ for sequences $x_k\to\hp$, $x_k\in X$, whose directions converge to $a$. We claim that $L_i(a)$ is the set of support normals of $T_i$ along its ray with parameter $a$. If the graph function $f$ of $\vp_i$ at $\hp$ is rescaled by $|x_k|$, the rescaled functions converge to that of $T_i$ uniformly. Limits of subgradients are subgradients of the limit, and conversely every subgradient of the limit at a point is a limit of subgradients of the rescaled functions at points converging to it, by graph convergence of subdifferentials. This proves the claim. By Lemma~\ref{lem:gauss}, $L_1=L_2=:L$.

If $\alpha_j(d)=\theta_j$, then both sets of support normals at $p_j$ are $\{q_j\}$ by Lemma~\ref{lem:cone}. Let $\alpha_j(d)>\theta_j$. Then $q_j$ is an interior point of the star-shaped set $D_j$ for both surfaces, and the boundary of $D_j$, lifted to the universal cover of a punctured neighbourhood, is the curve formed by the sets $L(a)$, $a\in\R$. The set $D_j$ is therefore the same for both, up to the choice of the lift of $L(0)\subset\Hy^2$ to this universal cover, that is, up to a rotation by a multiple of $2\pi$. Two pairs $(a,n)$ and $(a',n')$ with $n\in L(a)$, $n'\in L(a')$ define the same boundary point if and only if $n=n'$ and $n\in L(b)$ for all $b$ between $a$ and $a'$; this relation depends only on $L$. A sequence $(x_k,n_k)\in\Nor_i$ with $x_k\to p_j$ converges to the boundary point $(a,n)$ if the directions of $x_k$ converge to $a$ and $n_k\to n$. Since this description of the topology is the same for $i=1,2$, the identity over $\Sreg$, extended by the identity on boundary points $(a,n)$ and radially on $D_j$, is a homeomorphism with the stated properties. It respects the markings, since these are defined by the projections $\Nor_i\to\Sigma_i$, which are limits of homeomorphisms.
\end{proof}

From now on we identify $\Nor_1$ and $\Nor_2$ by Lemma~\ref{lem:kappa} and write $\Nor$ and $\nu$.

\begin{lemma}\label{lem:sheets}
We have $\pr_1=\pr_2$. So the contact sets $K_y$ of the two surfaces are the same subsets of $\Nor$.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:fibres}(2), the sets $\tilde\pr_i^{-1}(y)$ with $y\in X$ are compact connected components of fibres of $\nu$. The set $K_{q_j}$ for $\pr_i$ consists of $p_j^*$ and of the images of those components of fibres of $\nu$ whose closure contains $p_j^*$: the set $K_{q_j}\setminus\{p_j^*\}$ is empty or connected by Lemma~\ref{lem:faces}(1), with $p_j^*$ in its closure, whereas a component that is mapped to a point of $X$ is compact in $\widetilde\Nor$ and so its image in $\Nor$ does not have $p_j^*$ in its closure. The fibres of $\pr_1$ and of $\pr_2$ are thus determined by $\nu$ in the same way, and the two maps have the same fibres. As $\Nor$ is compact, there is a homeomorphism $\Psi\colon S\to S$ with $\pr_2=\Psi\circ\pr_1$ and $\Psi(q_j)=q_j$, and its equivariant lift satisfies $\dev\circ\tilde\Psi=\dev$. This implies that $\Psi$ is an orientation-preserving isometry of $(S,h)$. If $f_k^i\to\pr_i$ are homeomorphisms in the class of the marking, then $f_k^2$ and $\Psi\circ f_k^1$ are uniformly close homeomorphisms that agree on $P^*$, so for $k$ large they are isotopic relative to $P^*$ (see the remark after this proof), and $\Psi$ is isotopic to the identity relative to $P$. A conformal automorphism of $\Sreg$ isotopic to the identity is the identity, because $\chi(\Sreg)<0$. The lift $\tilde\Psi$ is then a deck transformation of $X$ that commutes with $\Gamma$. Since $\Gamma$ is free and non-abelian, $\tilde\Psi=\id$.
\end{proof}

\begin{remark}\label{rem:isotopy}
We use several times that homeomorphisms $f,f'$ of $S$ that agree on a finite set $Q$ and are sufficiently close to each other are isotopic relative to $Q$. By a small isotopy one may assume that $f'\circ f^{-1}$ is the identity near $Q$ up to a power of a Dehn twist about each point of $Q$, which is isotopic to the identity relative to $Q$. Then $f'\circ f^{-1}$ moves loops in the complement of small discs about $Q$ by a small homotopy that avoids $Q$. It is therefore homotopic to the identity in $S\setminus Q$, and it is isotopic to the identity by the theorem of Epstein and Baer~\cite[Theorem~5.1]{CC13}.
\end{remark}

\subsection{Comparison of distances and chords}\label{sec:uni-chord}
\begin{lemma}\label{lem:chord}
Let $\vp$ be a realization of $d$ and $x_0\in X$. There is a ball $B\subset X$ about $x_0$ such that for $x,x'\in B$ with support normals $n,n'$ at distance $\delta$ in $\Hy^2$
\[
(1-\tanh\delta)\,|\vp(x')-\vp(x)|\le d(x,x')\le|\vp(x')-\vp(x)| .
\]
\end{lemma}

\begin{proof}
As the normals over a neighbourhood of $x_0$ are bounded, we can choose $B$ so small that the surface near $B$ is a graph over a convex set in every Lorentz frame whose time direction is one of these normals, and that the vertical sections over segments between points of the projection of $B$, and the geodesics between points of $B$, stay in this part of the surface. Apply an isometry with $\vp(x)=0$ and $n=(1,0,0)$. Let $f\ge0$ be the graph function and let $\vp(x')=(f(z),z)$. The section of the surface over $[0,z]$ has length
\[
\int_0^1\sqrt{|z|^2-(\tfrac d{d\sigma}f(\sigma z))^2}\,d\sigma\le\sqrt{|z|^2-f(z)^2}=|\vp(x')-\vp(x)|
\]
by Jensen's inequality, which proves the upper bound. By Lemma~\ref{lem:height} the height along the geodesic from $x$ to $x'$ is convex and non-negative and vanishes at $x$, so it is non-decreasing. Let $u$ be the arc length of the projection of the geodesic to $\R^2$, $l\ge|z|$ its total length, and $\zeta(u)$ the height. Then $0\le\zeta'\le1$ and
\[
d(x,x')=\int_0^l\sqrt{1-\zeta'^2}\,du\ge\int_0^l(1-\zeta')\,du=l-f(z)\ge|z|-f(z).
\]
The support inequality at $x'$, where $n'=(\cosh\delta,\sinh\delta\,e)$ with $|e|=1$, gives $f(z)\cosh\delta\le(z\cdot e)\sinh\delta$. We obtain $f(z)\le|z|\tanh\delta$, and $|z|-f(z)\ge(1-\tanh\delta)|z|\ge(1-\tanh\delta)|\vp(x')-\vp(x)|$.
\end{proof}

\subsection{Equality of the measures \texorpdfstring{$A_{s_i}$}{A\_si}}\label{sec:uni-slicing}
\begin{lemma}\label{lem:A-equal}
$A_{s_1}=A_{s_2}$ on $X$.
\end{lemma}

\begin{proof}
Let $F_i$ be the homogeneous extension of $s_i$, and let $\Phi_i(y)\in\partial F_i(y)=\vp_i(K_y)$ be Borel selections. Then $\Phi_i=\nabla F_i$ almost everywhere, $\Phi_i$ is of locally bounded variation, and $D\Phi_i=A_{s_i}$ with values in $T_yX\cong(\dev y)^\perp$. Let $Z\subset X$ be the set of $y$ for which $K_y$ has more than one point. It is the set where $F_1$ is not differentiable, and also the set where $F_2$ is not differentiable. By Zaj\'i\v cek's theorem~\cite{Zaj79} it is $\sigma$-finite with respect to $\Haus^1$.

\emph{Step 1 (Slices).} Let $\Omega\subset X$ be a small open set foliated by unit speed geodesics $c_\xi\colon(a,b)\to\Omega$ that depend smoothly on a parameter $\xi$. By the slicing theorem for functions of bounded variation~\cite[Theorems~3.107 and~3.108]{AFP00}, applied in the coordinates $(t,\xi)$, for almost every $\xi$ the curves $\Phi_i\circ c_\xi$ are of bounded variation. Since $Z$ is $\sigma$-finite, $c_\xi$ meets $Z$ in a countable set for almost every $\xi$. The images in $X$ of the boundaries of the sets $\{p_j\}\times D_j$ under $\tilde\pr$ have locally finite length, so for almost every $\xi$ the curve $c_\xi$ meets them in a countable set as well. Fix such a $\xi$, write $c=c_\xi$, and let $m_i$ be the total variation measure of $\Phi_i\circ c$ on $(a,b)$, where the norm of $D(\Phi_i\circ c)$ at $t$ is that of $(\dev c(t))^\perp$. For $t$ outside the countable set $\{c\in Z\}$ let $x(t)$ be the only point of $K_{c(t)}$. By Lemma~\ref{lem:sheets} it is the same for $i=1,2$, and $\Phi_i(c(t))=\vp_i(x(t))$. These $t$ are continuity points of $\Phi_i\circ c$. We claim that $m_1=m_2$.

For $t<t'$ let $\Delta=\Phi_i(c(t'))-\Phi_i(c(t))$. Since $\Phi_i(c(t))$ is a subgradient of $F_i$ and $F_i$ is homogeneous, $\langle\Delta,\dev c(t)\rangle\le0\le\langle\Delta,\dev c(t')\rangle$. So $\Delta$ is orthogonal to $\dev c(t'')$ for some $t''\in[t,t']$. If $I$ is an interval of length $\ell$ and $t_0\in I$, then on the planes $(\dev c(t''))^\perp$ with $t''\in I$ the Minkowski norm $|\cdot|$ and the Euclidean norm of the projection to $(\dev c(t_0))^\perp$ differ at most by a factor $\cosh\ell$. Therefore
\begin{equation}\label{eq:var-sum}
(\cosh\ell)^{-2}m_i(I)\le\sup\sum_k|\Phi_i(c(t_{k+1}))-\Phi_i(c(t_k))|\le(\cosh\ell)^2m_i(I)
\end{equation}
for open $I$, where the supremum is over finite increasing sequences $t_0<t_1<\dots$ in $I$ with $c(t_k)\notin Z$.

\emph{Atoms.} Let $c(t_0)=y\in Z$ and let $t\downarrow t_0$ with $c(t)\notin Z$. The limit points of $x(t)$, regarded in $\Nor$, lie in $K_y$, and $\vp_1(x(t))$ converges. As $\vp_1$ is injective on $K_y$, $x(t)$ converges to a point $x_+\in K_y$, and $\vp_2(x(t))\to\vp_2(x_+)$. In the same way we get $x_-$ for $t\uparrow t_0$. By Lemma~\ref{lem:contact}, $|\vp_i(x_+)-\vp_i(x_-)|$ is the distance of $x_+,x_-$ in $K_y$ measured with $d$, for $i=1,2$, which gives $m_1(\{t_0\})=m_2(\{t_0\})$. This covers contact sets that have particles as vertices.

\emph{Points where $K_{c(t_0)}=\{\xi_0\}$ lies over a regular point $x_0$.} For $t$ close to $t_0$ the points $x(t)$ are close to $x_0$. Let $I$ be a small interval about $t_0$ of length $\ell$. For consecutive points of a sequence in $I$ as in~\eqref{eq:var-sum}, the normals $\dev c(t_k)$ and $\dev c(t_{k+1})$ at $x(t_k)$ and $x(t_{k+1})$ have distance at most $\ell$. Lemma~\ref{lem:chord} for $\vp_1$ and for $\vp_2$, with the same distance $d(x(t_k),x(t_{k+1}))$, gives
\[
(1-\tanh\ell)|\Phi_1(c(t_{k+1}))-\Phi_1(c(t_k))|\le|\Phi_2(c(t_{k+1}))-\Phi_2(c(t_k))|
\]
and the same with $1$ and $2$ exchanged. With~\eqref{eq:var-sum} we see that $m_1(I)/m_2(I)\to1$ as $I$ shrinks to $t_0$, and $m_1(I)=0$ if and only if $m_2(I)=0$. The point $x_0$ may be a vertex or lie on a crease.

\emph{Points where $K_{c(t_0)}$ is a point over a particle.} Then $c(t_0)$ lies in the image of $\{p_j\}\times D_j$. If it is an interior point of this image, then $\Phi_1\circ c$ and $\Phi_2\circ c$ are constant near $t_0$. The remaining $t_0$ form a countable set, by the choice of $\xi$, and they are not atoms, since $c(t_0)\notin Z$. Hence their set is null for $m_1$ and $m_2$.

By the differentiation theorem for measures on the line, $m_1=m_2$.

\emph{Step 2 (Conclusion).} Let $\mu_A=\tr A_{s_1}+\tr A_{s_2}$ and $A_{s_i}=M_i\mu_A$, with symmetric non-negative operators $M_i(y)$ on $T_yX$. Let $V$ be the unit tangent field of the foliation. By the slicing theorem the measure $|M_iV|\mu_A$ is obtained by integrating the measures $m_i$ of the slices with a smooth density that does not depend on $i$. By Step~1, $|M_1V|=|M_2V|$ holds $\mu_A$-almost everywhere. Apply this to three foliations of $\Omega$ whose tangent directions are pairwise different at every point. The numbers $h(M_i^2V,V)=|M_iV|^2$ for three such directions determine the symmetric operator $M_i^2$. This gives $M_1^2=M_2^2$, and $M_1=M_2$ by uniqueness of the non-negative square root.
\end{proof}

\subsection{End of the proof of Theorem~\ref{thm:unique}}\label{sec:uni-end}
\begin{proof}[Proof of Theorem~\ref{thm:unique}]
Let $u=s_1-s_2$. By Lemma~\ref{lem:A-equal}, $\Hess u-uh=0$ on $X$ in the sense of distributions. Taking the trace gives $\Delta u=2u$, so $u$ is smooth, and $u$ is locally linear. As $X$ is connected, $u=\langle v_0,\dev\cdot\rangle$ on $X$ for one vector $v_0$, and on $\hX$ by continuity. By~\eqref{eq:equiv}, $\langle\rho(\gamma)^{-1}(\tau_1(\gamma)-\tau_2(\gamma)),\dev y\rangle=u(\gamma y)-u(y)=\langle\rho(\gamma)^{-1}v_0-v_0,\dev y\rangle$. Since $\dev(X)$ spans $\R^{2,1}$, $\tau_1(\gamma)-\tau_2(\gamma)=(I-\rho(\gamma))v_0$.

\emph{Equality of the maps.} For $y\in X$ we have $\partial F_1(y)=\partial F_2(y)+v_0$, that is, $\vp_1(K_y)=\vp_2(K_y)+v_0$. If $K_y$ is a point $x$, then $\vp_1(x)=\vp_2(x)+v_0$. In general, every extreme point of $\vp_2(K_y)$ is a limit of gradients $\nabla F_2(y_k)=\vp_2(x_k)$ with $K_{y_k}=\{x_k\}$ and $y_k\to y$~\cite[Theorem~25.6]{Roc70}. A subsequence of $x_k$ converges to a point of $K_y$, which is mapped by $\vp_2$ to the extreme point, and equality holds at this point by continuity. By Lemma~\ref{lem:contact}, $\vp_1\circ(\vp_2|_{K_y})^{-1}$ is an isometry from the convex set $\vp_2(K_y)$ onto $\vp_1(K_y)$. Being affine and equal to the translation by $v_0$ at the extreme points, it is equal to this translation everywhere. This proves that $\vp_1=\vp_2+v_0$ on all sets $K_y$ with $y\in X$.

At $\hp$ over $p_j$, the points $\vp_i(\hp)$ lie on the axes of the affine rotations of the stabilizer of $\hp$. These axes correspond under the translation by $v_0$, and $\langle\vp_1(\hp),\dev\hq\rangle=s_1(\hq)=s_2(\hq)+\langle v_0,\dev\hq\rangle$, so equality holds at $\hp$.

Let $x\in X$ be a point at which equality is not yet known. If $G(x)$ had more than one point, then it would contain a segment, on which $\tilde\pr$ is injective. Since the set of cone points is countable, $x$ would belong to $K_y$ for some $y\in X$. The point $x$ therefore has a single normal, and $x\in K_{q_j}$ for some $j$. By Lemma~\ref{lem:faces}(1) $x$ lies on a radial segment of $K_{q_j}$ that starts at $\hp$ and ends at a boundary point $b$ of $K_{q_j}$. On this segment both $\vp_1$ and $\vp_2$ are straight and isometric, and it is enough to prove equality at $b$. If $b$ is a particle, this has been done. If $b$ has more than one normal, then $b$ belongs to $K_y$ for some $y\in X$, by the argument just given. Otherwise the only contact set that contains $b$ is $K_{q_j}$. The finitely many other sets $K_{q_i}$, projected to $S$, are closed and do not contain the image of $b$. Points near $b$ outside $K_{q_j}$ exist, since $b$ is a boundary point; by the previous sentence those close to $b$ belong to sets $K_y$ with $y\in X$, and equality at $b$ follows by continuity.

\emph{The case $\tau_1=\tau_2$.} Now $\rho(\gamma)v_0=v_0$ for all $\gamma$, so $u=\langle v_0,\dev\cdot\rangle$ is a bounded Lipschitz function on $(S,h)$ with $\Delta u=2u$ on $\Sreg$. Finite sets have capacity zero in dimension two, so multiplying by $u$ and integrating by parts gives $-\int_S|\nabla u|^2=2\int_Su^2$. Thus $u=0$, and as $\dev(X)$ spans $\R^{2,1}$, $v_0=0$.
\end{proof}

Theorem~\ref{thm:unique} contains the uniqueness statements of Theorem~\ref{thm:A}(1): the class $[\tau]$ is determined by $(h,d)$, and for a fixed cocycle the map $\vp$, hence the surface and its marked isometry with $(S,d)$, is unique.
\space
\section{Existence and continuous dependence}\label{sec:exist}

\subsection{Segments between particles}\label{sec:exist-seg}
\begin{lemma}\label{lem:segment}
Let $\vp\colon X_d\to\R^{2,1}$ be a realization of $d$, let $\sigma\colon[0,T]\to X_d$ be a geodesic from $\hp$ to $\hp'$ that meets no other particle, let $q=\dev\hq$ and $q'=\dev\hq'$ be the developed cone points, and let $\delta$ be the distance of $q$ and $q'$ in $\Hy^2$. In a Lorentz frame with time direction $q$, the Euclidean norm of $(\vp\circ\sigma)'$ is at most $\sqrt{\cosh2\delta}$. In particular $|\vp(\hp')-\vp(\hp)|_{\Euc}\le T\sqrt{\cosh2\delta}$.
\end{lemma}

\begin{proof}
Let $\zeta(t)=-\langle\vp(\sigma(t)),q\rangle$. By Lemma~\ref{lem:height}, $\zeta$ is convex and non-decreasing. Let $v=(\vp\circ\sigma)'(T)$ be the left derivative at the end, a unit vector. By Lemma~\ref{lem:height}(2), applied to the geodesic run backwards from $\hp'$, the number $a:=-\langle v,q'\rangle$ satisfies $a\le0$. Write $q=\cosh\delta\,q'+\sinh\delta\,e$, where $e$ is a unit vector orthogonal to $q'$. Since the component of $v$ orthogonal to $q'$ has norm $\sqrt{1+a^2}$, we get
\[
\zeta'(T)=-\langle v,q\rangle\le a\cosh\delta+\sinh\delta\sqrt{1+a^2}\le\sinh\delta,
\]
since the middle term is increasing in $a$. This gives $0\le\zeta'\le\sinh\delta$. As $(\vp\circ\sigma)'$ has Minkowski norm $1$ and time component $\zeta'$, its Euclidean norm is $\sqrt{1+2\zeta'^2}\le\sqrt{\cosh2\delta}$.
\end{proof}

\begin{lemma}\label{lem:classes}
Let $d_m\to d$ uniformly on $S\times S$ with $d_m,d\in\Met$, and let $L<\infty$. There are $m_0$ and a finite set of $\Gamma$-orbits of pairs $(\hp,\hp')$ of lifts of particles that contains every pair joined, for some $m\ge m_0$, by a $d_m$-geodesic of length at most $L$ in $X_{d_m}$ without particles in its interior. The lengths of these geodesics are bounded below by some $l_0>0$, and distinct lifts of particles have $d_m$-distance at least $l_0$.
\end{lemma}

\begin{proof}
Choose disjoint closed discs $D_j^\out$ about $p_j$ and discs $D_j^\inn\subset\Int D_j^\out$. For $m\ge m_0$, every curve that crosses $D_j^\out\setminus D_j^\inn$ has $d_m$-length at least some $c>0$, by uniform convergence. Let $c_0$ be the projection to $S$ of the interior of a geodesic as in the statement. The pair $(\hp,\hp')$ is determined, up to $\Gamma$, by the homotopy class of $c_0$ as an arc in $\Sreg$ between two punctures.

The arc $c_0$ contains at most $L/c$ maximal subarcs $\beta$ in some $D_j^\out$ that meet $D_j^\inn$, apart from the initial and the final one. We bound the winding of such a $\beta$ around $p_j$. Lift $\beta$ to $X_{d_m}$ near a lift $\hp''$ of $p_j$, with $c_0$ replaced by the geodesic, let $\gamma''$ generate the stabilizer of $\hp''$, and let $R$ be the part of a geodesic ray from $\hp''$ up to its first exit from the lift $\hat D$ of $D_j^\out$. The translates $(\gamma'')^iR$ are disjoint except for $\hp''$, and they separate $\hat D\setminus\{\hp''\}$ into fundamental domains. If $\beta$ meets $(\gamma'')^iR$ and $(\gamma'')^{i'}R$, then the directions at $\hp''$ of these two points of $\beta$ are at distance $|i-i'|\alpha_j(d_m)$. This is less than $\pi$ by Lemma~\ref{lem:Xd}, because the geodesic between them misses $\hp''$, and therefore $|i-i'|<\pi/\theta_j$. It follows that $\beta$ is homotopic in $D_j^\out\setminus\{p_j\}$, relative to its endpoints, to an arc in $\partial D_j^\out$ that winds at most $\pi/\theta_j+2$ times, uniformly in $m$.

The other parts of $c_0$, apart from the ends, lie in the compact set $S\setminus\bigcup_j\Int D_j^\inn$. Divide them into a bounded number of pieces of small $d_m$-length. These have small $d$-diameter and lie in discs of $\Sreg$ from a finite cover, which leaves finitely many homotopy classes for the part of $c_0$ between its first exit from and its last entrance to the discs $D_j^\out$, up to sliding the endpoints in $\partial D_j^\out$. An initial or final part of $c_0$ in $D_j^\out$ joins the puncture to a boundary point, and it is unique up to homotopy and rotation about the puncture. This proves finiteness.

An arc from $p_j$ to $p_j$ that stays in $D_j^\out$ has equal end lifts, so an arc between different lifts of $p_j$ has $d_m$-length at least $c$. Arcs between different particles have length at least $\frac12\min_{i\ne j}d(p_i,p_j)$ for $m$ large. The geodesic between two distinct lifts of particles contains such an arc.
\end{proof}

\subsection{Compactness}\label{sec:exist-compact}
Let $h_m\to h$ in $\Teich$, and take representatives and developing maps $\dev_m\to\dev$ as in Lemma~\ref{lem:gauge}, with holonomies $\rho_m\to\rho$. Let $d_m\to d$ uniformly on $S\times S$, all in $\Met$. We use the same set $\hX$ as the underlying set of the completed universal covers of all $(\Sreg,h_m)$ and of all $X_{d_m}$, with its two topologies: that of $(\hX,h)$, and that of $X_d$. These agree. On compact subsets of $\hX$ the lifted metrics $d_m$ converge uniformly to $d$. Indeed, near a lift $\hp$ of $p_j$ the distance of $x$ to $\hp$ is $d_m(x,p_j)$, and a $d$-geodesic between two points of a compact set can be divided into finitely many pieces that lie in evenly covered discs and pieces near particles, which are replaced by radial paths. A geodesic of bounded length visits a small disc of radius $\varrho$ about a particle, separated by exits from a fixed larger disc, only a bounded number of times, and each replacement costs at most $2\varrho$ plus an error that tends to zero as $m\to\infty$. The total error is therefore arbitrarily small. This gives $\limsup d_m\le d$, and the same argument with $d$ and $d_m$ exchanged, which uses only the uniform closeness of the metrics on $S$, gives the converse.

\begin{theorem}\label{thm:compact}
Let $h_m\to h$ and $d_m\to d$ be as above, and let $\vp_m$ be realizations of $d_m$ with data $(h_m,\tau_m)$, normalized by $\vp_m(\hp)=0$ for a fixed lift $\hp$ of $p_1$. After passing to a subsequence, $\tau_m(\gamma)\to\tau(\gamma)$ for all $\gamma\in\Gamma$, where $\tau\in Z^1_{\para}(\rho)$, and $\vp_m\to\vp$ uniformly on compact subsets of $X_d$, where $\vp$ is a realization of $d$ in $M(h,\tau)$. Moreover, there are homeomorphisms $\kappa_m\colon\Nor\to\Nor_m$ between the surfaces of support normals, with $p_j^*\mapsto p_{j}^*$ and compatible with the markings, such that $(\vp_m,\nu_m)\circ\kappa_m\to(\vp,\nu)$ uniformly on compact subsets of the completed universal cover of $\Nor^\circ$, and
\begin{equation}\label{eq:pi-conv}
\pr_m\circ\kappa_m\to\pr\qquad\text{uniformly on }\Nor .
\end{equation}
\end{theorem}

\begin{proof}
All constants below are independent of $m$, for $m\ge m_0$. For a lift $\hp'$ of a particle we say that points or vectors are \emph{bounded relative to $\hp'$} if they are bounded in a Lorentz frame with origin $\vp_m(\hp')$ and time direction $\dev_m\hq'$. This condition is invariant under $\Stab(\hp')$. For fixed $\hp'$ the points $\dev_m\hq'$ converge.

\emph{(a) Lifts of particles.} We claim that, if $d_m(\hp',\hp'')\le L$, then $\vp_m$ on the geodesic $[\hp',\hp'']$ and $\dev_m\hq''$ are bounded relative to $\hp'$ by a constant $C(L)$. The geodesic is a chain of at most $L/l_0+1$ arcs without interior particles, and by Lemma~\ref{lem:classes} the pairs of their endpoints belong to finitely many $\Gamma$-orbits. The distance of $\dev_m\hq_1$ and $\dev_m\hq_2$ is constant on the $\Gamma$-orbit of a pair and converges as $m\to\infty$ for each of these orbits, so it is bounded. The claim follows from Lemma~\ref{lem:segment}, applied to each arc.

For each $\gamma\in\Gamma$ the distances $d_m(\hp,\gamma\hp)$ are bounded in $m$. To see this, take a curve of finite $d$-length in $S$ whose interior is in $\Sreg$ and that lifts to a curve from $\hp$ to $\gamma\hp$, divide it into $N$ short pieces that lie in small discs, and replace each piece by a short $d_m$-path in the same disc. The resulting curve has the same end lifts and has $d_m$-length at most the $d$-length plus a small error. By the claim, $\tau_m(\gamma)=\vp_m(\gamma\hp)$ is bounded for each generator $\gamma$. Pass to a subsequence with $\tau_m\to\tau$. For the lifts $\hp_j$ fixed by $\gamma_j$ the points $a_j^m=\vp_m(\hp_j)$ are bounded, and $\tau_m(\gamma_j)=(I-\rho_m(\gamma_j))a_j^m$; passing to the limit, $\tau$ is parabolic.

\emph{(b) All points.} There is a triangulation of $S$ with vertex set $P$, where loops and multiple edges are allowed, since $\chi(\Sreg)<0$. For each of its triangles fix a lift to $\hX$, with vertices $\hp_1,\hp_2,\hp_3$, and let $\Delta^m\subset X_{d_m}$ be the union of the $d_m$-geodesics $[\hp_1,w]$ with $w\in[\hp_2,\hp_3]$. Straightening the edges and coning defines an equivariant map $\hX\to X_{d_m}$ that is equivariantly homotopic to the identity, relative to the lifts of particles. The induced map $S\to S$ has degree one, and the translates of the sets $\Delta^m$ cover $X_{d_m}$. As in~(a), the sides of the $\Delta^m$ have length at most a constant $L_0$.

Let $d_m(x,\hp)\le R$. Then $x$ lies in a translate of some $\Delta^m$, with vertices again denoted by $\hp_1,\hp_2,\hp_3$, on a geodesic $[\hp_1,w]$, and $d_m(\hp,\hp_i)\le R+3L_0$. By~(a), $\vp_m(w)$ is bounded relative to $\hp$. Let $\hp'$ be the last particle before $w$ on $[\hp_1,w]$. If $x\in[\hp_1,\hp']$, then $\vp_m(x)$ is bounded by~(a). Let $x\in[\hp',w]$. The height $\zeta=-\langle\vp_m-\vp_m(\hp'),\dev_m\hq'\rangle$ is non-decreasing on $[\hp',w]$ by Lemma~\ref{lem:height}(2), so $0\le\zeta\le\zeta(w)\le C$. The length of the projection of $\vp_m([\hp',w])$ to the plane orthogonal to $\dev_m\hq'$ is $\int\sqrt{1+\zeta'^2}\le 2L_0+C$. We have shown that
\begin{equation}\label{eq:pos-bound}
d_m(x,\hp)\le R\quad\Longrightarrow\quad\vp_m(x)\text{ is bounded relative to }\hp\text{ by a constant }C(R).
\end{equation}

\emph{(c) Normals.} We claim that for $d_m(x,\hp)\le R$ every support normal of $\vp_m$ at $x$ is at distance at most $C'(R)$ from $\dev_m\hq$. Let $r=l_0/4$. If $d_m(x,\hp')<r$ for a lift $\hp'$ of a particle, we work in a frame adapted to $\hp'$, otherwise in a frame adapted to $\hp$. By~(a) this makes no difference for the claim. Let $x$ not be a particle and let the support normal have slope $p\ne0$; put $e=p/|p|$. Let $x_h$ be the horizontal component of $\vp_m(x)$. The horizontal projection of $\vp_m$ is a local homeomorphism on $X$. Lift the ray $u\mapsto x_h+ue$, $u\ge0$, to a curve in $X_{d_m}$ that starts at $x$. The height of $\vp_m$ along this curve is a locally convex function of $u$ with initial slope at least $|p|$, so its slope is at least $|p|$, and the $d_m$-length of the curve up to the parameter $u$ is at most $u\sqrt{1-|p|^2}$. As $X_{d_m}$ is complete, the lift continues until it reaches a particle or leaves any given ball.

If $x$ is not within distance $r$ of a particle, consider the ball of radius $r/2$ about $x$. It contains no particle, so the lift leaves it at some $u$, and $u\le C$ by~\eqref{eq:pos-bound}. This gives $r/2\le C\sqrt{1-|p|^2}$. Now let $d_m(x,\hp')<r$, and let $\vp_m(\hp')=0$. The geodesic $[\hp',x]$ contains no particle except $\hp'$. By Lemma~\ref{lem:height}(2), applied from $\hp'$, the height of $\vp_m(x)$ is non-negative, and applied from $x$ it gives $\langle\vp_m(\hp')-\vp_m(x),n\rangle\le0$ for the normal $n$ of slope $p$, that is, $p\cdot x_h\ge-\langle\vp_m(x),\dev_m\hq'\rangle\ge0$. We obtain $|x_h+ue|^2\ge|x_h|^2+u^2>0$ for $u>0$, and the lift does not reach $\hp'$. Since there is no other particle in the ball of radius $2r$ about $\hp'$, the lift leaves this ball at some $u\le C$, and $r\le C\sqrt{1-|p|^2}$. In both cases $|p|\le1-\eps(R)$. The normals at particles are limits of normals at nearby points and of convex combinations of these, so the claim holds there as well.

\emph{(d) Convergence.} By~(c), on bounded sets the horizontal projections are locally bi-Lipschitz with uniform constants. Let $x_0\in X$. Lifting horizontal rays from $x_0$ as in~(c), we stay in a small ball of $X_{d_m}$ that contains no particle, so near $x_0$ the surface given by $\vp_m$ is a graph over a disc of radius independent of $m$, of a convex function with slopes at most $1-\eps$. In the same way, lifting the rays from $0$ in $C_{\theta_j}$, we find graphs over discs of $C_{\theta_j}$ of uniform radius near each $\hp_j$. The maps $\vp_m$ are uniformly Lipschitz on compact sets. By the Arzel\`a--Ascoli theorem a subsequence converges, $\vp_m\to\vp$, uniformly on compact sets, together with the graph functions, $f_m\to f$. The limits are convex with slopes at most $1-\eps$. By Lemma~\ref{lem:length}(3) $d_{f_m}\to d_f$ locally, while $d_{f_m}=d_m\to d$. This shows that $\vp$ is locally an isometry from $X_d$ onto convex graphs as in Definition~\ref{def:surface}; it is also $\rho_\tau$-equivariant.

\emph{(e) The limit is realized in $M(h,\tau)$.} By~(d), the subdifferentials of the functions $f_m$ converge as graphs to those of $f$, so the $C^{1,1}$-surfaces given by $\vp_m+\nu_m$ converge locally in $C^1$ to the surface given by $\vp+\nu$, uniformly modulo $\Gamma$. By gluing local graph maps with a partition of unity and projecting along a transverse vector field, one obtains local homeomorphisms $\kappa_m\colon\Nor\to\Nor_m$ that are close to the identity in this sense and, by the local $C^1$ convergence, uniformly Lipschitz for the metrics of $\Nor^{(1)}$ and $\Nor_m^{(1)}$. They can be chosen with $\kappa_m(p_j^*)=p_j^*$, and they are injective on balls whose radius does not depend on $m$. As $\Nor$ is compact, $\kappa_m$ is a covering. A point that is mapped to $p_1^*$ is close to $p_1^*$, so it is equal to $p_1^*$, and the covering has degree one. Hence the $\kappa_m$ are homeomorphisms. They respect the markings by Remark~\ref{rem:isotopy}, since the projections $\Nor_m\to(S,d_m)$ and $\Nor\to(S,d)$ correspond up to small errors. By~\eqref{eq:pi-lip} the maps $\pr_m\circ\kappa_m\colon\Nor^{(1)}\to(S,h_m)$ are uniformly Lipschitz, so~\eqref{eq:pi-conv} holds for a subsequence and some map $\pr$, and $\dev\circ\tilde\pr=\nu$. Each $\pr_m$ is a uniform limit of homeomorphisms in the class of the marking, so $\pr$ is one as well. This is~\eqref{eq:hyp-pi} for $\vp$, and Proposition~\ref{prop:converse}(2) shows that $\vp$ is the realization of $d$ by a future-convex Cauchy surface of $M(h,\tau)$.
\end{proof}

\subsection{Flat metrics with cone points}\label{sec:exist-flat}
Let $V\subset\Sreg$ be a finite set and $Q=P\cup V$. Let $\Dcal=\Dcal(V)$ be the set of flat metrics on $S$ with cone angles $\alpha_j>\theta_j$ at $p_j$ and $\beta_v>2\pi$ at $v\in V$, up to isometries isotopic to the identity relative to $Q$. A sequence converges in $\Dcal$ if there are representatives that converge uniformly on $S\times S$. By the Gauss--Bonnet formula the vector of cone angles lies in the open simplex
\begin{equation}\label{eq:simplex}
\Delta=\Bigl\{(\alpha,\beta):\alpha_j>\theta_j,\ \beta_v>2\pi,\ \sum_j(\alpha_j-\theta_j)+\sum_v(\beta_v-2\pi)=-2\pi\chi(S,\theta)\Bigr\}
\end{equation}
of dimension $n+|V|-1$. Let $\bar\Delta$ be its closure. We need a comparison of lengths, which is used again in Section~\ref{sec:prop}. For a metric $d$ on $S$ and a free homotopy class $\gamma$ in $S\setminus Q$ let $\ell_d(\gamma)$ be the infimum of the $d$-lengths of curves in this class.

\begin{lemma}\label{lem:lengths}
Let $Q\subset S$ be finite, let $h_0$ be a hyperbolic or flat metric on $S$ with cone points in $Q$, and let $d_m\to d$ uniformly on $S\times S$, where $d_m,d$ are intrinsic metrics inducing the topology of $S$. There are $r>0$ and $C<\infty$ such that for all large $m$ and all classes $\gamma$ of closed curves in $S\setminus Q$ that are neither trivial nor peripheral,
\[
\ell_{d_m}(\gamma)\ge r,\qquad\ell_{h_0}(\gamma)\le C(\ell_{d_m}(\gamma)+1).
\]
The same holds for $d$ in place of $d_m$.
\end{lemma}

\begin{proof}
Cover $S$ by finitely many open discs $U_i$ with rectifiable radii, each of which contains at most one point of $Q$. Each component $\hat U_i$ of the preimage of $U_i$ in the completed universal cover of $(S\setminus Q,h_0)$ has finite diameter, for the metric given by paths in $\hat U_i$: if $U_i$ contains a point of $Q$, two points can be joined through its lift. Let $C_1$ be the maximum of these diameters. There is $r>0$ such that every $d$-ball of radius $4r$ is contained in some $U_i$. For $m$ large, a curve of $d_m$-length at most $r$ lies in such a ball. If the curve is closed and lies in $U_i$, it is trivial or peripheral in $S\setminus Q$. This proves the first estimate. A closed curve of $d_m$-length $l$ is divided into at most $l/r+1$ pieces of length at most $r$. The ends of each piece, lifted to the completed universal cover, have $h_0$-distance at most $C_1$. The class therefore contains an element with $h_0$-length at most $C_1(l/r+1)$, up to an arbitrarily small error for avoiding $Q$.
\end{proof}

\begin{proposition}\label{prop:flat}
$\Dcal$ is homeomorphic to the product of the Teichm\"uller space of $(S,Q)$, the simplex $\Delta$, and $\R_+$. In particular it is a connected manifold of dimension $6g-6+3n+3|V|$. Moreover, the flat metric in a given conformal class with given angles and area, in a suitable representative, depends continuously, for uniform convergence, on the conformal class and on the angles in $\bar\Delta$.
\end{proposition}

\begin{proof}
For every conformal structure $c$ on $(S,Q)$ and every vector in $\bar\Delta$ there is a flat conformal metric with these angles, and it is unique up to scaling~\cite[p.~794]{Tro91}. This defines a bijection between the product and $\Dcal$; see also~\cite{Tro07}.

\emph{Continuity of the metric.} Let $c_k\to c$ and let the angles $\gamma^k\in\bar\Delta$ converge to $\gamma$. Represent $c_k,c$ by smooth metrics $g_k\to g_0$ that are equal to $|dz_a|^2$ on fixed discs about the points $q_a\in Q$. The flat metric is $e^{2u_k}g_k$, where $\Delta_{g_k}u_k=K_{g_k}+2\pi\sum_a(t_a^k-1)\delta_{q_a}$ and $t_a^k=\gamma_a^k/2\pi$. The right side has total mass zero. With a fixed cutoff function $\chi_a$ we have $u_k=\sum_a(t^k_a-1)\chi_a\log|z_a|+w_k$, where $w_k$ solves a linear elliptic equation with smooth right side, so $w_k\to w$ smoothly after normalization of the constant. As $t_a^k\to t_a>0$, the discs $\{|z_a|<r\}$ have diameter at most $Cr^{t_a/2}$ for all $k$. Off these discs the metrics converge smoothly, and it follows that the distance functions converge uniformly.

\emph{Continuity of the inverse.} Let $d_k\to d$ in $\Dcal$. The angles of $d_k$ lie in the bounded set $\Delta$. The areas are bounded, because $\Area(S,d_k)\le(\pi+\frac12\omega^-(S))\diam(S,d_k)^2$ by~\cite[Corollary~25(1)]{Deb16}, where the total negative curvature $\omega^-(S)$ is bounded in terms of the angles. Suppose first that the Teichm\"uller space of $(S,Q)$ has positive dimension. By Lemma~\ref{lem:lengths} there is $r>0$ with $\ell_{d_k}(\gamma)\ge r$ for all essential non-peripheral simple closed curves $\gamma$. If $A\subset S\setminus Q$ is an annulus of modulus $\mathsf m$ homotopic to $\gamma$, embedded conformally for $c_k$, then $r^2\le\Area(S,d_k)/\mathsf m$ by the Cauchy--Schwarz inequality, which bounds the moduli of such annuli. By the collar lemma the lengths of closed geodesics of the complete hyperbolic metrics in the classes $c_k$ are bounded below. By Mumford's compactness theorem~\cite{Mum71}, in the form for punctured surfaces~\cite[Theorem~2.12]{Zha24}, there are mapping classes, represented by homeomorphisms $\phi_k$ fixing $Q$, such that $\phi_k^*c_k$ stays in a compact set. For a subsequence $\phi_k^*c_k$, the angles and the areas converge. The limit of the areas is positive, since the diameters of $d_k$ converge to that of $d$. By the continuity already proved, $\phi_k^*d_k\to d_*$ uniformly for suitable representatives, where $d_*$ is flat with cone points in $Q$. The maps $\phi_k\colon(S,d_*)\to(S,d)$ are then isometric up to an error that tends to zero, and for a subsequence they converge uniformly to an isometry $\phi$ that fixes $Q$. By Remark~\ref{rem:isotopy} $\phi_k$ is isotopic to $\phi$ relative to $Q$ for $k$ large. It follows that the conformal class, the angles and the area of $d_k$ converge to those of $d$. If the Teichm\"uller space is a point, that is, $g=0$ and $|Q|=3$, the same argument applies without the discussion of moduli, since then every homeomorphism fixing $Q$ is isotopic to the identity up to orientation. The dimension is $6g-6+2(n+|V|)+(n+|V|-1)+1$.
\end{proof}

\subsection{Polyhedral surfaces}\label{sec:exist-poly}
We describe polyhedral surfaces by their support functions. In the following definition $\mathcal A$ is the set of lifts of the vertices of the surface, $z_a$ is the position of the vertex $a$, and $C_a$ is the set of support normals at $a$, regarded as a subset of $\hX$. Let $\mathcal A$ be a set with an action of $\Gamma$ that is the union of the set of lifts $\hq$ of the points of $P$ and of $|V|$ free orbits, one for each $v\in V$. Let $z=(z_a)_{a\in\mathcal A}$ be a family of vectors in $\R^{2,1}$ with $z_{\gamma a}=\rho_\tau(\gamma)z_a$. Put $\lin_a(y)=\langle z_a,\dev y\rangle$. We say that an equivariant function $s$ with data $(h,\tau)$ is \emph{polyhedral with vertices $z$} if there are connected closed sets $C_a\subset\hX$, $a\in\mathcal A$, with $C_{\gamma a}=\gamma C_a$ and the following properties.
\begin{enumerate}[label=(P\arabic*)]
\item If $a$ belongs to a free orbit, then $C_a$ is a compact subset of $X$ with non-empty interior. If $a=\hq$, then $C_a$ contains a neighbourhood of $\hq$, contains no other cone point, and its image in $S$ is closed; the quotient of $C_a$ by $\Stab(\hq)$ is compact.
\item Every $y\in\hX$ lies in only finitely many of the sets $C_a$. Let $I(y)$ be the set of these $a$. The functions $\lin_a$, $a\in I(y)$, are pairwise different, and $y$ has a neighbourhood $U$ such that $s=\max_{a\in I(y)}\lin_a$ on $U$ and such that, for every $a\in I(y)$, the set $C_a\cap U$ is equal to $\{x\in U:s(x)=\lin_a(x)\}$ and is the closure in $U$ of its interior.
\end{enumerate}
In~(P2) nothing is required of $\lin_a$ for $a\notin I(y)$. Different labels can have the same vector $z_a$, so a label is not determined by its linear function. For example, let $\theta_j=2\pi/k$ and let $a$ belong to a free orbit. Then $\rho_\tau(\gamma_j)$ is a rotation of order $k$ about a line, so $z_a=z_b$ and $\lin_a=\lin_b$ for $b=\gamma_j^ka\ne a$, although $C_a$ and $C_b$ are different.

By~(P1) and~(P2) the family of the sets $C_a$ is locally finite in $X$, since $\Gamma$ acts properly on $X$, and every $\hq$ has a neighbourhood that meets only $C_{\hq}$. We can therefore choose the neighbourhood $U$ in~(P2) such that it meets only the sets $C_a$ with $a\in I(y)$, and any smaller neighbourhood has the same properties.

\begin{lemma}\label{lem:poly}
\begin{enumerate}[label=(\arabic*)]
\item Let $s$ be polyhedral with vertices $z$. Then $s$ is the support function of a future-convex Cauchy surface of $M(h,\tau)$ that is polyhedral with one vertex for each $\Gamma$-orbit in $\mathcal A$. The set of support normals at the vertex $a$ is $C_a$, the induced metric is a strict polyhedral metric, and the angle at the vertex $a$ is the sum of $\Area(C_a)$, or $\Area(C_a/\Stab(a))$, and $2\pi$ or $\theta_j$, respectively.
\item Let $s$ be as in~(1). For all $(h',\tau',z')$ sufficiently close to $(h,\tau,z)$, in the normalization of Lemma~\ref{lem:gauge} and with $z'_{\gamma a}=\rho'_{\tau'}(\gamma)z'_a$, there is a polyhedral function $s'$ with data $(h',\tau')$ and vertices $z'$ whose cells $C'_a$ are close to $C_a$. Together with these cells it is unique.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) By~(P2), $A_s\ge0$ on $X$. Let $a$ belong to a free orbit. By~(P2), near each of its points the set $C_a$ is the set where the homogeneous extension of $s$, a convex function, is equal to its affine support $\langle z_a,\cdot\rangle$; in particular $C_a$ is locally convex. As in the proof of Lemma~\ref{lem:contact}, a compact connected locally convex set in $X$ is mapped by $\dev$ isometrically onto a convex set, and this makes $C_a$ a compact convex polygon in $\Hy^2$. If $a=\hq$, then $C_a/\Stab(\hq)$ is a compact locally convex polygonal neighbourhood of the apex of $\Hy^2_{\theta_j}$.

Let $T>0$, let $\Sigma'$ be the Cauchy surface with support function $s-T$ from Proposition~\ref{prop:converse}(1), of class $C^{1,1}$ as in the proof of part~(2) of that proposition, and let $\Nor'$, $\nu'$, $\pr'$ be the corresponding objects. Consider $\vp^0:=\vp'-T\nu'$ on $\widetilde\Nor'$. For $y\in X$ it maps $K'_y$ bijectively onto the subdifferential at $y$ of the homogeneous extension of $s$, which is the convex hull of the points $z_a$, $a\in I(y)$. These points are pairwise different. For $a\in\mathcal A$ let $\mathcal C_a$ be the set of the points $\xi$ with $\tilde\pr'(\xi)\in C_a$ and $\vp^0(\xi)=z_a$. Then $\tilde\pr'$ maps $\mathcal C_a$ homeomorphically onto $C_a$. The sets $\mathcal C_a$ are pairwise disjoint: a common point of $\mathcal C_a$ and $\mathcal C_b$ would lie over a point $y$ with $a,b\in I(y)$, and $z_a\ne z_b$. Let $a\ne b$ be such that $C_a\cap C_b$ contains more than one point. If $a$ and $b$ belong to free orbits, then this set is a segment: the segments in $C_a$ and in $C_b$ between two common points have the same image under $\dev$ and the same initial point, so they coincide. If $a$ or $b$ is a cone point, then it is a finite union of segments and points. We call these segments edges. Over the interior of an edge in $C_a\cap C_b$ the surface $\widetilde\Nor'$ is the product of the edge and the segment $[z_a,z_b]$. Collapse the sets $\mathcal C_a$ and, for each point of such a segment, the corresponding copy of the edge. These sets are discs and segments, so the quotient of $\Nor'$ is again a surface, the quotient map is a uniform limit of homeomorphisms by Moore's theorem, and $\vp^0$ induces a map $\vp$ on the completed universal cover of the quotient. Near the vertex $a$ of a free orbit the image of $\vp$ is the boundary of the cone $\{x:\langle x-z_a,w\rangle\le0\text{ for all }w\in\dev(C_a)\}$, which is the graph of a convex function with slopes bounded away from $1$, since $C_a$ is compact in $\Hy^2$. At $a=\hq$ the same description holds in $\R^{2,1}_{\theta_j}$. Near the other points the image is a plane or a wedge. This verifies that $\vp$ satisfies (i) and (ii) of Definition~\ref{def:surface} locally. Its surface of support normals is $\Nor'$, with the maps $\nu'$ and $\pr'$. The induced metric is flat with cone points at the vertices. The angle at $a$ follows from the Gauss--Bonnet formula as in Lemma~\ref{lem:cone}, so the metric is strict polyhedral. By Proposition~\ref{prop:converse}(2), $\vp$ is given by a Cauchy surface of $M(h,\tau)$.

(2) For $y\in\hX$ choose a neighbourhood $U_y$ as in~(P2) that meets only the cells $C_a$ with $a\in I(y)$. For $y=\hq$ take $U_{\hq}$ invariant under $\Stab(\hq)$, with $I(\hq)=\{\hq\}$. Finitely many of the sets $U_y$, with $y=y_1,\dots,y_k$, and smaller compact, or for $y_i=\hq$ closed and invariant, sets $W_i\subset U_{y_i}$ have the property that the translates of the interiors of the $W_i$ cover $\hX$. Let $w\in W_i\cap\gamma W_{i'}$ and let $a\in I(y_i)\setminus\gamma I(y_{i'})$. Then $w\notin C_a$, so $\lin_a(w)<s(w)$ by~(P2), with a positive gap that is uniform by compactness. For $(h',\tau',z')$ close to $(h,\tau,z)$ the functions $\lin_a'(y)=\langle z_a',\dev'y\rangle$ are uniformly close to $\lin_a$ on the sets $W_i$, for $a\in I(y_i)$, since $\dev'\to\dev$ uniformly on compact sets and by the normalization near the cone points. The functions $\max_{a\in I(y_i)}\lin'_a$ on $W_i$ and their translates consequently agree on overlaps, and define an equivariant function $s'$. For a free $a$, choose a small neighbourhood $W$ of $C_a$ in $X$ that is mapped by $\dev'$ homeomorphically onto a convex set. The homogeneous extension of $s'$ is convex over $W$, and $\langle z_a',\cdot\rangle$ is an affine support of it, so $C_a':=\{s'=\lin'_a\}\cap W$ is convex. It is close to $C_a$ in the Hausdorff metric, because this holds for the finitely many half-planes that define it, and it has interior points, so it is the closure of its interior. For $a=\hq$, the function $s'-\lin_a'\ge0$ has the form $\cosh r\,u$, where $u$ is convex on rays, so in a neighbourhood $W$ of $C_a$ the set $C'_a:=\{s'=\lin'_a\}\cap W$ is star-shaped about $\hq$, contains a neighbourhood of $\hq$, and is close to $C_a$. In each sector of angle less than $\pi$ about $\hq$ this set is convex in the coordinate $z$ of~\eqref{eq:klein} and has interior points, so it is the closure of its interior.

Let $w$ be an interior point of $W_i$, let $a\in I(y_i)$ and $s'(w)=\lin'_a(w)$. Then $s(w)-\lin_a(w)$ is small. Since $s>\lin_a$ on $W_i\setminus C_a$, compactness shows that $w$ is close to $C_a$, so $w\in W$ and $w\in C'_a$. It follows that for every interior point $w$ of $W_i$ the labels $a$ with $w\in C'_a$ are exactly those $a\in I(y_i)$ with $s'(w)=\lin'_a(w)$: a set $C'_a$ with $a\notin I(y_i)$ is close to $C_a$ and does not meet $W_i$. Near $w$ the function $s'$ is the maximum of the $\lin'_a$ with these labels, since the other functions $\lin'_b$, $b\in I(y_i)$, are smaller than $s'$ at $w$. The functions $\lin'_a$, $a\in I(y_i)$, are pairwise different since they are close to the pairwise different functions $\lin_a$. This proves~(P1) and~(P2) for $s'$. If $s''$ is another such function, with cells close to the $C_a$, then on $W_i$ only labels in $I(y_i)$ occur, and $s''=\max_{a\in I(y_i)}\lin'_a=s'$: at $w\in W_i$ we have $s''(w)=\lin'_a(w)$ for some $a\in I(y_i)$, and $s''\ge\lin'_b$ near $w$ for all $b\in I(y_i)$ by convexity, if $W_i$ is small.
\end{proof}

Fix $h$. Let $\Pcal_0$ be the set of polyhedral functions $s$ with data $(h,\tau)$ for some $\tau$, together with their labelled cells $(C_a)_{a\in\mathcal A}$, modulo the addition of linear functions $\langle v,\dev\cdot\rangle$, which corresponds to translations. By Lemma~\ref{lem:poly}(2) the pairs $(\tau,z)$ are local coordinates. By $z_{\gamma a}=\rho_\tau(\gamma)z_a$ the family $z$ is determined by one vector for each orbit. For $a=\hq_j$ this vector lies on the axis of $\rho_\tau(\gamma_j)$, and for $a$ in a free orbit it is arbitrary. The dimension of $\Pcal_0$ is therefore
\[
(6g-6+2n+3)+n+3|V|-3=6g-6+3n+3|V| .
\]
The vectors $z_a$ are determined by $s$ and the cells, since $s=\lin_a$ on $C_a$. $\Pcal_0$ is a Hausdorff space for the topology of uniform convergence of the functions, modulo linear functions, together with Hausdorff convergence of the labelled cells. Let $\Pcal\to\Pcal_0$ be the covering whose fibre over $s$ is the set of isotopy classes relative to $P\cup V$ of homeomorphisms from $(S,P\cup V)$ to the corresponding surface with its labelled vertices that are isotopic, relative to $P$, to the marking of the surface in $M(h,\tau)$ and that are compatible with the labels in the following sense. We identify $\mathcal A$ once and for all with the set of lifts of $P\cup V$ to the completed universal cover of $\Sreg$. A homeomorphism $f$ as above has a unique $\Gamma$-equivariant lift to the completed universal covers, since $\Gamma$ has trivial centre, and we require that this lift sends every $a\in\mathcal A$ to the vertex with label $a$. The lift at $a$ does not change under isotopies relative to $P\cup V$, so the labels of the cells are determined by the class of $f$, and every family of labels occurs for some $f$. A path in $\Pcal_0$ carries such classes along, since nearby surfaces are close. The labels are carried along as well: the cells with the same label on nearby surfaces are close, so a homeomorphism close to the identity that maps vertices to vertices sends the vertex with label $a$ to the vertex with label $a$. Thus $\Pcal$ is a Hausdorff manifold of the same dimension, and it is the space of marked convex polyhedral surfaces of Corollary~\ref{cor:C}. By Lemma~\ref{lem:poly}(1) the induced metric defines a map
\[
I\colon\Pcal\to\Dcal .
\]

\begin{lemma}\label{lem:nonempty}
$\Pcal$ is not empty.
\end{lemma}

\begin{proof}
Let $\tau=0$ and identify $S$ with the underlying surface of $h$, with $P\cup V\subset S$. Let $\mathcal A$ be the set of lifts of $P\cup V$ to $\hX$, $z_a=\dev a$, and $s(y)=-\cosh d_h(y,P\cup V)$. Since a shortest path of $(S,h)$ does not pass through a cone point of angle less than $2\pi$, near every $y$ the function $s$ is the maximum of the finitely many functions $\langle\dev a,\dev\cdot\rangle=-\cosh d(a,\cdot)$, for the points $a$ that are joined to $y$ by lifts of shortest paths. Let $C_a$ be the Voronoi cell of $a$, the set of $y$ for which a shortest path from $y$ to $P\cup V$ lifts to a path from $y$ to $a$. It is star-shaped about $a$, contains a neighbourhood of $a$, and satisfies~(P1). The functions $\lin_a$, $a\in I(y)$, are pairwise different, since the shortest paths from $y$ to these points have the same length and start in different directions, and $\dev$ is an isometry along them. If $a\in I(y)$, $y'$ is close to $y$ and $s(y')=\lin_a(y')$, then the segment from $a$ to $y'$ close to the given one has length $d_h(y',P\cup V)$, so $y'\in C_a$. Conversely $s=\lin_a$ on $C_a$. The points of a shortest path from $a$ to $y$ other than $y$ have only this shortest path to $P\cup V$, so they are interior points of $C_a$, and $C_a$ is the closure of its interior. For $y=\hq$ we have $I(y)=\{\hq\}$. This proves~(P2), and $s$ is polyhedral with vertices $z$.
\end{proof}

\begin{theorem}\label{thm:poly}
$I\colon\Pcal\to\Dcal$ is a homeomorphism.
\end{theorem}

\begin{proof}
\emph{Continuity and injectivity.} If $(\tau',z')\to(\tau,z)$, then the surfaces converge locally as graphs with slopes bounded away from $1$, and their metrics converge uniformly for suitable homeomorphisms close to the identity, by Lemma~\ref{lem:length}(3). This proves that $I$ is continuous. If two elements of $\Pcal$ have the same image, then they give two realizations $\vp_1,\vp_2$ of one metric $d$ on $S$, both defined on $X_d$ and compatible with the markings relative to $P\cup V$. By Theorem~\ref{thm:unique}, $\vp_1=\vp_2+v_0$. The two elements then have the same support function up to a linear function, the same marking, and hence the same labelled cells, and they define the same element of $\Pcal$.

\emph{Properness.} Let $\Sigma_m\in\Pcal$ and $I(\Sigma_m)=d_m\to d$ in $\Dcal$. Choose representatives $d_m\to d$ uniformly on $S$. By Theorem~\ref{thm:compact}, applied with $h_m=h$, after translations and for a subsequence the realizations $\vp_m$ converge to a realization $\vp$ of $d$. Let $\mathcal A\subset X_d$ be the set of lifts of $P\cup V$. For $a\in\mathcal A$ let $C_a^m$ be the cell of $\vp_m$, $z^m_a=\vp_m(a)\to z_a=\vp(a)$, and let $C_a=\tilde\pr(\{a\}\times G(a))$ be the set of normals of $\vp$ at $a$, transported to $\hX$ by $\pr$.

Let $y_m\to y$ in $\hX$ and $y_m\in C^m_{a_m}$. We claim that, for large $m$, $a_m\in I(y):=\{a:y\in C_a\}$, up to the action of $\Stab(y)$ if $y$ is a cone point. There are points $\xi_m=(a_m,n_m)$ of $\widetilde\Nor_m$, or of its completion, with $\tilde\pr_m(\xi_m)=y_m$. By~\eqref{eq:pi-conv} the points $\kappa_m^{-1}(\xi_m)$ converge, after passing to a subsequence, to a point $\xi$ of the contact set $K_y$ of $\vp$. If $y\in X$, this holds without modification, since $K_y$ is compact and has a compact neighbourhood in $\widetilde\Nor$. If $y=\hq$, then $K_{q_j}=\{p_j^*\}$ by Lemma~\ref{lem:faces}(1) and Lemma~\ref{lem:cone}, because $\alpha_j(d)>\theta_j$. In the first case, the points $a_m$ of $X_d$ converge to the point $x$ of $X_d$ under $\xi$. As $\mathcal A$ is a discrete subset of $X_d$, $a_m=x$ for large $m$, so $x\in\mathcal A$ and $y\in C_x$. In the second case $a_m=\hp_j$ for large $m$, which proves the claim. Since $K_y$ is compact, $I(y)$ is finite.

We verify~(P1) and~(P2) for the support function $s$ of $\vp$ and the sets $C_a$. The angles of $d$ at $a$ are larger than $2\pi$ or $\theta_j$, so $C_a$ has interior points, and $C_{\hp_j}$ contains a neighbourhood of $\hq_j$ by Lemma~\ref{lem:cone}. The remaining parts of~(P1) follow from Lemmas~\ref{lem:fibres}--\ref{lem:faces}. At $y=\hq_j$ we have $I(y)=\{\hp_j\}$, and~(P2) is clear. Let $y\in X$. By the claim, for $m$ large $s_m$ is, in a neighbourhood of $y$ that does not depend on $m$, at each point equal to one of the functions $\lin_a^m$ with $a\in I(y)$. In the limit, $s$ is at each point near $y$ equal to one of the $\lin_a$ with $a\in I(y)$. For $a\in I(y)$ we have $z_a\in\partial F(y)$ by Proposition~\ref{prop:support}, where $F$ is the homogeneous extension of $s$, so $s\ge\lin_a$ near $y$. Both facts together give $s=\max_{a\in I(y)}\lin_a$ near $y$. By Lemma~\ref{lem:contact}, $\vp$ is injective on $K_y$, so the $z_a$ with $a\in I(y)$ are pairwise different. Let $a\in I(y)$ and let $y'$ be close to $y$ with $s(y')=\lin_a(y')$. Since $\lin_a\le s$ near $y'$, we have $z_a\in\partial F(y')=\vp(K_{y'})$. Let $\xi'\in K_{y'}$ with $\vp(\xi')=z_a$. As $y'\to y$, the points $\xi'$ converge to points of $K_y$ with the same image, that is, to the point of $K_y$ over $a$. Since $\vp$ is injective on a neighbourhood of $a$ in $X_d$, $\xi'$ lies over $a$ if $y'$ is close to $y$, and $y'\in C_a$. Conversely $s=\lin_a$ on $C_a$. Near $y$ the set $C_a$ is thus $\{s=\lin_a\}$, which is convex there. As $C_a$ is, for free $a$, a compact convex set in $\Hy^2$ with interior points, and for $a=\hp_j$ the lift of the star-shaped set $D_j$, whose boundary is a radial graph, $C_a$ is the closure of its interior. This proves~(P2), and the surface given by $\vp$ is an element of $\Pcal$. By~\eqref{eq:pi-conv} the cells $C_a^m$ converge to $C_a$, and the vertices and functions converge. The markings converge too: homeomorphisms between the surfaces that are close to the identity and preserve the labelled vertices correspond to homeomorphisms of $S$ that are close to the identity and fix $P\cup V$, and these are isotopic to the identity relative to $P\cup V$ by Remark~\ref{rem:isotopy}. We conclude that $\Sigma_m$ converges to it in $\Pcal$, and $I$ is proper.

By invariance of domain $I$ is open, since $\Pcal$ and $\Dcal$ are manifolds of the same dimension. A proper map to a manifold is closed. Since $\Dcal$ is connected and $\Pcal\ne\emptyset$, $I$ is surjective.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:C}]
The first two statements are Theorem~\ref{thm:poly} and the discussion before it. By Theorem~\ref{thm:unique} the surface that realizes a strict polyhedral metric is the one in $\Pcal$.
\end{proof}

\subsection{Approximation by polyhedral metrics}\label{sec:exist-approx}
\begin{proposition}\label{prop:approx}
For every $d\in\Met$ there are finite sets $V_k\subset\Sreg$ and strict polyhedral metrics $d_k\in\Dcal(V_k)$ on $S$ with $d_k\to d$ uniformly on $S\times S$.
\end{proposition}

The proof follows that of~\cite[Proposition~5.1]{TomP}, with Euclidean in place of hyperbolic comparison triangles; Steps~1 to~4 are parallel to Steps~1 to~3 there and Step~5 to Step~4, and Lemma~\ref{lem:corner} is the Euclidean version of statement~(A) in that proof. It occupies the rest of this subsection. Let $\omega$ be the curvature measure of $d$ and $P_<=\{p_j:\alpha_j(d)<2\pi\}$. Then $\omega\le0$ on $S\setminus P_<$, and $\omega(\{p_j\})=2\pi-\alpha_j(d)$. We use the facts on surfaces of bounded curvature listed in Section~\ref{sec:set-metrics}. In particular, no point of $P_<$ is an interior point of a shortest path, because both sectors at such a point have angle at least $\pi$.

\subsubsection*{Step 1. Decomposition into triangles}
Let $\eps>0$ be small, in particular such that $3\eps$ is less than the distance of any two points of $P_<$. By a theorem of Creutz and Romney~\cite[Theorem~1.2]{CR22}, see also~\cite[Chapter~III]{AZ67}, $S$ is the union of finitely many non-overlapping closed discs $T_1,\dots,T_N$ of diameter at most $\eps$ such that each $\partial T_i$ is a Jordan curve formed by three shortest paths of $(S,d)$ and each $T_i$ is convex relative to its boundary. The last property means that, in a suitable disc $U$ that contains $T_i$ in its interior, no subarc of $\partial T_i$ is longer than a curve in $U\setminus\Int T_i$ homotopic to it there with fixed endpoints. It implies that any two points of $T_i$ are joined by a shortest path of $S$ contained in $T_i$, so $d_{T_i}=d$ on $T_i$. It also implies that short subarcs of $\partial T_i$ are shortest in $S\setminus\Int T_i$. For this reason
\begin{equation}\label{eq:ext-angle}
\text{the sector of }S\setminus\Int T_i\text{ at every }v\in\partial T_i\text{ has angle at least }\pi .
\end{equation}
Adjacent triangles need not meet along entire sides. If $p_j\in P_<$ lies on $\partial T_i$, then it is a corner of $T_i$, and the angle of $T_i$ there is at most $\alpha_j(d)-\pi<\pi$.

Let $\mathcal V$ be the set of all corners of the $T_i$ and of all points that lie in at least three of the discs. This set is finite: if three of the discs have $m$ common points, then the complete bipartite graph $K_{3,m}$ embeds in $S$, and Euler's formula gives $m\le4g+2$. Every point of $\partial T_i$ belongs to another disc by invariance of domain, and near a point of $\partial T_i\setminus\mathcal V$ exactly two discs are present, whose boundaries coincide there. This shows that $\bigcup_i\partial T_i$ is a finite graph with vertex set $\mathcal V$, and each of its edges is a common boundary arc of exactly two discs. We call $T_i$ \emph{special} if $\Int T_i$ contains a point of $P_<$. In this case it contains exactly one, so there are at most $n$ special triangles. The other triangles are called \emph{ordinary}.

\subsubsection*{Step 2. $\CAT(0)$ discs}
The surface $(S\setminus P_<,d)$ is locally $\CAT(0)$. For points $p_j$ with $\alpha_j(d)\ge2\pi$ this is Lemma~\ref{lem:Xd}(2).

\emph{Ordinary triangles.} Let $T$ be ordinary. It is convex in $S$, so $T\setminus P_<$ is locally $\CAT(0)$. By the Cartan--Hadamard theorem, or by Lemma~\ref{lem:corner} if a corner of $T$ is in $P_<$, $(T,d_T)$ is $\CAT(0)$. By the choice of $\eps$ there is at most one such corner. The angle of $T$ at each corner is less than $\pi$, since otherwise two sides together would be a local geodesic of $T$, hence the unique geodesic between its endpoints, and would coincide with the third side.

\emph{Special triangles.} Let $T$ be special and $p=p_j\in P_<\cap\Int T$. We cut $T$ along two shortest paths from $p$ into two discs whose angles at $p$ are $\alpha_j(d)/2<\pi$. By Lemma~\ref{lem:radial}(1), applied to the compact convex disc $T$, shortest paths in $T$ from $p$ are determined by their endpoints. Let $q$ be a point of $\partial T$ nearest to $p$, and let $\varphi$ be the function of Lemma~\ref{lem:radial}(2) for the curve $\zeta=\partial T$ with base point $q$. By that lemma there is a point $w\in\partial T$ such that the sector from $[p,q]$ to $[p,w]$ has angle $\alpha_j(d)/2<\pi$. Let $w_1$ be the first point of $[p,w]$ on $\partial T$. The paths $[p,q]$ and $[p,w_1]$ meet only at $p$, and they cut $T$ into two discs $Y^1,Y^2$ with angle $\alpha_j(d)/2$ at $p$. By local uniqueness of shortest paths, $Y^l\setminus\{p\}$ is locally convex in $T\setminus\{p\}$, and by Lemma~\ref{lem:corner} both $Y^l$ are $\CAT(0)$. The boundary of $Y^l$ is formed by $m_l$ shortest paths with $m_1+m_2\le9$, and it has length at most $5\eps$. A shortest path in $T$ from a point of $Y^l$ to $p$ has length at most $\eps$ and meets $\partial Y^l$, so the intrinsic diameter of $Y^l$ is at most $2\eps+\frac52\eps\le5\eps$.

(B) \emph{Let $Y$ be a $\CAT(0)$ closed disc whose boundary is formed by $m$ $d_Y$-shortest paths. Then $m\ge3$, and $Y$ is the union of at most $m-2$ non-overlapping closed discs, each convex in $Y$ and bounded by three $d_Y$-shortest paths.} Shortest paths in $Y$ are unique, so two of them meet in a connected set, which gives $m\ge3$ and the case $m=3$. Let $m\ge4$, let $v_1,v_2,v_3$ be consecutive corners, and let $c$ be the shortest path from $v_1$ to $v_3$. If $v_2\in c$, then $[v_1,v_2]\cup[v_2,v_3]=c$, and $\partial Y$ is formed by $m-1$ shortest paths. Otherwise $c\cap[v_1,v_2]=[v_1,u_1]$ and $c\cap[v_2,v_3]=[u_3,v_3]$, and the shortest paths between $u_1$, $v_2$ and $u_3$ bound a disc. The closures $E_1,\dots,E_r$ of the other components of $Y\setminus c$ are discs, each bounded by a subarc of $c$ and a subarc of the arc of $\partial Y$ from $v_3$ to $v_1$ that does not contain $v_2$. This arc consists of $m-2$ sides, and $c$ meets each of them in a connected set. If $E_i$ is bounded by $m_i$ shortest paths, then $\sum_i(m_i-1)\le(m-2)+(r-1)$, since consecutive subarcs share at most one side and other pairs share none. We get $m_i\le m-1$ and $\sum_i(m_i-2)\le m-3$. A shortest path of $Y$ that leaves one of these pieces and returns to it does so through $c$, so by uniqueness all pieces are convex in $Y$, hence $\CAT(0)$. The claim follows by induction on $m$.

By~(B), applied to $Y^1$ and $Y^2$, every special triangle is decomposed into at most five triangles. Let $\mathcal T_\eps$ be the collection of the ordinary triangles and of the triangles obtained in this way from the special ones. Every $Y\in\mathcal T_\eps$ is $\CAT(0)$ for $d_Y$, its sides are $d_Y$-shortest, and its angles are less than $\pi$ by the argument given for ordinary triangles. By Lemma~\ref{lem:corner} every point of $P_<$ is a corner of each triangle of $\mathcal T_\eps$ that contains it. The facts on angles of sectors apply to the sides of all $Y\in\mathcal T_\eps$: a shortest path of $Y^l$ is locally shortest in $S$ away from $p$, since $Y^l\setminus\{p\}$ is locally convex in $T\setminus\{p\}$ and $T$ is convex in $S$; if it starts at $p$, then it is shortest in $S$, because by uniqueness the shortest path in $T$ from $p$ to a point of $Y^l$ does not cross $[p,q]$ or $[p,w_1]$.

\subsubsection*{Step 3. The comparison surface}
Replace each $Y\in\mathcal T_\eps$ by its Euclidean comparison triangle $\bar Y$. It is non-degenerate: if one side of $Y$ were as long as the other two together, these two would form a $d_Y$-shortest path and would coincide with the first side. Glue the triangles $\bar Y$ along the same boundary arcs as the triangles $Y$; these arcs have the same lengths. The sides are subdivided by the finitely many corners of the triangles and points where at least three triangles meet. We obtain a flat surface $(\bar S,\bar d)$ with cone points and a homeomorphism $\Theta\colon S\to\bar S$ that maps $Y$ to $\bar Y$ and preserves arc length on $\partial Y$. We estimate the angles. At a corner the angle of $\bar Y$ is at least that of $Y$, by angle comparison. At a point in an open side of $Y$ the angle of $\bar Y$ is $\pi$, and that of $Y$ is at least $\pi$.

At $p_j\in P_<$ all sectors are corners, so the angle of $\bar d$ at $p_j$ is at least $\alpha_j(d)\ge\theta_j$. Let $v\in S\setminus P_<$, and let $k$ be the number of triangles of $\mathcal T_\eps$ that contain $v$ in an open side. If $k=0$, then the angle of $\bar d$ at $v$ is at least that of $d$, which is at least $2\pi$. If $k\ge2$, it is at least $2\pi$. Let $k=1$, let $v$ lie in an open side of $Y$, and let $Y'\supset Y$ be $Y$ itself if $Y$ is ordinary, and the disc $Y^l$ that contains $Y$ otherwise. If $v\in\Int Y'$, then the side is a local geodesic of $S$ at $v$, and the sectors on its other side have total angle at least $\pi$. If $v\in\partial Y'$, then the sectors outside $Y'$ have total angle at least $\pi$, by~\eqref{eq:ext-angle} if $v$ lies on the boundary of the original triangle, and otherwise because $v$ is an interior point of the shortest path $[p,q]$ or $[p,w_1]$. All these sectors are corners, so their angles do not decrease, and the angle of $\bar d$ at $v$ is again at least $2\pi$. This applies also to the points $p_j\notin P_<$, where $2\pi>\theta_j$.

\subsubsection*{Step 4. Comparison of distances}
For an ordinary triangle $T$ let $\kappa(T)\ge0$ be $\pi$ minus the sum of its angles. By~\eqref{eq:GB}, $\kappa(T)=-\omega(\Int T)-\tau_T(\text{open sides})$. We sum over all ordinary triangles, whose interiors are disjoint. An edge of the graph $\bigcup\partial T_i$ lies on the boundary of two triangles, whose turns along it are non-positive with sum $\omega$. At $v\in\mathcal V\setminus P_<$ let $\beta_1,\dots,\beta_k$ be the angles of the triangles $T_i$ that contain $v$ in an open side. They contribute at most $\sum_i(\beta_i-\pi)\le-\omega(\{v\})$; this is clear for $k=0$ and for $k\ge2$, and it follows from~\eqref{eq:ext-angle} for $k=1$. No point of $P_<$ lies in an open side. Altogether
\begin{equation}\label{eq:excess}
\sum_{T\text{ ordinary}}\kappa(T)\le-\omega(S\setminus P_<)=-2\pi\chi(S)+\sum_{p_j\in P_<}(2\pi-\alpha_j(d))\le-2\pi\chi(S,\theta).
\end{equation}

Let $T$ be ordinary, let $A,B\in\partial T$, and let $\bar A,\bar B$ be the corresponding points of $\bar T$. Then
\begin{equation}\label{eq:tri-comp}
0\le|\bar A\bar B|-d(A,B)\le\eps\,\kappa(T).
\end{equation}
The first inequality is the $\CAT(0)$ inequality, and both sides vanish if $A,B$ are on one side. Otherwise let $A,B$ lie on the sides from the corner $O$ at distances $a,b\le\eps$ from $O$, and let $\beta\le\bar\beta$ be the angles of $T$ and $\bar T$ at $O$. By monotonicity of angles in $\CAT(0)$ spaces the comparison angle at $O$ of the triangle $OAB$ lies in $[\beta,\bar\beta]$. The third side of a Euclidean triangle with sides $a,b$ changes with the enclosed angle at a rate at most $\min(a,b)\le\eps$. No angle decreases and the angle sum of $\bar T$ is $\pi$, so $\bar\beta-\beta\le\kappa(T)$, and~\eqref{eq:tri-comp} follows. For special triangles we use that the $\bar d$-distance of two points of $\Theta(\partial T)$ is at most $\frac32\eps$, since the length of $\partial T$, at most $3\eps$, is preserved. The set $\Theta(T)$ has $\bar d$-diameter at most $25\eps$, since it is connected and consists of at most five Euclidean triangles of diameter at most $5\eps$. For ordinary $T$ the diameter of $\bar T$ is at most $\eps$.

\emph{Upper bound.} Let $\sigma\colon[0,L]\to(S,d)$ be a shortest path from $x$ to $y$, parametrized by arc length. Put $t_0=0$. If $t_{l-1}<L$ is defined, choose a triangle $T_{i_l}$ with $\sigma(t)\in T_{i_l}$ for a sequence $t\downarrow t_{l-1}$, and let $t_l>t_{l-1}$ be the last time at which $\sigma$ is in $T_{i_l}$. The triangles $T_{i_1},T_{i_2},\dots$ are pairwise different, so the procedure ends with $t_M=L$ for some $M\le N$. For $1<l<M$ the points $\sigma(t_{l-1})$ and $\sigma(t_l)$ lie in $T_{i_l}$ and also in another triangle, so they are on $\partial T_{i_l}$. Since $T_{i_l}$ is convex, their distance in $T_{i_l}$ is $t_l-t_{l-1}$, although $\sigma$ may leave $T_{i_l}$ in between. By~\eqref{eq:tri-comp} the $\bar d$-distance of their images is at most $t_l-t_{l-1}+\eps\kappa(T_{i_l})$ if $T_{i_l}$ is ordinary. It is at most $\frac32\eps$ if $T_{i_l}$ is special, which happens at most $n$ times. The first and the last interval contribute at most $25\eps$ each. With~\eqref{eq:excess} we get the right inequality in
\begin{equation}\label{eq:approx-bound}
-2\eps\le\bar d(\Theta(x),\Theta(y))-d(x,y)\le\bigl(50+\tfrac32n\bigr)\eps-2\pi\chi(S,\theta)\,\eps .
\end{equation}

\emph{Lower bound.} A $\bar d$-shortest path from $\Theta(x)$ to $\Theta(y)$ is a finite chain of segments, each contained in one triangle $\bar Y$ and, except for the first and the last, with endpoints on $\partial\bar Y$. By the $\CAT(0)$ inequality in $Y$, a segment with endpoints $\bar A,\bar B\in\partial\bar Y$ has length at least $d_Y(A,B)\ge d(A,B)$. The first and the last segment lie in triangles $\bar Y$ for which $Y$ has $d$-diameter at most $\eps$. This proves~\eqref{eq:approx-bound}.

\subsubsection*{Step 5. Perturbation of the angles}
The metric $d^0_\eps:=\Theta^*\bar d$ is a metric on $S$ itself, so no change of marking occurs. Let $V$ be the set of its cone points in $\Sreg$ with angle larger than $2\pi$. The vector $\gamma$ of the cone angles of $d_\eps^0$ at $P\cup V$ lies in $\bar\Delta$. Choose $\gamma^0$ in the open simplex $\Delta$, and for small $\eta>0$ let $d_{\eps,\eta}$ be the flat metric in the conformal class of $d_\eps^0$ relative to $P\cup V$ with angles $(1-\eta)\gamma+\eta\gamma^0\in\Delta$ and the same area. By Proposition~\ref{prop:flat} there are representatives with $d_{\eps,\eta}\to d^0_\eps$ uniformly as $\eta\to0$, and we can choose them such that the representative of $d_\eps^0$ is $d_\eps^0$ itself. Together with~\eqref{eq:approx-bound}, letting $\eps\to0$ and choosing $\eta$ small depending on $\eps$, we obtain the sequence $d_k$. This completes the proof of Proposition~\ref{prop:approx}.\qed

\subsection{Proof of Theorem~\ref{thm:A}}\label{sec:exist-proof}
\begin{proof}[Proof of Theorem~\ref{thm:A}(1)]
Let $h\in\Teich$ and $d\in\Met$, and let $d_k\to d$ be as in Proposition~\ref{prop:approx}. By Theorem~\ref{thm:poly} each $d_k$ has a realization $\vp_k$ with holonomy $(h,\tau_k)$. By Theorem~\ref{thm:compact}, with $h_m=h$, a subsequence converges, after translations, to a realization of $d$ in some $M(h,\tau)$. The constants in that theorem do not depend on the number of cone points of $d_k$. Uniqueness is Theorem~\ref{thm:unique}.
\end{proof}

For $h\in\Teich$ and $d\in\Met$ we write $[\tau_d(h)]$ for the class given by Theorem~\ref{thm:A}(1). The following theorem is the precise form of Theorem~\ref{thm:A}(2).

\begin{theorem}\label{thm:cont}
Let $h_m\to h$ in $\Teich$, in the normalization of Lemma~\ref{lem:gauge}, and let $d_m\to d$ uniformly on $S\times S$, with $d_m,d\in\Met$. Let $\vp_m$ be the realization of $d_m$ with holonomy $(h_m,\tau_m)$, normalized by $\vp_m(\hp)=0$ for a fixed lift $\hp$ of $p_1$, and let $\vp$ be the realization of $d$ with holonomy $(h,\tau)$ and $\vp(\hp)=0$. Then
\begin{enumerate}[label=(\arabic*)]
\item $\tau_m(\gamma)\to\tau(\gamma)$ for all $\gamma\in\Gamma$, so $[\tau_{d_m}(h_m)]\to[\tau_d(h)]$ in the bundle of the spaces $H^1_{\para}$;
\item $\vp_m\to\vp$ uniformly on compact subsets of the completed universal cover;
\item the support functions converge, $s_m\to s$, uniformly on compact subsets of $\hX$, and $s_m-s^a_{y_m,\tau_m}\to s-s^a_{y,\tau}$ uniformly on $S$, where $y_m\to y$ are the coordinates of $h_m\to h$ and $s^a$ is as in Lemma~\ref{lem:gauge}.
\end{enumerate}
\end{theorem}

\begin{proof}
By Theorem~\ref{thm:compact} every subsequence has a subsequence along which $\tau_m$ and $\vp_m$ converge to a cocycle and a realization of $d$ with holonomy $h$ that vanishes at $\hp$. By Theorem~\ref{thm:unique} two such limits differ by a vector $v_0$, which is zero because of the normalization. There is therefore only one limit, and (1) and (2) hold for the whole sequence. By Lemma~\ref{lem:sheets} the limit map $\pr$ in~\eqref{eq:pi-conv} is also determined.

(3) Let $\sigma_m=s^a_{y_m,\tau_m}$ and $\sigma=s^a_{y,\tau}$. By Lemma~\ref{lem:gauge}, $\sigma_m\to\sigma$ uniformly on compact subsets of $\hX$; near $\hq_j$, on all sheets, these functions are linear functions composed with $\dev_m=g_j^m\dev$, where $g_j^m\to\id$. The functions $u_m=s_m-\sigma_m$ and $u=s-\sigma$ are continuous functions on $S$. By~\eqref{eq:support},
\[
u_m\circ\pr_m=\langle\vp_m,\nu_m\rangle-\sigma_m\circ\tilde\pr_m .
\]
Compose with the homeomorphisms $\kappa_m$ of Theorem~\ref{thm:compact}. On a compact fundamental polygon for $\Nor$, with vertices at lifts of the points $p_j^*$, the right side converges uniformly to $\langle\vp,\nu\rangle-\sigma\circ\tilde\pr=u\circ\pr$, that is, $u_m\circ\pr_m\circ\kappa_m\to u\circ\pr$ uniformly on $\Nor$. Let $w_m\to w$ in $S$. Since $\pr_m\circ\kappa_m$ is surjective, $w_m=\pr_m(\kappa_m(\xi_m))$ for some $\xi_m\in\Nor$. For a subsequence $\xi_m\to\xi$, and $\pr(\xi)=w$ by~\eqref{eq:pi-conv}, so $u_m(w_m)\to u(\pr(\xi))=u(w)$. This proves that $u_m\to u$ uniformly on $S$, and $s_m=\sigma_m+u_m\to s$ uniformly on compact subsets of $\hX$.
\end{proof}
\space
\section{Smooth metrics of negative curvature}\label{sec:smooth}

\subsection{Regularity away from the particles}\label{sec:smooth-reg}
\begin{proposition}\label{prop:regular}
Let $\Sigma$ realize $d\in\Met$, and suppose that $d$ is smooth with curvature $K<0$ on an open set $O\subset\Sreg$. Then $\Sigma$ is smooth and strictly convex over $O$.
\end{proposition}

\begin{proof}
Work in a chart in which $\Sigma$ is the graph of a convex function $f$ on a disc, with slopes at most $1-\eps$, and let $G$ be the set-valued Gauss map. For a Borel set $E$ in this chart
\begin{equation}\label{eq:MA-measure}
-\int_EK\,dA_d=\Area_{\Hy^2}(G(E))=\int_{\partial f(E)}(1-|p|^2)^{-3/2}dp .
\end{equation}
For smooth $f$ this is the Gauss equation. In general, approximate $f$ by its mollifications $f_k$. The induced metrics converge uniformly by Lemma~\ref{lem:length}(3), their curvatures are non-positive, and the total curvatures are bounded by the area of the Gauss images, which is bounded since the slopes are at most $1-\eps$. It follows that the curvature measures converge weakly to that of $d$~\cite[Theorem~6, p.~240]{AZ67}; see also~\cite[Theorem~6.13]{Fil20}. The measures on the right side converge weakly, by the convergence of Monge--Amp\`ere measures~\cite[Proposition~2.4]{DF13}, and~\eqref{eq:MA-measure} follows.

On compact subsets, $K$ lies between two negative constants, and $dA_d$ is comparable with Lebesgue measure, so the Monge--Amp\`ere measure of $f$ lies between two positive multiples of Lebesgue measure. In dimension two this implies that $f$ is strictly convex, by a theorem of Aleksandrov, see~\cite[Lemma~2.3 and Remark~2.4]{Moo15}, and then $f$ is of class $C^{1,\alpha}$ by a theorem of Caffarelli~\cite{Caf90a,Caf91}; see~\cite[Theorem~2.14]{DF13}. Now~\eqref{eq:MA-measure} reads
\begin{equation}\label{eq:MA}
\det D^2f=-K(z)\,(1-|\nabla f|^2)^2,
\end{equation}
where $K(z)$ is the curvature of $d$ at the point of $\Sigma$ over $z$. This point is a Lipschitz function of $z$, so the right side is of class $C^\alpha$, and $f$ is of class $C^{2,\alpha}$~\cite{Caf90b},~\cite[Theorem~2.19]{DF13}. The induced metric is then of class $C^{1,\alpha}$. An isometry between Riemannian metrics of class $C^{k,\alpha}$, $k\ge1$, $0<\alpha<1$, is of class $C^{k+1,\alpha}$~\cite{CH70,Tay06}. The chart $z$ is therefore of class $C^{2,\alpha}$ with respect to the smooth structure in which $d$ is smooth, and the right side of~\eqref{eq:MA} is of class $C^{1,\alpha}$. By linear elliptic regularity $f$ is of class $C^{3,\alpha}$, and the argument can be iterated.
\end{proof}

\subsection{Behaviour at a particle}\label{sec:smooth-part}
\begin{proposition}\label{prop:particle}
Let $\Sigma$ realize $d\in\Met$ and suppose that $\alpha_j(d)=\theta_j$. Suppose that, near $p_j$ and away from $p_j$, $d$ is smooth with $-\Lambda\le K\le-\lambda<0$ and $|dK|\le C/r$, where $r=d(\cdot,p_j)$. Then the shape operator of $\Sigma$ is bounded and uniformly positive near $p_j$.
\end{proposition}

\begin{proof}
Let $\Sigma$ be the graph of $f$ over a disc $B_{R}\subset C_\theta$, $\theta=\theta_j$, with $f(0)=0$. By Lemma~\ref{lem:cone} we have $D_j=\{q_j\}$. The tangent cone is then the horizontal cone, the slopes of $f$ tend to $0$ at $0$, and after decreasing $R$ we have $\lambda_1\le\det D^2f\le\Lambda_1$ on $B_R\setminus\{0\}$ with positive constants $\lambda_1,\Lambda_1$, by~\eqref{eq:MA}. For $E\subset B_R$ let $\partial f(E)\subset C_\theta$ be the set of slopes of support normals over $E$. The set $\partial f(\{0\})=\{0\}$ has area zero, so $\lambda_1\Leb^2(E)\le\Leb^2(\partial f(E))\le\Lambda_1\Leb^2(E)$, where we use that almost every slope occurs at only one point, as we show now. Let $l_p$ be the function from~\eqref{eq:supp-part}. If $p$ is a subgradient of $f$ at $z_0$, then
\begin{equation}\label{eq:lp-support}
f(z)\ge f(z_0)+l_p(z)-l_p(z_0)\qquad(z\in B_R).
\end{equation}
Indeed, by Lemma~\ref{lem:conv-cone}(3) the angle between $z_0$ and $p$ is at most $\pi/2$ for the lift of $z_0$ at which $p$ is given. The lift $\tilde z$ of $z$ with $l_p(z)=p\cdot\tilde z$ is at angle at most $\theta/2$ from $p$, hence at angle less than $\pi$ from $z_0$, and $f(z)\ge f(z_0)+p\cdot(\tilde z-z_0)$. For $z=z_0$ this shows $l_p(z_0)=p\cdot z_0$. If $p$ is a subgradient at two points $z_0,z_1$, then~\eqref{eq:lp-support} for $z_0$ and for $z_1$ gives $f(z_1)-f(z_0)=l_p(z_1)-l_p(z_0)$. Take the lifts of $z_0,z_1$ at angle at most $\theta/2$ from $p$. On the segment between them $f$ is convex, bounded below by the affine function $f(z_0)+p\cdot(\cdot-z_0)$, and equal to it at both ends. It is therefore affine there, and by strict convexity $z_0=z_1$.

\emph{Claim 1. If $f\le c_0$ on $\partial B_\varrho$, then $c_0\ge\frac12\sqrt{\lambda_1}\,\varrho^2$.} Otherwise there are $\lambda'<\lambda_1$ and $c>0$ such that $u(z)=\frac12\sqrt{\lambda'}|z|^2-c$ satisfies $u>f$ on $\partial B_\varrho$, while $u(0)<f(0)$. Let $O$ be the component of $\{f>u\}$ in $B_\varrho$ that contains $0$; its closure lies in $B_\varrho$. Let $p$ be a subgradient of $f$ at $z_0\in O$, and let $l$ be the right side of~\eqref{eq:lp-support}. Then $l(z_0)=f(z_0)>u(z_0)$ and $l\le f=u$ on $\partial O$, so $l-u$ has a maximum over $\bar O$ at a point $z_1\in O$. The function $l_p$ has a convex kink on the ray opposite to $p$, where $l-u$ has no local maximum, since $u$ is smooth. If $z_1=0$, then $p=0$ and $p=\nabla u(0)$. Otherwise $l$ is smooth at $z_1$ and $p=\nabla u(z_1)$. This shows that $\partial f(O)\subset\nabla u(O)$, and $\lambda_1\Leb^2(O)\le\lambda'\Leb^2(O)$, a contradiction.

\emph{Claim 2. We have $\min_{\partial B_\varrho}f\le\frac12\sqrt{\Lambda_1}\,\varrho^2$.} Otherwise there are $\Lambda'>\Lambda_1$ and $c>0$ such that $u(z)=\frac12\sqrt{\Lambda'}|z|^2+c$ satisfies $u<f$ on $\partial B_\varrho$, while $u(0)>f(0)$. Let $O$ be the component of $\{f<u\}$ that contains $0$. Let $z_1\in O$, $p=\nabla u(z_1)$ and $l(z)=u(z_1)+l_p(z)-l_p(z_1)$. Since $l_p(z)\le|p||z|$, we have $l\le u$. This gives $f-l\ge0$ on $\partial O$, while $f(z_1)-l(z_1)<0$, so $f-l$ has a minimum over $\bar O$ at a point $z_2\in O$. The slope $p$ is then a subgradient of $f$ at $z_2$, where for $z_2=0$ this means that $p\in\partial f(\{0\})=\{0\}$. It follows that $\nabla u(O)\subset\partial f(O)$ and $\Lambda'\Leb^2(O)\le\Lambda_1\Leb^2(O)$, a contradiction.

\emph{Conclusion.} Let $m(r)=\min_{\partial B_r}f$. By Lemma~\ref{lem:conv-cone}(2), $f\le m(r)$ on the disc of radius $r\cos(\theta/2)$. Claim~1 gives $m(r)\ge\frac12\sqrt{\lambda_1}\cos^2(\theta/2)\,r^2$. The same lemma with $r/\cos(\theta/2)$ in place of $r$, and Claim~2, give $\max_{\partial B_r}f\le m(r/\cos(\theta/2))\le Cr^2$. Thus $f/r^2$ lies between two positive constants. The functions $f_\varrho(z)=\varrho^{-2}f(\varrho z)$ on $\{\frac14\le|z|\le4\}$, $\varrho$ small, are bounded, have bounded slopes by Lemma~\ref{lem:conv-cone}(3), and satisfy
\[
\det D^2f_\varrho(z)=-K(\varrho z)\bigl(1-\varrho^2|\nabla f_\varrho|^2\bigr)^2 .
\]
By the assumption on $dK$ the functions $K(\varrho\,\cdot)$ are uniformly Lipschitz there. Limits of the $f_\varrho$ are strictly convex off $0$ by the theorem of Aleksandrov, so the strict convexity is uniform, and the regularity theorems used in the proof of Proposition~\ref{prop:regular} give uniform $C^{2,\alpha}$ bounds for $f_\varrho$ on $\{\frac12\le|z|\le2\}$. Together with the lower bound for the determinant we get constants with $0<c\le D^2f\le C$ near $0$. Since the slopes are small, the same holds for the shape operator.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:D}]
This is the combination of Propositions~\ref{prop:regular} and~\ref{prop:particle}.
\end{proof}

If $\alpha_j(d)>\theta_j$, then $\Sigma$ has at $p_j$ the tangent cone $\{t=|z|g(\alpha)\}$ with $g>0$, and it is not orthogonal to $L_j$.

\subsection{Constant curvature and equal angles}\label{sec:smooth-const}
Let $d\in\Met$ have constant curvature $K<0$ on $\Sreg$ and $\alpha_j(d)=\theta_j$ for all $j$. In this case Theorem~\ref{thm:A}(1) follows from published results. The metric $h'=|K|d$ is hyperbolic with the same cone angles as $h$. By a theorem of Toulisse~\cite[Theorem~1.3]{Tou16} there is a unique minimal Lagrangian diffeomorphism $\mathsf m\colon(S,h)\to(S,h')$ isotopic to the identity relative to $P$. By~\cite[Proposition~6.3]{Tou16} and~\cite[Proposition~2.12]{CS20}, a map $\mathsf m$ is minimal Lagrangian if and only if $\mathsf m^*h'=h(b\cdot,b\cdot)$ for a self-adjoint Codazzi operator $b$ of $(S,h)$ with positive eigenvalues and $\det b=1$, and the eigenvalues of $b$ tend to $1$ at the cone points. In particular $b$ is bounded and uniformly positive. The pair $(h,|K|^{-1/2}b)$ therefore satisfies the assumptions of~\cite[Theorem~D]{BS16}, and it determines a Cauchy surface orthogonal to the particles with induced metric $|K|^{-1}h(b\cdot,b\cdot)=\mathsf m^*d$. Conversely, a Cauchy surface that realizes $d$, is orthogonal to the particles, and has a bounded and uniformly positive shape operator gives such an operator $b$, by the characterization in~\cite[Proposition~6.3]{Tou16}, and is therefore unique. By Proposition~\ref{prop:particle} every future-convex Cauchy surface that realizes $d$ has these properties.
\space
\section{Total mean curvature and its first variation}\label{sec:var}

For $d\in\Met$ and $h\in\Teich$ let $\Sigma_d(h)$ be the Cauchy surface of Theorem~\ref{thm:A}(1), let $s$ be its support function, and put
\begin{equation}\label{eq:Ld}
L_d(h):=\int_{\Sreg}\tr A_s .
\end{equation}
This is the total mean curvature of the surface. We say that $(d_+,d_-)$ is \emph{realized with holonomy $(h,[\tau])$} if $d_+$ is realized by a future-convex surface of $M^+(h,\tau)$ and $d_-$ by a past-convex surface of $M^-(h,\tau)$. The isometry $-\id$ of $\R^{2,1}$ conjugates $\rho_\tau$ to $\rho_{-\tau}$, exchanges future and past, and preserves the orientation of surfaces given by their future normals. It follows that $d_-$ is realized by a past-convex surface of $M^-(h,\tau)$ if and only if it is realized by a future-convex surface of $M(h,-\tau)$, which gives
\begin{equation}\label{eq:pair}
(d_+,d_-)\text{ is realized with holonomy }(h,[\tau])\iff[\tau_{d_+}(h)]=[\tau]=-[\tau_{d_-}(h)].
\end{equation}

\subsection{Quadratic differentials and paths of cone-metrics}\label{sec:var-path}
For $h\in\Teich$ let $\mathcal Q_h$ be the space of symmetric $2$-tensors $b=\mathrm{Re}\,\mathsf q$, where $\mathsf q$ is a holomorphic quadratic differential on $\Sreg$ with at most simple poles at $P$. It has dimension $6g-6+2n$. The tensors $b\in\mathcal Q_h$ are traceless and satisfy the Codazzi equation, so $\Div b=0$. We write $b=h(B\cdot,\cdot)$ and $|b|^2=\tr B^2$, and we use the norm $\|b\|^2=\int_S|b|^2dA_h$. We recall some facts from~\cite{BS16}. Since $\theta_j<\pi$, $b$ is bounded and extends continuously to $p_j$~\cite[Proposition~4.4]{BS16}, with the value $0$; indeed $|b|=O(|z|^{1-\theta_j/\pi})$ in a conformal coordinate $z$ at $p_j$. Locally, also near $p_j$, $b=\Hess u-uh$ for a Lipschitz function $u$~\cite[Proposition~4.12]{BS16}. Consequently there is an equivariant locally Lipschitz function $s_b$ on $\hX$ with $A_{s_b}=b$ and data $(h,\tau)$ for a parabolic cocycle $\tau$. The map from $\mathcal Q_h$ to $H^1_{\para}$ that sends $b$ to $[\tau]$ is an isomorphism: it is injective by the uniqueness in~\cite[Proposition~4.8]{BS16}, and the dimensions agree. For $[\tau]\in H^1_{\para}$ let $b_\tau\in\mathcal Q_h$ be its preimage.

\begin{lemma}\label{lem:path}
Let $b\in\mathcal Q_h$. There is a family $h_t$, $|t|$ small, of hyperbolic metrics on $\Sreg$ with cone angles $\theta_j$ at $p_j$, smooth on $\Sreg$ and real analytic in $t$, such that $h_0=h$ and
\begin{equation}\label{eq:path}
h'(0)=b,\qquad h''(0)=\bigl(\tfrac14|b|^2+2\gamma_b\bigr)h,\qquad\gamma_b:=\tfrac14(2-\Delta)^{-1}|b|^2 .
\end{equation}
Every tangent vector of $\Teich$ at $h$ is represented by $h'(0)=b$ for exactly one $b\in\mathcal Q_h$. The function $\gamma_b$ is continuous on $S$, and $0<\gamma_b\le\frac18\sup|b|^2$ if $b\ne0$.
\end{lemma}

\begin{proof}
Put $C_t=\id+\frac t2B$ and $g_t=h(C_t\cdot,C_t\cdot)$. Since $B$ is traceless and symmetric, $B^2=\frac12|b|^2\id$, so
\[
g_t=h+tb+\tfrac{t^2}8|b|^2h,\qquad J_t:=\det C_t=1-\tfrac{t^2}8|b|^2 .
\]
As $C_t$ is a Codazzi operator, the curvature of $g_t$ is $-1/J_t$. We look for bounded $u_t$ such that $h_t=e^{2u_t}g_t$ has curvature $-1$, that is, $\Delta_{g_t}u=e^{2u}-J_t^{-1}$, or
\begin{equation}\label{eq:conformal}
\Div_h(M_t\nabla u)=J_te^{2u}-1,\qquad M_t:=J_tC_t^{-2},
\end{equation}
where $M_t$ is bounded, measurable and analytic in $t$ as a map to $L^\infty$, and $M_0=\id$. Let $g_0$ be a smooth metric on $S$ in the conformal class of $h$, and write $h=\varrho_hg_0$. Then $\varrho_h\in L^\kappa$ for some $\kappa>1$, since $\varrho_h$ grows like $|z|^{2(\theta_j/2\pi-1)}$ at $p_j$ in a conformal coordinate $z$. The operator on the left of~\eqref{eq:conformal} is conformally invariant, so with respect to $g_0$ the equation is
\[
\Div_{g_0}(M_t\nabla u)=\varrho_h(J_te^{2u}-1).
\]
Choose $\wp>2$ so close to $2$ that $L^\kappa(S)\subset W^{-1,\wp}(S)$; this is possible because $W^{1,\wp'}\subset L^{\mathsf r}$ with $\mathsf r=2\wp/(\wp-2)\to\infty$ as $\wp\to2$, where $\wp'$ is the conjugate exponent. Since $W^{1,\wp}(S)\subset C^0(S)$, the difference of the two sides defines an analytic map from a neighbourhood of $(0,0)$ in $\R\times W^{1,\wp}(S)$ to $W^{-1,\wp}(S)$. Its derivative with respect to $u$ at $(0,0)$ is $u\mapsto\Delta_{g_0}u-2\varrho_hu$. This is a compact perturbation of the isomorphism $\Delta_{g_0}-1\colon W^{1,\wp}\to W^{-1,\wp}$, and it is injective, as we see by multiplication with $u$ and integration. It is therefore an isomorphism, and by the implicit function theorem there is a unique small solution $u_t\in W^{1,\wp}(S)$, analytic in $t$, with $u_0=0$. By interior elliptic regularity it is smooth on $\Sreg$ and analytic in $t$ there in the $C^k$ topologies. Differentiation of~\eqref{eq:conformal} at $t=0$ gives $u'=0$, and then $\Delta u''=2u''-\frac14|b|^2$, that is, $u''=\gamma_b$, which gives~\eqref{eq:path}.

Since $B\to0$ at $p_j$ and $u_t$ is continuous, near $p_j$ the metric $h_t$ is bi-Lipschitz to $h$, and its ratio to the constant multiple $e^{2u_t(p_j)}h$ tends to $1$ at $p_j$. In particular a punctured neighbourhood of $p_j$ is, with the conformal structure of $h_t$, a punctured disc, since a bi-Lipschitz map is quasiconformal, and it has finite diameter. An isolated singularity of a hyperbolic metric is a cone point or a cusp~\cite{Nit57,Hei62}, and the finite diameter excludes a cusp. The angle of $h_t$ at the cone point $p_j$ is read off from the tangent cone, which is that of $h$, and $h_t$ represents an element of $\Teich$. By~\cite[Proposition~5.2 and Theorem~F]{BS16} the derivative at $h$ of the holonomy in the direction given by $b$ is, up to an isomorphism, the class $\delta(Jb)$ of $Jb\in\mathcal Q_h$, where $J$ is the complex structure. This derivative vanishes only for $b=0$, and the last statement on tangent vectors follows by counting dimensions.

By the maximum principle, $0\le\gamma_b\le\frac14\cdot\frac12\sup|b|^2$, and $\gamma_b>0$ on $\Sreg$ if $b\ne0$. Near $p_j$ let $z$ be a conformal coordinate and $v=4\gamma_b$, so $-\Delta_0v+2\varrho_hv\ge0$ weakly in a disc $\{|z|<r\}$, where $\Delta_0$ is the Euclidean Laplacian. Let $\zeta$ solve $-\Delta_0\zeta=2\varrho_h$ in this disc with $\zeta=0$ on the boundary. Since $\varrho_h\in L^\kappa$, $0\le\zeta\le\frac12$ if $r$ is small. Let $m>0$ be the minimum of $v$ on $\{|z|=r\}$. Then $w=m(1-\zeta)$ satisfies $-\Delta_0w+2\varrho_hw=-2\varrho_hm\zeta\le0$. By the weak maximum principle $v\ge w\ge m/2$ in the disc, and in particular $\gamma_b(p_j)>0$.
\end{proof}

\subsection{Pairings}\label{sec:var-pairing}
For a symmetric tensor $k$ and a measure $A$ with values in symmetric tensors put
\begin{equation}\label{eq:T}
T(k,A):=\frac12\int_{\Sreg}\bigl(\tr k\,\tr A-\langle k,A\rangle\bigr),
\end{equation}
whenever the integral converges. We use cutoff functions $\chi_\eps$ on $(S,h)$ that vanish near $P$, are equal to $1$ outside the $2\eps$-balls about $P$, and satisfy $|\nabla\chi_\eps|\le1/\eps$. The area of these balls is $O(\eps^2)$.

\begin{lemma}\label{lem:pairing}
Let $s$ be equivariant with data $(h,\tau)$, locally Lipschitz on $\hX$, with $A_s\ge0$, and let $s^a$ be a function as in Lemma~\ref{lem:gauge} with the same data. Then
\begin{align}
\int_{\Sreg}\tr A_s&=\int_{\Sreg}\tr A_{s^a}+2\int_S(s^a-s)\,dA_h<\infty,\label{eq:L-formula}\\
T(b,A_s)&=-\frac12\int_S\langle b,b_\tau\rangle\,dA_h\qquad(b\in\mathcal Q_h).\label{eq:pairing}
\end{align}
If $k$ is a symmetric tensor with compact support in $\Sreg$ that is the derivative of a smooth path of hyperbolic metrics on a neighbourhood of its support, then $T(k,A_s)=T(k,A_{s^a})$.
\end{lemma}

\begin{proof}
The function $f=s-s^a$ is a Lipschitz function on $S$, and $A_s-A_{s^a}=\Hess f-fh$. We have $\int\chi_\eps\Delta f=-\int\langle\nabla\chi_\eps,\nabla f\rangle=O(\eps^{-1}\eps^2)$. Since $\tr A_s\ge0$, monotone convergence gives~\eqref{eq:L-formula}, and $A_s$ is a finite measure on $\Sreg$.

For~\eqref{eq:pairing}, let $f_1=s-s_{b_\tau}+\langle v,\dev\cdot\rangle$ with $v$ chosen such that $f_1$ is $\Gamma$-invariant. It is a Lipschitz function on $S$ and $A_s=b_\tau+\Hess f_1-f_1h$. As $\tr b=0$, $T(b,A_s)=-\frac12\int\langle b,A_s\rangle$, and $\int\chi_\eps\langle b,\Hess f_1\rangle=-\int b(\nabla\chi_\eps,\nabla f_1)dA_h=O(\eps)$ because $\Div b=0$ and $b$ is bounded. Equation~\eqref{eq:pairing} follows.

For the last statement, the derivative of the curvature in the direction $k$ is
\[
DK(k)=\tfrac12\bigl(\Div\Div k-\Delta\tr k+\tr k\bigr)
\]
at a hyperbolic metric, and it vanishes for $k$ as in the statement. By integration by parts, $T(k,\Hess f-fh)=\frac12\int(\tr k\,\Delta f-f\tr k-\langle k,\Hess f\rangle)=-\int f\,DK(k)=0$.
\end{proof}

The bilinear form
\begin{equation}\label{eq:P}
\mathsf P(h;b,[\tau]):=-\frac12\int_S\langle b,b_\tau\rangle\,dA_h
\end{equation}
is non-degenerate in $[\tau]$, since $\mathsf P(h;b_\tau,[\tau])=-\frac12\|b_\tau\|^2$.

\subsection{Polyhedral metrics and the dual graph}\label{sec:var-graph}
Let $d$ be a strict polyhedral metric with cone points $P\cup V$, realized over $h$ by $\vp$ with support function $s$. By Theorem~\ref{thm:poly} and Lemma~\ref{lem:poly}, $s$ is polyhedral, with cells $C_a$, one for each point of $P\cup V$ modulo $\Gamma$, and $q_j$ is an interior point of the cell of $p_j$. Let $\mathsf G\subset\Sreg$ be the graph formed by the boundaries of the cells. Across an edge $e$ of $\mathsf G$ between cells $C_a$ and $C_{a'}$ the gradient of the homogeneous extension of $s$ jumps by $z_a-z_{a'}$. This vector is orthogonal to the edge, and its norm $w_e$ is, by Lemma~\ref{lem:contact}, the $d$-length of the dual edge $[a,a']$ of the surface. This gives
\begin{equation}\label{eq:A-poly}
A_s=\sum_ew_e\,N_e\otimes N_e\,dl_e,\qquad L_d(h)=\sum_ew_e\ell_e,
\end{equation}
where $N_e$ is the unit normal, $dl_e$ the length measure and $\ell_e$ the length of $e$ in $h$.

Let $\mathsf T$ be a geodesic triangulation of $(S,d)$ with vertex set $P\cup V$ that refines the faces of the surface. Faces are convex polygons by Lemma~\ref{lem:contact}, and all their vertices are extreme points, since every cell has interior points. Let $\mathsf G_{\mathsf T}$ be the trivalent graph dual to $\mathsf T$. Its nodes $x$ correspond to the triangles of $\mathsf T$, and in the developed picture the node is the normal $n_x\in\Hy^2$ of the triangle. Its edges correspond to the edges of $\mathsf T$. An edge that corresponds to a diagonal of a face has length zero. We call it \emph{collapsed}, and the other edges, which are the edges of $\mathsf G$, \emph{visible}. The collapsed edges that belong to one face form a tree, the dual tree of the triangulation of a convex polygon.

We now move the holonomy and the surface. Let $h_t$ be a family of hyperbolic metrics as in Lemma~\ref{lem:path}, or a smooth path in the normalization of Lemma~\ref{lem:gauge}, or the constant path. Consider a $C^1$ path of data $(\tau_t,z(t))$ for $h_t$ as in Section~\ref{sec:exist-poly}, starting at the data of $\vp$, for which the lengths $w_e$ of all edges of $\mathsf T$ are constant, at least to first order at $t=0$. The surface $\Sigma^{\mathsf T}(t)$ with these vertices and with the faces given by $\mathsf T$ need not be convex. For a node $x$ let $n_x(t)$ be the normal of the corresponding triangle, let $x(t)\in\Sreg$ be the point with $\dev_tx(t)=n_x(t)$, and let $V_x$ be its velocity at $t=0$. Let $E_e(t)$ be the edge vector of an edge $e$, and at a node $x$ of $e$ let $U_e=n_x\times E_e/|E_e|$, a unit vector tangent to $\Hy^2$ at $n_x$, with the sign chosen such that $U_e$ points, in a fixed direction, along the edge of $\mathsf G_{\mathsf T}$ that corresponds to $e$. This makes sense also for collapsed edges. Let $\ell_e(t)$ be the signed length of this edge of $\mathsf G_{\mathsf T}$, so that $\ell_e(0)\ge0$, with equality for collapsed edges. Integrals over $e$ at time $t$ are signed accordingly. For a visible edge $e$ let $V$ be the variation field of the geodesic segments $e(t)$ at $t=0$, let $\sigma$ be the arc length on $e$, let $U^\perp$ be the unit normal field, and let $U'$ be the covariant derivative, with respect to $h$ and in the direction $V$, of the unit tangent vectors. For a collapsed edge, $U'$ is defined in the same way at both ends. Let $b=h'(0)$. In parts~(a) and~(b) of the next lemma we assume that $b$ is a traceless Codazzi tensor; parts~(c) and~(d) hold for every path $h_t$ as above. Put
\begin{equation}\label{eq:edge-def}
\alpha=\tfrac12b(U,U),\qquad\beta=\tfrac12b(U,U^\perp),\qquad\eta=\langle V,U^\perp\rangle,\qquad\kappa=\frac{d\eta}{d\sigma},\qquad\chi=\kappa+\beta .
\end{equation}

\begin{lemma}\label{lem:edge}
\begin{enumerate}[label=(\alph*)]
\item On visible edges $\langle U',U\rangle=-\alpha$ and $\langle U',U^\perp\rangle=\kappa$. On collapsed edges $\langle U',U\rangle=-\alpha$.
\item On visible edges $d\chi/d\sigma=\eta$.
\item On a collapsed edge with ends $x,x'$ we have $V_{x'}-V_x=\ell_e'(0)U_e$, and $U_e'$ has the same value at both ends.
\item At every node $x$, $\sum_{e\ni x}w_eU_e=0$ and $\sum_{e\ni x}w_eU_e'=0$, where the vectors $U_e$ are taken to point away from $x$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Differentiating $h_t(U_t,U_t)=1$ gives $b(U,U)+2\langle U',U\rangle=0$. Let $e(t)$ be parametrized by $\sigma\mapsto c_t(\sigma)$ proportionally to arc length. Since $\nabla_V\partial_\sigma c=\nabla_UV$, the component of $U'$ along $U^\perp$ is $\langle\nabla_UV,U^\perp\rangle=\kappa$, as $U^\perp$ is parallel along $e$.

(b) The derivative of the Levi-Civita connection of $h_t$ at $t=0$ is the tensor $\Xi$ with
\[
2\langle\Xi(Y,Z),W\rangle=(\nabla_Yb)(Z,W)+(\nabla_Zb)(Y,W)-(\nabla_Wb)(Y,Z)=(\nabla_Yb)(Z,W),
\]
by the Codazzi equation. Differentiating the geodesic equation of $c_t$, we get $\nabla_U\nabla_UV+R(V,U)U+\Xi(U,U)=0$ up to a multiple of $U$. The normal component is $\eta''-\eta+\frac12(\nabla_Ub)(U,U^\perp)=0$, because the curvature is $-1$. Since $\beta'=\frac12(\nabla_Ub)(U,U^\perp)$, this says $\kappa'+\beta'=\eta$.

(c) At $t=0$ both ends are the same point, and $x'(t)$ is obtained from $x(t)$ by moving the distance $\ell_e(t)$ along the geodesic with direction $U_e(t)$. This gives the first statement. The vectors $U_e(t)$ at the two ends are tangent to one geodesic, so their derivatives differ by $\ell_e'(0)\nabla_UU=0$.

(d) The edge vectors of a triangle, oriented as its boundary, have sum zero, and $w_e=|E_e(t)|$. So $\sum w_eU_e=\pm n_x\times\sum E_e=0$ for all $t$, and since the $w_e$ are constant to first order, differentiation gives the second equation.
\end{proof}

\begin{lemma}[Infinitesimal rigidity]\label{lem:rigid}
Let $h_t=h$ be constant, and suppose that a first-order deformation of $(\tau,z)$ preserves the lengths of all edges of $\mathsf T$ to first order. Then it is trivial, that is, induced by a translation.
\end{lemma}

\begin{proof}
Here $b=0$, so $\alpha=\beta=0$. Pair the second equation in Lemma~\ref{lem:edge}(d) with $V_x$ and sum over all nodes. Each edge contributes $\mp w_e$ times the difference of $\langle U',V\rangle$ at its ends, so $\sum_ew_e[\langle U',V\rangle]_e=0$. For a collapsed edge the bracket is $\ell'_e\langle U_e',U_e\rangle=0$. For a visible edge $\langle U',V\rangle=\kappa\eta$, and since $\kappa'=\eta$ the bracket is $\int_e(\kappa^2+\eta^2)d\sigma$. It follows that $\eta=0$ on all visible edges, that is, $V_x$ is parallel to every visible edge at $x$. The three directions $U_e$ at a node are pairwise linearly independent, since the edges of a triangle are. In the tree of collapsed edges of a face, or if there are none, every leaf has two visible edges, so $V_x=0$ there. If a node $x$ is joined to a node with $V=0$ by a collapsed edge, then $V_x$ is parallel to this edge as well by Lemma~\ref{lem:edge}(c). Removing the leaves of the tree one after the other, we see that every node has two edges to which $V_x$ is parallel, so $V=0$ at all nodes. In other words, the normals of all triangles are constant to first order. A visible edge is dual to an edge of the surface that is orthogonal to two different normals, so the direction of the latter is constant to first order, and so is its edge vector, since its length is constant. A diagonal of a face is a sum of sides of the face, so its edge vector is constant as well. All $z_a$ thus move with the same velocity $c$, and from $z_{\gamma a}=\rho(\gamma)z_a+\tau(\gamma)$ we get $\tau'(\gamma)=(I-\rho(\gamma))c$.
\end{proof}

\begin{lemma}\label{lem:C1}
For strict polyhedral $d$, the class $[\tau_d(h)]$ and, after normalization by a translation, the vertices $z$ of the surface depend on $h$ in a $C^1$ manner.
\end{lemma}

\begin{proof}
Fix $h_0$ and the realization $\vp$ of $d$ over $h_0$. By Lemma~\ref{lem:poly}(2) the data $(y,\tau,z)$, where $y$ are the coordinates of Lemma~\ref{lem:gauge}, form a neighbourhood $\mathcal U$ of the data of $\vp$ in the space of all convex polyhedral surfaces with vertices labelled by $P\cup V$, over varying $h$. Here we normalize $z$ at one vertex to divide by translations. By Lemma~\ref{lem:poly}(1) and Theorem~\ref{thm:unique} an element of $\mathcal U$ over $y$ with induced metric $d$ is the realization of $d$. Let $\hat I\colon\mathcal U\to\Dcal$ be the induced metric. The faces of nearby surfaces are obtained from those of $\vp$ by subdivision into convex polygons. This makes $\mathcal U$ the union of finitely many closed sets $\mathcal U_{\mathsf T}$, one for each triangulation $\mathsf T$ that refines the faces of $\vp$, where $\mathcal U_{\mathsf T}$ consists of the surfaces whose faces are unions of triangles of $\mathsf T$. The lengths of the edges of one triangulation are coordinates of $\Dcal$ near $d$. If two triangulations refine the faces of $\vp$, then they are related by a sequence of flips of diagonals in strictly convex quadrilaterals, so the change of coordinates is real analytic near $d$. In these coordinates, $\hat I$ coincides on $\mathcal U_{\mathsf T}$ with the map $\hat I_{\mathsf T}$ that sends $(y,\tau,z)$ to the flat metric with edge lengths $|z_a-z_{a'}|$ on the edges of $\mathsf T$. This map is real analytic on $\mathcal U$. At a point of $\mathcal U_{\mathsf T}\cap\mathcal U_{\mathsf T'}$ the differentials of $\hat I_{\mathsf T}$ and $\hat I_{\mathsf T'}$ agree: the two triangulations differ only inside planar faces, and moving a vertex orthogonally to the plane of a face changes the lengths of all its edges and diagonals only to second order, while motions within the plane change both descriptions of the metric of the face in the same way; compare~\cite[Lemma~2.14]{FP25}. Since there are finitely many closed sets $\mathcal U_{\mathsf T}$, $\hat I$ is differentiable at every point, and it is of class $C^1$.

For fixed $y$, source and target have the dimension $6g-6+3n+3|V|$ by Section~\ref{sec:exist-poly} and Proposition~\ref{prop:flat}. By Lemma~\ref{lem:rigid}, the differential of $\hat I$ at $\vp$ with respect to $(\tau,z)$ is injective, hence an isomorphism. By the implicit function theorem there is a $C^1$ family of elements of $\mathcal U$ over $y$ near $h_0$ with induced metric $d$, and this family gives the realizations of $d$.
\end{proof}

\begin{proposition}\label{prop:first}
Let $d$ be strict polyhedral and let $h_t$ be a smooth path of metrics in $\Teich$ as above. Then $L_d(h_t)$ is differentiable, and
\begin{equation}\label{eq:first}
\frac d{dt}L_d(h_t)=\frac12\sum_ew_e\int_eh_t'(U,U)\,d\sigma=T(h_t',A_{s_t}),
\end{equation}
where the sum is over the edges of the dual graph of the realization over $h_t$.
\end{proposition}

\begin{proof}
It suffices to consider $t=0$. For each triangulation $\mathsf T$ that refines the faces at $t=0$, let $p_{\mathsf T}(t)$ be the $C^1$ path of data over $h_t$ with $\hat I_{\mathsf T}(p_{\mathsf T}(t))=d$, which exists by the proof of Lemma~\ref{lem:C1}, and let $L_{\mathsf T}(t)=\sum_ew_e\ell_e(t)$ with signed lengths. By the proof of Lemma~\ref{lem:C1}, for each $t$ there is a $\mathsf T$ with $L_d(h_t)=L_{\mathsf T}(t)$. The first variation of the signed length is
\[
\ell_e'(t)=\frac12\int_eh_t'(U,U)\,d\sigma+[\langle V,U\rangle]_e ,
\]
where the bracket is the difference of the values at the two ends; for a collapsed edge the integral vanishes and the formula is Lemma~\ref{lem:edge}(c). We multiply by $w_e$ and sum. By the first equation of Lemma~\ref{lem:edge}(d) the brackets cancel at every node, collapsed edges included, and $L'_{\mathsf T}(0)$ is given by the first expression in~\eqref{eq:first}. As this expression does not depend on $\mathsf T$, $L_d(h_t)$ is differentiable at $t=0$ with this derivative. No term at the cone points occurs, since the edges stay away from $P$. The second expression in~\eqref{eq:first} follows from~\eqref{eq:A-poly}, since $\tr k-k(N_e,N_e)=k(U,U)$.
\end{proof}

\subsection{Critical points}\label{sec:var-crit}
\begin{proposition}\label{prop:dL}
\begin{enumerate}[label=(\arabic*)]
\item For strict polyhedral $d$ the function $L_d$ on $\Teich$ is of class $C^2$.
\item For every $d\in\Met$ the function $L_d$ is of class $C^1$, and its derivative at $h$ in the direction represented by $b\in\mathcal Q_h$ is
\begin{equation}\label{eq:dL}
dL_d(b)=\mathsf P(h;b,[\tau_d(h)]).
\end{equation}
\item If $d_m\to d$ uniformly, with $d_m$ strict polyhedral and $d\in\Met$, then $L_{d_m}\to L_d$ and $dL_{d_m}\to dL_d$ uniformly on compact subsets of $\Teich$.
\end{enumerate}
\end{proposition}

\begin{proof}
Let $d$ be strict polyhedral. For the path of Lemma~\ref{lem:path}, Proposition~\ref{prop:first} and~\eqref{eq:pairing} give~\eqref{eq:dL}. In the coordinates $y$ of Lemma~\ref{lem:gauge}, the tensors $\partial_ih_y$ have compact support in $\Sreg$. By Proposition~\ref{prop:first} and the last statement of Lemma~\ref{lem:pairing},
\begin{equation}\label{eq:dL-coord}
\partial_iL_d(h_y)=T(\partial_ih_y,A_{s^a_{y,\tau(y)}}),
\end{equation}
where $\tau(y)$ represents $[\tau_d(h_y)]$. The right side is an integral over a fixed compact subset of $\Sreg$ and depends smoothly on $(y,\tau)$. By Lemma~\ref{lem:C1} we can choose $\tau(y)$ of class $C^1$. This proves~(1).

Now let $d\in\Met$ and let $d_m\to d$ be strict polyhedral, which exist by Proposition~\ref{prop:approx}. Let $h_m\to h$. By~\eqref{eq:L-formula} and Theorem~\ref{thm:cont}, $L_{d_m}(h_m)\to L_d(h)$. By~\eqref{eq:dL-coord} and Theorem~\ref{thm:cont}(1), the partial derivatives of $L_{d_m}$ at $h_m$ converge to $T(\partial_ih_y,A_{s^a_{y,\tau_d(h)}})$ at $h$, which depends continuously on $h$, again by Theorem~\ref{thm:cont}. Since the sequence $h_m\to h$ was arbitrary, both convergences are uniform on compact sets, $L_d$ is of class $C^1$, and its derivative is the limit. The function on the right side of~\eqref{eq:dL-coord} at given $(h,\tau)$ is the linear functional on the tangent space that is $\mathsf P(h;\cdot,[\tau])$ on the vectors represented by $\mathcal Q_h$: for $[\tau]$ of the form $[\tau_{d'}(h)]$ with $d'$ strict polyhedral this has been shown, and the classes $[\tau_{d_m}(h)]$ converge to $[\tau_d(h)]$. This proves~(2) and~(3).
\end{proof}

\begin{corollary}\label{cor:critical}
Let $d_+,d_-\in\Met$ and $F=L_{d_+}+L_{d_-}$. Then $h$ is a critical point of $F$ if and only if $[\tau_{d_+}(h)]+[\tau_{d_-}(h)]=0$, that is, if and only if $(d_+,d_-)$ is realized with holonomy $(h,[\tau])$ for some $[\tau]$. In this case $[\tau]=[\tau_{d_+}(h)]$.
\end{corollary}

\begin{proof}
By~\eqref{eq:dL} the derivative of $F$ is $\mathsf P(h;\cdot,[\tau_{d_+}(h)]+[\tau_{d_-}(h)])$, and $\mathsf P$ is non-degenerate. The second equivalence is~\eqref{eq:pair}.
\end{proof}
\space
\section{Properness and existence for pairs}\label{sec:prop}

In this section we assume that $\dim\Teich>0$, that is, $(g,n)\ne(0,3)$. Then $(g,n)\ge(0,4)$ in the lexicographic order, and since all angles are less than $\pi$, the results of Dryden and Parlier~\cite{DP07} apply to every $h\in\Teich$. We use the following. Every simple closed curve in $\Sreg$ that is neither trivial nor peripheral is freely homotopic to a unique simple closed geodesic of $h$~\cite[Proposition~2.2]{DP07}. A maximal system of disjoint simple closed geodesics consists of $3g-3+n$ curves and decomposes $(S,h)$ into pairs of pants, each of whose three ends is a closed geodesic or a cone point. We call this a \emph{pants decomposition} and its curves \emph{cuffs}. Let $2\phi=\max_j\theta_j$. By~\cite[Theorem~3.1]{DP07}, a simple closed geodesic $\gamma$ of length $\ell_h(\gamma)$ has an embedded collar of half-width
\begin{equation}\label{eq:width}
\mathsf w(\gamma)=\arcsinh\bigl(\cos\phi/\sinh(\ell_h(\gamma)/2)\bigr),
\end{equation}
isometric to $[-\mathsf w,\mathsf w]\times\R/\ell_h(\gamma)\Z$ with the metric $dr^2+\cosh^2r\,d\sigma^2$, and this collar is disjoint from the discs of radius $\arccosh(1/\sin(\theta_j/2))$ about the points $p_j$, which are embedded and pairwise disjoint. By~\cite[Theorem~4.1]{DP07} every $h\in\Teich$ has a pants decomposition with cuffs of length at most a constant $\mathsf L=\mathsf L_{g,n}$.

\begin{lemma}\label{lem:finite}
For $h_0\in\Teich$ and $C<\infty$ there are only finitely many classes $\gamma$ of simple closed curves in $\Sreg$, neither trivial nor peripheral, with $\ell_{h_0}(\gamma)\le C$.
\end{lemma}

\begin{proof}
The simple closed geodesics lie in the complement of fixed discs about the points $p_j$, a compact subset of $\Sreg$. By compactness only finitely many homotopy classes contain curves of length at most $C$ in this set.
\end{proof}

\subsection{A collar estimate}\label{sec:prop-collar}
\begin{proposition}\label{prop:collar}
Let $d$ be strict polyhedral, $h\in\Teich$, and let $\gamma$ be a simple closed geodesic of $h$. Then
\begin{equation}\label{eq:collar}
L_d(h)\ge2\,\mathsf w(\gamma)\,\ell_d(\gamma).
\end{equation}
\end{proposition}

\begin{proof}
Let $\gamma_r$ be the equidistant curve at signed distance $r$ in the collar. It does not pass through $P$. For all but finitely many $r\in(-\mathsf w,\mathsf w)$ the curve $\gamma_r$ avoids the vertices of the graph $\mathsf G$ of Section~\ref{sec:var-graph} and meets its edges transversely, in finitely many points on edges $e_1,\dots,e_k$, in this order. Lift $\gamma_r$ to a path in $X$ from a point of a cell $C_a$ to a point of $\gamma C_a=C_{\gamma a}$, where $\gamma\in\Gamma$ also denotes an element that represents $\gamma_r$. Here we use that $\tilde\pr$ is equivariant under $\Gamma=\pi_1(\Sreg)$, so that the cells are labelled equivariantly. The path passes through cells $C_a=C_{a_0},C_{a_1},\dots,C_{a_k}=C_{\gamma a}$, and the dual edges $[a_{i-1},a_i]$ form a path in $X_d$ from $a$ to $\gamma a$ of length $\sum_iw_{e_i}$. If some $a_i$ is a lift of a particle, then this path passes through a point $\hp$. We can push it off $\hp$, on the side and with the winding prescribed by the arc of $\gamma_r$ in $C_{a_i}\setminus\{\hq\}$, at an arbitrarily small cost in length. We obtain a closed curve in $\Sreg$ in the free homotopy class of $\gamma$, which proves $\sum_iw_{e_i}\ge\ell_d(\gamma)$.

Along a geodesic edge parametrized by arc length the function $r$ has derivative at most $1$ in absolute value. By the coarea formula and~\eqref{eq:A-poly},
\[
L_d(h)=\sum_ew_e\ell_e\ge\int_{-\mathsf w}^{\mathsf w}\sum_{x\in\gamma_r\cap\mathsf G}w_{e(x)}\,dr\ge2\,\mathsf w(\gamma)\,\ell_d(\gamma).\qedhere
\]
\end{proof}

\subsection{Transverse curves and twists}\label{sec:prop-trans}
\begin{lemma}\label{lem:trans}
Let $h\in\Teich$, and suppose that all simple closed geodesics have length at least $\delta>0$. Let $\gamma$ be a cuff of a pants decomposition all of whose cuffs have length at most $\mathsf L$. Then there is a simple closed curve $\beta$ that meets no other cuff, meets $\gamma$ minimally, twice in case~(1) and once in case~(2) below, and satisfies
\begin{enumerate}[label=(\arabic*)]
\item $\ell_h(\beta)\le4\arcsinh(2\pi/\delta)+4\mathsf L$ if $\gamma$ bounds two different pairs of pants;
\item $\displaystyle\ell_h(\beta)\le\arccosh\frac{\cosh^2(l/2)+\cosh(\mathsf L/2)}{\sinh^2(l/2)}+\mathsf L$ with $l=\ell_h(\gamma)$, if both sides of $\gamma$ belong to one pair of pants.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Let $R$ be one of the two pairs of pants. Consider the half-collar of $\gamma$ in $R$ of width $w$, as long as it is embedded and does not meet another end of $R$. Its area $\ell_h(\gamma)\sinh w$ is less than $\Area(R)\le2\pi$, so this stops at some $w\le\arcsinh(2\pi/\delta)$. If the half-collar touches itself, then the two radii at the point of contact form a simple geodesic arc of length $2w$ that is orthogonal to $\gamma$ at both ends. It is essential, since a disc without cone points bounded by this arc and by a segment of $\gamma$, with two right angles, would have negative area by the Gauss--Bonnet formula. If the half-collar reaches another cuff or a cone point, then going there, around it, and back gives a simple essential arc with ends on $\gamma$ of length at most $2w+\mathsf L$, or $2w+\eps$ with arbitrarily small $\eps>0$ in the case of a cone point. A pair of pants contains only one isotopy class of essential simple arcs from $\gamma$ to itself, and such an arc separates the other two ends.

The same construction in the other pair of pants gives a second arc. We now have two arcs, with pairs of ends $\{x_1,x_2\}$ and $\{x'_1,x'_2\}$ on $\gamma$. Name the ends so that the positively oriented segments $[x_1,x_2]$ and $[x_1',x_2']$ of $\gamma$ have length at most $\ell_h(\gamma)/2$. Rotate along $\gamma$ so that the midpoint of the second segment moves to that of the first along the shorter way, and at the same time interpolate linearly between the two lengths. In this way $x_1',x_2'$ move to $x_1,x_2$, stay distinct, and move by at most $\frac12\ell_h(\gamma)+\frac14\ell_h(\gamma)\le\mathsf L$ each. So the arcs can be joined, inside a thin collar of $\gamma$, to a simple closed curve $\beta$ of length at most $2(2w+\mathsf L)+2\mathsf L$, up to an arbitrarily small error. It meets $\gamma$ twice and has essential arcs on both sides, so it meets $\gamma$ minimally and is not peripheral. The geodesic in its class is not longer.

(2) The two sides $\gamma',\gamma''$ of $\gamma$ are ends of one pair of pants, whose third end is a cuff of length $l_3$ or a cone point of angle $\theta_j$. By~\cite[Section~2]{DP07} this pair of pants consists of two isometric polygons, hexagons with six right angles or pentagons with four right angles and one angle $\theta_j/2$. Let $c$ be the length of the common perpendicular of $\gamma'$ and $\gamma''$. We claim that
\[
\cosh c=\frac{\cosh^2(l/2)+c_3}{\sinh^2(l/2)},\qquad c_3=\cosh(l_3/2)\ \text{or}\ c_3=\cos(\theta_j/2).
\]
To see this, let $A_1,A_2\in\Hy^2$ be the ends of the side of length $c$ of one of the polygons, so $\langle A_1,A_2\rangle=-\cosh c$, and let $e$ be the unit normal of the plane spanned by $A_1,A_2$, on the side of the polygon. The sides on $\gamma'$ and $\gamma''$ start at $A_1$ and $A_2$ in the direction $e$ and have length $l/2$. The next two sides are orthogonal to them, and the outer unit normals of the geodesics that contain these sides are $e_i=\sinh(l/2)A_i+\cosh(l/2)e$, $i=1,2$. This gives $\langle e_1,e_2\rangle=\cosh^2(l/2)-\sinh^2(l/2)\cosh c$. These two geodesics have a common perpendicular of length $l_3/2$, or they meet at the interior angle $\theta_j/2$. In the first case $\langle e_1,e_2\rangle=-\cosh(l_3/2)$, in the second $\langle e_1,e_2\rangle=-\cos(\theta_j/2)$, which proves the claim. In both cases $c_3\le\cosh(\mathsf L/2)$. Join the ends of the common perpendicular by a segment of $\gamma$, of length at most $\mathsf L$. The resulting curve meets $\gamma$ once.
\end{proof}

By~\cite[Section~2]{DP07} a pair of pants is determined by the lengths and angles of its ends, since it is composed of two isometric right-angled polygons. It follows that $h$ is determined by a pants decomposition $\gamma_1,\dots,\gamma_N$, $N=3g-3+n$, the lengths $l_i=\ell_h(\gamma_i)>0$, and the twist parameters $t_i\in\R$, and all values $(l_i,t_i)$ occur. We need the dependence of lengths on twists.

\begin{lemma}\label{lem:twist}
Let $\beta_i$ be a simple closed curve that meets no cuff other than $\gamma_i$ and that meets $\gamma_i$ minimally, twice if $\gamma_i$ bounds two different pairs of pants, and once if both sides of $\gamma_i$ belong to one pair of pants. Then, as a function of the parameters,
\[
\cosh\tfrac12\ell_h(\beta_i)=\mathsf a+\mathsf b\cosh(t_i-\mathsf t)\quad\text{or}\quad\cosh\tfrac12\ell_h(\beta_i)=\mathsf b\cosh\tfrac12(t_i-\mathsf t)
\]
in the first and in the second case, respectively, where $\mathsf a$, $\mathsf b>0$ and $\mathsf t$ are smooth functions of the lengths $l_1,\dots,l_N$. The functions $\ell_h(\gamma_i)$, $\ell_h(\beta_i)$ and the length of the image of $\beta_i$ under the Dehn twist about $\gamma_i$ depend smoothly on $h\in\Teich$. The parameters $(l_i,t_i)$ are smooth coordinates on $\Teich$. Near every $h\in\Teich$, coordinates are also given by the lengths $\ell(\gamma_i)$ and $\ell(\beta_i')$, $i=1,\dots,N$, where $\beta_i'$ is $\beta_i$ or its image under that Dehn twist.
\end{lemma}

\begin{proof}
Lift the holonomy to $\SL_2(\R)$, which is possible as $\Gamma$ is free. Normalize so that the axis of $\gamma_i$ is $(0,\infty)$ in the upper half plane, and let $T_t=\mathrm{diag}(e^{t/2},e^{-t/2})$. If $\gamma_i$ bounds two different pairs of pants, then $\beta_i$ is represented by a product $mm'$, where $m$ and $m'$ represent boundary components of the two pairs of pants different from $\gamma_i$. Twisting by $t$ conjugates $m'$ by $T_t$, so with the matrices $M,M'$ of $m,m'$ at $t=0$
\[
\tr(MT_tM'T_{-t})=\mathsf a_0+M_{12}M'_{21}e^{-t}+M_{21}M'_{12}e^{t}.
\]
$M$ is hyperbolic with an axis disjoint from $(0,\infty)$, or elliptic with a fixed point not on it: the axis or the fixed point of $M$ and the axis of $\gamma_i$ belong to two sides, or to a vertex and a side, of a lift of one of the right-angled polygons that form the pair of pants, and they have a common perpendicular of positive length, which is the side between them. In both cases the product of the two fixed points of the M\"obius transformation, $-M_{12}/M_{21}$, is positive. The same holds for $M'$. So $(M_{12}M'_{21})(M_{21}M'_{12})>0$, and the trace has the form $\mathsf a_0\pm\mathsf b_0\cosh(t-\mathsf t)$ with $\mathsf b_0>0$. Its absolute value is $2\cosh(\ell(\beta_i)/2)>2$ for all $t$, so it has constant sign, and the first formula follows. In the other case the twist multiplies the matrix $M$ of $\beta_i$ by $T_t$, and the trace is $M_{11}e^{t/2}+M_{22}e^{-t/2}$. Its absolute value is larger than $2$ for all $t$, since $\beta_i$ is represented by a closed geodesic for every $h\in\Teich$. Hence $M_{11}M_{22}>0$, and the second formula follows. The matrices $M,M'$ can be chosen to depend smoothly on the lengths $l_1,\dots,l_N$.

Lengths of closed geodesics are smooth functions of traces of the holonomy, and conjugacy classes of holonomies are smooth coordinates on $\Teich$ by the proof of Lemma~\ref{lem:gauge}. The holonomy is a smooth function of $(l_i,t_i)$. The derivative of $\ell(\beta_i)$ with respect to $t_i$ vanishes only for $t_i=\mathsf t$. The Dehn twist changes $t_i$ by $l_i\ne0$, so for each $h$ at least one of the two curves $\beta_i'$ has non-zero derivative. Since $\beta'_i$ meets no cuff other than $\gamma_i$, its length does not depend on $t_k$ for $k\ne i$. The Jacobian matrix of $(\ell(\gamma_i),\ell(\beta_i'))$ with respect to $(l_i,t_i)$ is therefore block triangular and invertible. This implies that the map from the parameters $(l_i,t_i)$ to $\Teich$ is an immersion between manifolds of the same dimension, hence a local diffeomorphism, and it is bijective.
\end{proof}

\subsection{Properness}\label{sec:prop-proper}
\begin{proposition}\label{prop:proper}
Let $d_m\to d$ uniformly, where $d\in\Met$ and the $d_m$ are strict polyhedral. For every $C<\infty$ there is a compact set in $\Teich$ that contains $\{h:L_{d_m}(h)\le C\}$ for all large $m$. In particular, $L_d$ is proper; such $d_m$ exist for every $d\in\Met$ by Proposition~\ref{prop:approx}. Moreover $L_d(h)>0$ for every $h\in\Teich$.
\end{proposition}

\begin{proof}
Fix $h_0\in\Teich$ and let $r,C_0$ be the constants of Lemma~\ref{lem:lengths} for $Q=P$. Suppose that the first statement is false. Then there are $m_k\to\infty$ and $h_k\in\Teich$ with $L_{d_{m_k}}(h_k)\le C$ that leave every compact set. We show that a subsequence of $h_k$ converges, a contradiction. By~\eqref{eq:collar} and Lemma~\ref{lem:lengths}, $2\,\mathsf w(\gamma)r\le C$ for every simple closed geodesic $\gamma$ of $h_k$. By~\eqref{eq:width}, $\ell_{h_k}(\gamma)\ge\delta$ with some $\delta>0$ independent of $k$. Take a pants decomposition of $(S,h_k)$ with cuffs $\gamma_i^k$ of lengths in $[\delta,\mathsf L]$ and curves $\beta_i^k$ as in Lemma~\ref{lem:trans}. Since the lengths of all these curves are bounded above, $\mathsf w\ge\mathsf w_0>0$ for each of them, by~\eqref{eq:collar} their $d_{m_k}$-lengths are at most $C/2\mathsf w_0$, and by Lemma~\ref{lem:lengths} their $h_0$-lengths are bounded. By Lemma~\ref{lem:finite} only finitely many homotopy classes occur. For a subsequence the classes $\gamma_i,\beta_i$ do not depend on $k$. The parameters $l_i$ of $h_k$ lie in $[\delta,\mathsf L]$, and in Lemma~\ref{lem:twist} the function $\mathsf b$ is bounded below by a positive constant and $\mathsf a$, $\mathsf t$ are bounded on this compact set of parameters. Since $\ell_{h_k}(\beta_i)$ is bounded, the twist parameters $t_i$ are bounded, and a subsequence of $h_k$ converges in $\Teich$.

By Proposition~\ref{prop:dL}(3), $L_{d_m}(h)\to L_d(h)$. So $\{L_d\le C\}$ is contained in a compact set. For the last statement take a simple closed geodesic $\gamma$ of $h$. Then $L_{d_m}(h)\ge2\,\mathsf w(\gamma)r$ for all large $m$, hence $L_d(h)>0$.
\end{proof}

\begin{corollary}\label{cor:pair-exist}
For $d_+,d_-\in\Met$ the function $F=L_{d_+}+L_{d_-}$ attains its minimum on $\Teich$, and $(d_+,d_-)$ is realized with some holonomy $(h,[\tau])$.
\end{corollary}

\begin{proof}
$F$ is of class $C^1$ and proper and non-negative by Propositions~\ref{prop:dL} and~\ref{prop:proper}. At a minimum point apply Corollary~\ref{cor:critical}.
\end{proof}
\space
\section{Second variation and proof of Theorem~\ref{thm:B}}\label{sec:second}

\subsection{An exact formula}\label{sec:second-formula}
Let $h\in\Teich$, $b\in\mathcal Q_h$, and let $h_t$ be the path of Lemma~\ref{lem:path}. Let $d$ be a strict polyhedral metric. We use the notation of Section~\ref{sec:var-graph} for the realization of $d$ over $h$ and for the paths $p_{\mathsf T}(t)$ over $h_t$ from the proof of Proposition~\ref{prop:first}. Let $\mathsf E_0$ be the set of visible edges, that is, of the edges of the graph $\mathsf G$, and let $\mathsf E$ be the set of all edges of $\mathsf G_{\mathsf T}$, collapsed edges included.

\begin{proposition}\label{prop:second}
The function $t\mapsto L_d(h_t)$ is twice differentiable at $t=0$, and
\begin{equation}\label{eq:second}
\frac{d^2}{dt^2}\Big|_{t=0}L_d(h_t)=\sum_{e\in\mathsf E_0}w_e\int_e\bigl(\gamma_b+(\kappa+\beta)^2+\eta^2\bigr)\,d\sigma .
\end{equation}
The functions $\beta,\eta,\kappa$ on the visible edges, defined in~\eqref{eq:edge-def}, do not depend on $\mathsf T$, and collapsed edges do not contribute.
\end{proposition}

\begin{proof}
By the proof of Proposition~\ref{prop:first}, $L_{\mathsf T}'(t)=\frac12\sum_{e\in\mathsf E}w_e\int_{e(t)}h_t'(U_t,U_t)d\sigma$ for all small $t$, with signed integrals. This is a $C^1$ function of $t$, since the path $p_{\mathsf T}$ is of class $C^1$. We compute its derivative at $t=0$.

\emph{Step 1.} For every edge
\begin{equation}\label{eq:db}
\frac d{dt}\Big|_{t=0}\int_{e(t)}b(U_t,U_t)\,d\sigma_t=[b(V,U)]_e+\int_eb(U',U)\,d\sigma .
\end{equation}
For a collapsed edge the integral on the right vanishes. The left side is $\ell_e'(0)b(U,U)$, and so is the bracket, by Lemma~\ref{lem:edge}(c). For a visible edge let $c_t(u)$, $u\in[0,1]$, be parametrizations proportional to arc length and $Y=\partial_uc$, so that $U=Y/|Y|$. Put $\lambda=|Y|'/|Y|$. Then
\[
\bigl(b(U,U)|Y|\bigr)'=\bigl((\nabla_Vb)(U,U)+2b(U',U)+\lambda b(U,U)\bigr)|Y| .
\]
From $\nabla_VY=\nabla_{\partial_u}V$ we get $U'=\nabla_UV-\lambda U$. With the Codazzi equation $(\nabla_Vb)(U,U)=(\nabla_Ub)(V,U)$ we obtain
\[
\frac{d}{d\sigma}b(V,U)=(\nabla_Ub)(V,U)+b(\nabla_UV,U)=(\nabla_Vb)(U,U)+b(U',U)+\lambda b(U,U).
\]
Subtracting, the integrand is $\frac d{d\sigma}b(V,U)+b(U',U)$, and~\eqref{eq:db} follows.

\emph{Step 2.} Since $h'_t=b+th''(0)+O(t^2)$ on compact subsets of $\Sreg$,
\[
L_{\mathsf T}''(0)=\sum_{e\in\mathsf E}w_e\Bigl(\frac12\int_eh''(0)(U,U)\,d\sigma+\frac12[b(V,U)]_e+\frac12\int_eb(U',U)\,d\sigma\Bigr).
\]
By Lemma~\ref{lem:edge}(d) the brackets sum to zero at every node, and the integrals over collapsed edges vanish. On a visible edge, Lemma~\ref{lem:edge}(a) gives $\frac12b(U',U)=-\alpha^2+\beta\kappa$. In the basis $U,U^\perp$ the traceless tensor $b$ has entries $2\alpha,2\beta,2\beta,-2\alpha$, so $|b|^2=8(\alpha^2+\beta^2)$, and by~\eqref{eq:path} $\frac12h''(0)(U,U)=\alpha^2+\beta^2+\gamma_b$. We obtain
\begin{equation}\label{eq:raw}
L_{\mathsf T}''(0)=\sum_{e\in\mathsf E_0}w_e\int_e(\gamma_b+\beta^2+\beta\kappa)\,d\sigma .
\end{equation}

\emph{Step 3.} By both equations of Lemma~\ref{lem:edge}(d), at each node $x$ the sum over the edges at $x$ of $w_e(\langle V_x,U_e'\rangle+\frac12b(V_x,U_e))$ is zero. Summation over the nodes gives $\sum_{e\in\mathsf E}w_e[\langle V,U'\rangle+\frac12b(V,U)]_e=0$. For a visible edge write $V=\xi U+\eta U^\perp$. By Lemma~\ref{lem:edge}(a)
\[
\langle V,U'\rangle+\tfrac12b(V,U)=-\alpha\xi+\kappa\eta+\alpha\xi+\beta\eta=\eta\chi .
\]
For a collapsed edge the bracket is $\ell_e'(0)(\langle U,U'\rangle+\frac12b(U,U))=\ell_e'(0)(-\alpha+\alpha)=0$, by Lemma~\ref{lem:edge}(a) and (c). So $\sum_{e\in\mathsf E_0}w_e[\eta\chi]_e=0$. By Lemma~\ref{lem:edge}(b), $(\eta\chi)'=\kappa\chi+\eta^2$, hence
\begin{equation}\label{eq:zero-sum}
\sum_{e\in\mathsf E_0}w_e\int_e(\kappa^2+\kappa\beta+\eta^2)\,d\sigma=0 .
\end{equation}
Adding~\eqref{eq:zero-sum} to~\eqref{eq:raw} gives the right side of~\eqref{eq:second} for $L''_{\mathsf T}(0)$.

\emph{Step 4.} The normals at the nodes of $\mathsf G$ are normals of faces of the surface. For a visible edge $e$ between the cells of $a$ and $a'$ the supporting geodesic of $e(t)$ is orthogonal to $z_a(t)-z_{a'}(t)$, so $\eta$, $\kappa$ and $\beta$ on $e$ depend only on the derivatives of $z_a$ and $z_{a'}$ at $t=0$. These are the same for all $\mathsf T$, since the maps $\hat I_{\mathsf T}$ in the proof of Lemma~\ref{lem:C1} have the same differential at $t=0$. Consequently all functions $L_{\mathsf T}$ have the same first and second derivatives at $t=0$. Since for every small $t$ the derivative of $L_d(h_t)$ is $L'_{\mathsf T}(t)$ for some $\mathsf T$ from a finite set, $L_d(h_t)$ is twice differentiable at $t=0$ with the second derivative~\eqref{eq:second}.
\end{proof}

The same computation without nodes applies to closed geodesics.

\begin{lemma}\label{lem:geod}
Let $\gamma$ be a closed geodesic of $h$ in $\Sreg$ and $\ell_\gamma(t)$ the length of the geodesic in its class for $h_t$. If $b\ne0$, then $0<\ell_\gamma''(0)\le\frac14\ell_\gamma(0)\sup|b|^2$. Moreover $|\ell_\gamma'(0)|\le\frac12\ell_\gamma(0)\sup|b|$.
\end{lemma}

\begin{proof}
We have $\ell'_\gamma(t)=\frac12\int h_t'(U,U)$. As in the proof of Proposition~\ref{prop:second}, with $e$ replaced by $\gamma$ and without boundary terms, $\ell_\gamma''(0)=\int_\gamma(\gamma_b+\beta^2+\beta\kappa)=\int_\gamma(\gamma_b+\chi^2+\eta^2)$. From $\chi'=\eta$ and $\eta'=\kappa=\chi-\beta$ we get $\int_\gamma(\eta^2+\chi^2)=\int_\gamma\chi\beta\le(\int_\gamma\chi^2)^{1/2}(\int_\gamma\beta^2)^{1/2}$, so $\int_\gamma(\eta^2+\chi^2)\le\int_\gamma\beta^2\le\frac18\ell_\gamma(0)\sup|b|^2$. The claim follows with $0<\gamma_b\le\frac18\sup|b|^2$ from Lemma~\ref{lem:path}.
\end{proof}

\subsection{A lower bound that does not depend on \texorpdfstring{$d$}{d}}\label{sec:second-bound}
\begin{proposition}\label{prop:uniform}
Let $\mathcal K\subset\Teich$ be compact. There is a constant $c_{\mathcal K}>0$ such that for all $h\in\mathcal K$, all $b\in\mathcal Q_h$, and all strict polyhedral metrics $d$, whatever the number of their cone points,
\begin{equation}\label{eq:uniform}
\frac{d^2}{dt^2}\Big|_{t=0}L_d(h_t)\ge c_{\mathcal K}\,L_d(h)\,\|b\|^2 .
\end{equation}
\end{proposition}

\begin{proof}
By~\eqref{eq:second} and~\eqref{eq:A-poly} the left side is at least $\sum_ew_e\int_e\gamma_b\,d\sigma\ge L_d(h)\min_S\gamma_b$. It is therefore enough to show that $\min_S\gamma_b$ is bounded below by a positive constant for $h\in\mathcal K$ and $\|b\|=1$. By Lemma~\ref{lem:path} this minimum is positive for each such pair $(h,b)$, and the set of these pairs is compact, since the spaces $\mathcal Q_h$ form a vector bundle over $\Teich$. So it suffices that $\gamma_b\in C^0(S)$ depends continuously on $(h,b)$. In a neighbourhood of a point of $\mathcal K$ use the representatives of Lemma~\ref{lem:gauge}, which coincide on discs $D_j$. If $(h_k,b_k)\to(h,b)$, then the $b_k$ converge uniformly on compact subsets of $\Sreg$, and they are uniformly bounded, since on $D_j$ in a fixed conformal coordinate $z$ the coefficients of the quadratic differentials are $z^{-1}$ times holomorphic functions that converge uniformly, and $|b_k|\le C|z|^{-1}|z|^{2-\theta_j/\pi}$. This implies $|b_k|^2\to|b|^2$ in $L^{\mathsf r}(S)$ for every finite $\mathsf r$. The operators $2-\Delta_{h_k}$, written as in the proof of Lemma~\ref{lem:path}, converge to $2-\Delta_h$ as operators from $W^{1,\wp}(S)$ to $W^{-1,\wp}(S)$, and these are isomorphisms, so that $\gamma_{b_k}\to\gamma_b$ in $W^{1,\wp}(S)\subset C^0(S)$.
\end{proof}

\subsection{Critical points are strict minima}\label{sec:second-min}
\begin{proposition}\label{prop:strict}
Let $d_+,d_-\in\Met$ and $F=L_{d_+}+L_{d_-}$. Every critical point $h_*$ of $F$ is a strict local minimum. In fact, $F$ is strongly convex in suitable coordinates near $h_*$.
\end{proposition}

\begin{proof}
Assume that $\dim\Teich>0$. By Lemma~\ref{lem:twist} there are coordinates $y=(y_1,\dots,y_{2N})$ on a compact neighbourhood $\mathcal K$ of $h_*$ that are lengths of simple closed curves. Let $h\in\mathcal K$, $b\in\mathcal Q_h$, let $h_t$ be the path of Lemma~\ref{lem:path}, and let $y',y''$ be the derivatives of its coordinates at $t=0$. As in the proof of Proposition~\ref{prop:uniform}, $\sup|b|\le C\|b\|$ for $h\in\mathcal K$. By Lemma~\ref{lem:geod},
\begin{equation}\label{eq:accel}
|y'|\le C\|b\|,\qquad|y''|\le C\|b\|^2 .
\end{equation}

Let $d_m^\pm\to d_\pm$ be strict polyhedral approximations and $F_m=L_{d_m^+}+L_{d_m^-}$. By Proposition~\ref{prop:dL}, $F_m$ is of class $C^2$, and $F_m\to F$ and $dF_m\to dF$ uniformly on $\mathcal K$. Since $F>0$ by Proposition~\ref{prop:proper}, the number $\lambda=\frac12c_{\mathcal K}\min_{\mathcal K}F$ is positive, and by~\eqref{eq:uniform} $\frac{d^2}{dt^2}F_m(h_t)|_{t=0}\ge\lambda\|b\|^2$ for $m$ large. In the coordinates $y$
\[
D^2F_m(y',y')=\frac{d^2}{dt^2}\Big|_{t=0}F_m(h_t)-dF_m(y'')\ge\bigl(\lambda-C|dF_m(h)|\bigr)\|b\|^2 .
\]
As $dF$ is continuous and $dF(h_*)=0$, there is a ball $B$ about $h_*$ in the coordinates $y$, independent of $m$, with $C|dF_m|\le\lambda/2$ on $B$ for all large $m$. Since every tangent vector $y'$ is obtained from some $b$ by Lemma~\ref{lem:path}, we have $D^2F_m(y',y')\ge\frac\lambda2\|b\|^2\ge\lambda'|y'|^2$ on $B$ with $\lambda'>0$ independent of $m$. This means that $F_m-\frac{\lambda'}2|y|^2$ is convex on $B$ for all large $m$, and so is its limit $F-\frac{\lambda'}2|y|^2$. Since $h_*$ is a critical point, $F\ge F(h_*)+\frac{\lambda'}2|y-y(h_*)|^2$ on $B$.
\end{proof}

\begin{lemma}\label{lem:mountain}
Let $F$ be a proper $C^1$ function, bounded below, on a connected manifold, and suppose that every critical point of $F$ is a strict local minimum. Then $F$ has exactly one critical point.
\end{lemma}

\begin{proof}
$F$ has a minimum. Suppose that there are two critical points $x_1\ne x_2$. Let $c$ be the infimum of $\max F$ over all paths from $x_1$ to $x_2$. Since $x_1,x_2$ are strict local minima, $c>\max(F(x_1),F(x_2))$. The critical points in $\{F=c\}$ are isolated in this compact set, and the set of critical points is closed, so there are finitely many of them, $z_1,\dots,z_k$, possibly none. Choose disjoint closed balls $B_i$ about $z_i$ that do not contain $x_1,x_2$, and $\delta>0$, such that $F\ge c+\delta$ on $\partial B_i$. For $0<\eps<\delta$ a path from $x_1$ to $x_2$ with $\max F<c+\eps$ does not meet any $B_i$. If $\eps$ is small, there are no critical points in the compact set $Z=\{c-2\eps\le F\le c+\eps\}\setminus\bigcup_i\Int B_i$, since otherwise there would be a critical point at level $c$ outside the $B_i$. We may also assume that $F(x_1),F(x_2)<c-2\eps$. Take a locally Lipschitz vector field $\mathsf X$ with $dF(\mathsf X)<0$ near $Z$, and multiply it with a cutoff function that is $1$ on $Z\cap\{F\ge c-\eps\}$ and that vanishes outside a small neighbourhood of this set and on $\{F\le c-2\eps\}$. Along its flow $F$ does not increase. A point of a path as above with $F\ge c-\eps$ cannot enter a ball $B_i$, since $F<c+\delta$ along the flow, so it reaches $\{F<c-\eps\}$ after a time that is bounded by compactness. As the flow fixes $x_1$ and $x_2$, it deforms the path to a path from $x_1$ to $x_2$ with $\max F<c$, which contradicts the definition of $c$.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:B}}\label{sec:second-proof}
\begin{proof}[Proof of Theorem~\ref{thm:B}]
Suppose first that $(g,n)=(0,3)$. Then $\Teich$ is a point and $H^1_{\para}=0$, so there is only one pair $(h,[\tau])$, and the statement follows from Theorem~\ref{thm:A}(1), applied to $d_+$ and, after the isometry $-\id$, to $d_-$.

Let $(g,n)\ne(0,3)$. A pair $(h,[\tau])$ as in the theorem exists by Corollary~\ref{cor:pair-exist}. By Corollary~\ref{cor:critical}, for each such pair $h$ is a critical point of $F=L_{d_+}+L_{d_-}$ and $[\tau]=[\tau_{d_+}(h)]$. The manifold $\Teich$ is connected, and $F$ is of class $C^1$ and proper, by Propositions~\ref{prop:dL} and~\ref{prop:proper}, and positive. By Proposition~\ref{prop:strict} and Lemma~\ref{lem:mountain} it has exactly one critical point. Consequently $h$ and $[\tau]$ are unique; the uniqueness of the two surfaces then follows from Theorem~\ref{thm:A}(1).
\end{proof}

\begin{remark}
For strict polyhedral metrics $d_\pm$ the function $F$ is of class $C^2$, and Proposition~\ref{prop:strict} follows directly from~\eqref{eq:uniform}. In this case the approximation results of Section~\ref{sec:exist-approx} and the continuity in $d$ are not needed for Theorem~\ref{thm:B}. Formula~\eqref{eq:second} also holds for closed surfaces without particles, with the same proof. There the second variation of $L_d$ along Weil--Petersson geodesics is shown to be positive in~\cite[Proposition~4.24]{FP25}.
\end{remark}
\space

\section*{Acknowledgements}
Generative AI tools were used to write code, run analyses and draft text; the author directed the work and takes full responsibility for its content.

\bibliographystyle{amsplain}
\providecommand{\bysame}{\leavevmode\hbox to3em{\hrulefill}\thinspace}
\providecommand{\MR}{\relax\ifhmode\unskip\space\fi MR }
\providecommand{\MRhref}[2]{%
  \href{http://www.ams.org/mathscinet-getitem?mr=#1}{#2}
}
\providecommand{\href}[2]{#2}

\end{document}